\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{15314E}
\definecolor{accent}{HTML}{006858}
\definecolor{muted}{HTML}{455D73}
\definecolor{gold}{HTML}{AE501E}
\usepackage[colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent,pdftitle={A Framework for Interval Sums: Dynamic Programming, Linear Formulations, and Tight Bounds},pdfauthor={Tobias M\"omke},pdfkeywords={interval sums, approximate extended formulations, extension complexity, approximation algorithms, dynamic programming, Lean 4},bookmarksnumbered=true,pdfsubject={Interval scores, consistent updates, adaptive cuts and capacity constraints}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\OPT}{OPT}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\begin{document}
\vspace*{-27pt}

\noindent{\LARGE\bfseries\color{ink}A Framework for Interval Sums\par}
\smallskip
\noindent{\large\bfseries\color{ink}Dynamic Programming, Linear Formulations, and Tight Bounds\par}
\medskip
\noindent{\large\bfseries\color{ink}Tobias M\"omke}\quad
{\color{muted}University of Augsburg}\hfill
{\small\href{https://orcid.org/0000-0002-2509-6972}{ORCID 0000-0002-2509-6972}}\par
\smallskip
\noindent{\small\href{mailto:moemke@informatik.uni-augsburg.de}{moemke@informatik.uni-augsburg.de}}\par
\smallskip
\thispagestyle{plain}
\begin{abstract}\normalsize
Selecting a position contributes to every interval containing it. Accepting an
interval uses capacity at every position it contains. We give a framework for
handling both kinds of sums in dynamic programs and linear formulations.

For choices along a path in a layered graph, we construct one LP for all
objectives. It approximates the expected values of nonlinear functions of
interval sums under a common distribution and preserves the arc marginals
exactly. A function may use the sums on both sides of a cut, normalized and
truncated at one. We measure errors using strictly positive query weights
summing to one. For $1$-Lipschitz functions and additive error $\eps$, the
optimal worst-case size, up to polynomial factors, is $2^{\Theta(1/\eps)}$
for weighted average error and $2^{\Theta((1/\eps)\log(1/\eps))}$ for
uniform error. We give tight bounds also for intermediate norms.

When decisions use the same counts at successive cuts, we bound the
total price of failed counter updates. For recursive cuts we give a
deterministic rule that passes the contribution of each accepted
interval to both children. At every position the two inherited counts
have combined uncertainty at most $C\lceil\log_2 n\rceil$, for an integer
parameter $C\ge1$, independently of the depth and the order of the cuts.

We combine these results when the reward of accepting an interval
depends on the positions selected in it. The resulting LP represents
distributions supported on feasible solutions. We also give a dynamic
program that returns one such solution with a bound on the loss in reward.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose we can open facilities at positions $1,\ldots,n$ on a line.
Each request $i$ specifies an interval $I_i$ and a demand $s_i>0$.
Each open facility contributes one unit to every request containing it. We may
accept a request if we open a facility in its interval. We then
earn the fraction of its demand met by the open facilities in $I_i$.
In turn, the request uses one unit of capacity at every position of
$I_i$, including the positions where we open no facility.

Write $x_j$ for the decision to open position $j$, $y_i$ for the decision to
accept request $i$, and $A_{ij}=\ind_{\{j\in I_i\}}$. The two quantities we
need are
\begin{equation}\label{eq:opening}
  \underbrace{y_i\min\biggl\{1,\frac{(Ax)_i}{s_i}\biggr\}}_{\text{reward of request }i}
  \qquad\text{and}\qquad
  \underbrace{(A^\top y)_j}_{\text{load at position }j}.
\end{equation}
The sums use the same incidence matrix. The information an algorithm needs
at a cut depends on which of the two decisions it has already made.

\begin{center}
\begin{tikzpicture}[x=1.07cm,y=.47cm,font=\small]
\draw[muted!65,thin] (1,0)--(5,0);
\foreach \x in {1,...,5}{
  \draw[ink,fill=white] (\x,0) circle (2.5pt);
  \node[below,text=muted] at (\x,-.06) {\x};}
\foreach \x in {2,4}{\fill[ink] (\x,0) circle (2.7pt);}
\draw[accent,very thick] (1,3.35)--(3,3.35);
\draw[accent,very thick] (2,2.25)--(4,2.25);
\draw[muted,densely dashed,thick] (4,1.15)--(5,1.15);
\foreach \x/\y in {1/3.35,3/3.35,2/2.25,4/2.25} \fill[accent] (\x,\y) circle (1.7pt);
\foreach \i/\y in {1/3.35,2/2.25,3/1.15} \node[anchor=east,text=ink] at (.7,\y) {$I_\i$};
\draw[gold,densely dotted,thick] (3,-.25)--(3,3.82);
\node[anchor=west,align=left,text=ink] at (5.8,1.52)
 {$x=(0,1,0,1,0)$,\quad $Ax=(1,2,1)$\\[3pt]
  $y=(1,1,0)$,\quad $A^\top y=(1,2,2,1,0)$\\[4pt]
  \color{gold}Position 3 is closed and carries two requests.};
\end{tikzpicture}
\end{center}

Suppose we open position 4 first and accept $I_2$ with $s_2=2$.
We must charge its load to position 3 before deciding whether to open it.
The reward is still undetermined. It is $1/2$ if both 2 and 3 stay closed
and one otherwise.

\newpage
\paragraph{Four uses of a cut.}
An algorithm may need a numerical value at a cut, a decision that survives
a move to the next cut, or information for two recursive calls. In
\eqref{eq:opening} it also has to ensure that the algorithm evaluating the
rewards and the one checking the loads use the same choices. We give
separate results for these four tasks.

\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{table}\label{tab:use}
\textbf{Table \thetable.} Choosing a result. Section~\ref{sec:problem}
gives the statements and the choice of parameters.
\par\smallskip
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{\color{ink}I.\enspace Evaluate functions of interval sums} & \textcolor{muted}{Section~\ref{sec:evaluate}}\\
Preserve marginals for all objectives & Theorems~\ref{t:tree} and~\ref{cor:reuse}\\
Find one solution for a prescribed objective & Theorem~\ref{th:dp}\\
Exploit a bound on the number of endpoints & Corollary~\ref{cor:endpoints}\\
\midrule
\textbf{\color{ink}II.\enspace Reuse counts at successive cuts} & \textcolor{muted}{Section~\ref{sec:counterstatement}}\\
Bound failed updates and changes of decision & Theorem~\ref{th:counterlists}, Corollary~\ref{cor:stable}\\
Bound the space needed to read the counts & Theorem~\ref{th:counterwidth}, Corollary~\ref{cor:relative}\\
Evaluate a function of several counts & Theorem~\ref{th:counts}\\
\midrule
\textbf{\color{ink}III.\enspace Pass contributions to both children of a cut} & \textcolor{muted}{Section~\ref{sec:adaptivestatement}}\\
Maintain both load profiles under recursive cuts & Theorem~\ref{th:adaptive}\\
Change units or enforce capacities & Corollaries~\ref{cor:adaptscales} and~\ref{cor:capacity}\\
\midrule
\textbf{\color{ink}IV.\enspace Use the same solution in two constructions} & \textcolor{muted}{Section~\ref{sec:jointstatement}}\\
Combine a recursion and a layered graph & Theorem~\ref{lem:commonword}\\
Combine scalar and vector scores & Corollary~\ref{cor:compose}\\
Optimize rewards subject to loads as in~\eqref{eq:opening} & Theorem~\ref{th:mixed}, Corollary~\ref{cor:serve}\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\paragraph{One formulation for all objectives.}
First let every request earn its reward regardless of capacity. For fixed
binary $x$, a variable $v_i$ with $0\le v_i\le1$ and
$s_i v_i\le (Ax)_i$ suffices if we only maximize a nonnegative weighted sum
of the $v_i$. Now suppose we are given the probabilities of opening the
individual positions. Which vectors of expected rewards are attainable?

Consider three positions, each open with probability $1/2$, and demands
one. The expected rewards
\[
             v_{[1,2]}=v_{[2,3]}=\tfrac12,\qquad v_{[1,3]}=1
\]
are individually attainable. For either pair we can open both positions or
neither, each with probability $1/2$. For the triple we can open either
$\{1\}$ or $\{2,3\}$ with equal probability. However, the first two
equalities force all three indicators to agree almost surely. Indeed, the
probability of opening at least one member of a pair equals the probability
of opening either particular member. Thus the probability of opening any
position is $1/2$, contradicting the last equality.

Our LP approximates the expected rewards attainable under a \emph{common}
distribution. In both directions of the approximation the opening
probabilities are preserved exactly. We can therefore bound an expected
opening cost, even with arbitrarily large costs, and use the same formulation
for several signed objectives. For one prescribed objective we also give a
deterministic algorithm that returns a feasible solution.

\paragraph{One cut or all cuts.}
The selection can be a path through a layered graph. Each arc contributes
a nonnegative amount at its position. An interval may earn, for instance,
the smaller of the fractions of demand met on the two sides of a cut.
We can request this score for every cut of the interval. We assign each
interval query a strictly positive weight, with the weights summing to one.
We take the maximum error within each query before taking the weighted norm
across queries. Thus even under average error an objective can place the
whole weight of a query on one of its cuts.

\newpage
\paragraph{How large a formulation do we need?}
Put $Q=1/\eps$. Table~\ref{tab:bounds} gives the optimal dependence on
the accuracy and the norm for a single contribution at each position.
Theorems~\ref{t:tree} and~\ref{th:threshold-lower} and
Corollary~\ref{cor:p} give the bounds. For the lower bounds, binary
decisions and one truncated count per interval suffice.

\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{table}\label{tab:bounds}
\textbf{Table \thetable.} Optimal worst-case size for one sum, allowing a polynomial factor of
absolute degree in the input size. The number of positions is unrestricted. The weights
on intervals are strictly positive and sum to one.
\par\smallskip
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Error across intervals & Number of inequalities\\
\midrule
Weighted average & $2^{\Theta(Q)}$\\
Weighted $L_p$, fixed $1<p<\infty$ & $2^{\Theta(Q)}$\\
Weighted $L_p$, arbitrary $1\le p\le\infty$ & $2^{\Theta(Q\log(2+\min\{p,Q\}))}$\\
Maximum & $2^{\Theta(Q\log(2Q))}$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

For a prescribed objective the dynamic program of Theorem~\ref{th:dp} takes
$2^{O(Q)}$ times a polynomial in the input length. It may choose which
positions to remember using the absolute values of the coefficients.
The lower bounds for a common formulation impose no such restriction
on algorithms for one objective.

\paragraph{Using the same count at successive cuts.}
Suppose an interval must be assigned to the less frequent of two colors.
The true frequencies in the whole interval stay fixed as we move the cut.
Yet two accurate estimates can alternate in their order at every step.
For this application we need to bound the number of changes of the decision.

Advancing a cut transfers one contribution from the right count to the left
count. For every cut we give a short list of proposed counts for all
intervals containing it. We charge a price to an interval whenever its
proposed counts fail a local update test. For every selection there is
a choice of entries with small total charge. For \emph{every} choice of
entries a change of decision requires a failed test. The distinction between
these two guarantees allows a dynamic program to choose the entries itself.

\paragraph{A cut with two children.}
Return to the loads in~\eqref{eq:opening}. Suppose we accept an interval
$[\ell,r]$ at a position $j$ in it. The left subproblem needs to know
where the interval starts, and the right subproblem where it ends.
Both reports use the same acceptance decision. The next position
we process may depend on both reports. Here a low total
price of errors would be of little help. One underestimated load can
invalidate the whole solution.

With $h=\lceil\log_2 n\rceil$ and an integer parameter $C\ge1$, our update
rule brackets the load at every position with total uncertainty at most
$Ch$. The same bounds hold after any sequence of recursive cuts. We
can therefore require that every upper estimate respect its capacity.
The resulting formulation represents only feasible solutions and includes
all solutions leaving $Ch$ units of slack at every position.

\paragraph{Choosing facilities and requests together.}
Even knowing the entire distribution of openings and the probability of
serving each request leaves a question of dependence. Suppose the only
request has demand two and covers both positions. Open either just the
first position or both, with equal probability. Serving the request
only in the first case gives expected reward $1/4$. Serving it only in
the second gives $1/2$. In either case its service probability is $1/2$.

We combine a recursion that chooses the requests with a graph that computes
the rewards. A request can be offered at the first open position in its
interval encountered by the recursion. We can use the graph's report at
that very position because the error bound holds over all cuts of the
interval. Theorem~\ref{th:mixed} gives the joint formulation. The
tight bounds in Table~\ref{tab:bounds} concern the scalar formulation alone.

\paragraph{Finding a solution at the original capacities.} Suppose the rewards
lie in $[0,1]$ and their nonnegative weights sum to one. If every
capacity is at least $Ch/\eta$, Corollary~\ref{cor:serve} gives a
solution of value at least $(1-\eta)\OPT-\eps$ at the original
capacities. The point is that we can free space by dropping requests
without changing the reward of any request we keep.

\paragraph{Related work.}
Grandoni and Rothvo{\ss}~\cite{GR} dissect a path according to cumulative toll. We also
partition the range of cumulative sums. We have to accommodate many scales
simultaneously, since the demands of two overlapping intervals can differ arbitrarily.
Alimi, M\"omke, Popa and Ruderer~\cite[Lemma~6]{AMPR} combine ordered lists in Maximum
Interval Multicover. In our setting, thresholds from different intervals can change
their relative order with the solution. For instance, if $R(j)$ counts the selections
up to $j$, the order of $R(0)+4$ and $R(2)+3$ reverses when we change the first two
bits from $00$ to $11$. We use ordered lists at one scale at a time.

For the direction from intervals to positions we use the eager
$q$-digest of Gupta, Singhal and Wu~\cite[Section~4]{GSW}. A token at an
endpoint occupies the highest node with space on its search path.
We share a node's capacity between the two kinds of endpoints. The
restriction to a child preserves all earlier reports on that child.
The recursion between consecutive pivots also occurs in the game of
Grandoni, M\"omke and Wiese~\cite[Appendix~C]{GMW} for unsplittable flow
on a path.

Martin, Rardin and Campbell~\cite{MRC} give a polyhedral description of discrete
dynamic programs. Kolman and Kouteck\'y~\cite{KK} give compact formulations for
constraint satisfaction on graphs of bounded treewidth. A direct formulation of our
dynamic program would depend on the objective. We instead choose, in the proof of the
approximation guarantee, which local distributions to combine. Related sampling
arguments occur in the work of Kothari and Lin~\cite{KL} on Sherali--Adams relaxations.
We bound the error by counting possible continuations on a sample, using a Rademacher
average in the sense of Bartlett and Mendelson~\cite{BM}.

Lifting arguments relate local consistency to nonnegative rank~\cite{GLMWZ,KMR}.
Pelleriti and Pokutta~\cite{PP} give exponential formulation lower bounds for sparse
parity systems, also for semidefinite lifts. To obtain the dependence on $p$ we
quantify the effect of replacing each Boolean variable by a comparison with a threshold.

\paragraph{Organization.}
Section~\ref{sec:problem} contains the results and examples needed to apply
them. Section~\ref{sec:ideas} explains the proofs.
Sections~\ref{sec:letters}--\ref{sec:weighted} give the algorithms and
formulations for a single contribution. Section~\ref{sec:threshold-lower}
proves the matching lower bounds. Sections~\ref{sec:counts},
\ref{sec:adaptive} and~\ref{sec:composition} treat successive cuts, recursive
cuts and the combination of the constructions, respectively.

\clearpage
\section{Using the framework}\label{sec:problem}

We use $[n]=\{1,\ldots,n\}$ and binary logarithms throughout unless we
write $\ln$. In Sections~\ref{sec:evaluate} and~\ref{sec:counterstatement}
an interval $(a,b]$ consists of positions $a+1,\ldots,b$ and a cut $j$
lies just after position $j$. In Section~\ref{sec:adaptivestatement} a
recursion processes a position $j$ itself and gives its two strict sides
to the children. We use $[a,b]$ for a set of positions including both
endpoints. Section~\ref{sec:jointstatement} relates the two conventions.

\subsection{Evaluating functions of interval sums}\label{sec:evaluate}

A single contribution per position suffices for arbitrary scores of the
two normalized sums at a cut. Use Theorem~\ref{t:tree} for a formulation
fixed before the objective is known and Theorem~\ref{th:dp} to find one
solution for a prescribed objective.

\subsubsection{Feasible solutions and interval functions}
There are $n\ge2$ positions. At position $j$ we choose $x_j$ from a finite set
$\mathcal A_j$. The choice contributes a number $r_j(x_j)\ge0$, common to all
intervals. A layered directed graph has layers $0,\ldots,n$ and arcs from layer $j-1$
to layer $j$ labeled by elements of $\mathcal A_j$. A solution $x$ is feasible if some
path from a designated initial to a designated final state has labels $x_1,\ldots,x_n$.
There may be several initial and final states. We assume a feasible path exists, which
we can check by reachability.

We use the variables
\[
      e_{j,a}(x)=\ind_{\{x_j=a\}} \qquad(a\in\mathcal A_j).
\]
For binary decisions $e_{j,1}(x)=x_j$. To keep the marginals of individual arcs, take
the arcs themselves as letters. Unrestricted choices require only one state per layer.
In the proofs we also call the layered graph an automaton, the choices letters and the
sequence $x$ a word.

Write $R(j)=\sum_{t=1}^j r_t(x_t)$, with $R(0)=0$. Each of $m\ge1$ queries specifies a
nonempty interval $(a_i,b_i]$ of positions and a scale $s_i>0$, with $0\le a_i<b_i\le
n$. For a cut $a_i\le j\le b_i$ put
\[
 u^L_{ij}=\pi\left(\frac{R(j)-R(a_i)}{s_i}\right),\qquad
 u^R_{ij}=\pi\left(\frac{R(b_i)-R(j)}{s_i}\right),\qquad
 \pi(z)=\min\{1,\max\{0,z\}\}.
\]
For each query $i$ we specify a nonempty finite list of cuts $j$ and functions indexed
by $\lambda$ at these cuts. We ask for the values
\[
       v_{ij\lambda}(x)=F_{ij\lambda}(u^L_{ij},u^R_{ij}).
\]
The functions $F_{ij\lambda}:[0,1]^2\to\mathbb R$ are $1$-Lipschitz in the maximum
norm. We call such a value a \emph{score} and its index $d=(i,j,\lambda)$ an
\emph{address}. Examples include $u$, $\min\{u,v\}$ and $|u-v|/2$. Taking $u$ at
$j=b_i$ gives the truncated sum on the entire interval. Queries may repeat an interval.

\subsubsection{Approximating the convex hull}
We wish to approximate the polytope
\[
        P_*=\operatorname{conv}\{(e(x),v(x)):x\text{ is feasible}\}.
\]
Each point $(e,v)$ of $P_*$ specifies the marginals and expected scores of one
distribution on feasible solutions. In particular, we evaluate the functions before
taking expectations.

Choose strictly positive weights $\mu_i$ with $\sum_i\mu_i=1$ and an exponent $1\le p\le\infty$.
For an error vector $z$ on the addresses let
\[
 \delta_i(z)=\max_{j,\lambda}|z_{ij\lambda}|,\qquad
 \|z\|_*=\|(\delta_i(z))_i\|_{p,\mu},\qquad
 B_*=\{(0,z):\|z\|_*\le\eps\},
\]
where $\|a\|_{p,\mu}=(\sum_i\mu_i|a_i|^p)^{1/p}$ for finite $p$ and
$\|a\|_{\infty,\mu}=\max_i|a_i|$. We require
\begin{equation}\label{eq:two}
                    P_*\subseteq Q_*+B_*,\qquad Q_*\subseteq P_*+B_*.
\end{equation}
Thus a point of either polytope has a counterpart in the other with the same $e$ and
score error at most $\eps$. We count inequalities in a linear system with auxiliary
variables projecting to $Q_*$. Equations are free.

\paragraph{Parameters and computation.}
Let $0<\eps\le1/2$ and $Q=1/\eps$.
Let $N$ be the sum of the numbers of positions, choices in the input tables, queries,
addresses, states and arcs. The size bounds apply to real data. For the construction
and running time bounds we assume rational data, with $p$ rational or infinite, and
exact rational evaluation of the functions on rational arguments in polynomial time. We
include all numerical data, the accuracy and the function descriptions in the input
length $\mathcal L$. Polynomial bounds use a fixed polynomial cost bound for the
evaluators. Exponential constants and polynomial degrees are independent of $p$ and
$\eps$.

\begin{theorem}[One formulation for all objectives]\label{t:tree}
For any layered graph, nonnegative contributions, interval queries, functions and
weights as above, put
\[
            L=\log(1+n/Q),\qquad \beta=\min\{p,L\}.
\]
There is a polytope $Q_*$ satisfying~\eqref{eq:two} with a linear formulation of size
\[
                       2^{O(Q\log(2+\beta))}\operatorname{poly}(N).
\]
Under the computational assumptions above we can construct a rational formulation in
time $2^{O(Q\log(2+\beta))}\operatorname{poly}(\mathcal L)$. Both bounds also hold with
$\min\{\beta,Q\}$ in place of $\beta$. The size bound is independent of the numerical
ranges of contributions and scales and of any objective coefficients.
\end{theorem}

For $p=1$ the size is $2^{O(Q)}\operatorname{poly}(N)$. For $p=\infty$ we can also use
$2^{O(Q\log(2Q))}\operatorname{poly}(N)$, irrespective of $L$. The proof of the latter
estimate in Section~\ref{sec:uniform} proves Theorem~\ref{t:tree} for $\beta>\sqrt Q$.
Section~\ref{sec:weighted} proves it for the remaining parameters.

\subsubsection{Using the formulation in another LP}\label{sec:reuse}

Suppose the coefficients on $e$ and $v$ are $c$ and $w$, respectively. Both may have
either sign. Write
\[
 f(x)=c\cdot e(x)+w\cdot v(x),\qquad
 \alpha_i=\sum_{j,\lambda}|w_{ij\lambda}|,\qquad W=\sum_i\alpha_i.
\]
Let $1/p+1/p'=1$, with $1/\infty=0$. The error allowance for $w$ is $\eps$ times
\[
             \|w\|_{*,{\rm dual}}=\|(\alpha_i/\mu_i)_i\|_{p',\mu}.
\]
Indeed, if $\delta_i(z)=t_i$, the largest value of $w\cdot z$ is $\sum_i\alpha_i t_i$,
attained by choosing every error in query $i$ with magnitude $t_i$ and the appropriate
sign. Under $\|t\|_{p,\mu}\le1$, H\"older's inequality gives the displayed dual norm.
For $1<p<\infty$ and $w\ne0$, equality holds for $t_i$ proportional to
$(\alpha_i/\mu_i)^{p'-1}$, normalized to have norm one. For $p=1$ put all the mass
$\mu_it_i$ on a maximizing index of $\alpha_i/\mu_i$. For $p=\infty$ take all $t_i=1$.
The case $w=0$ is immediate.

\begin{theorem}[Additional constraints and several objectives]\label{cor:reuse}
Let $P_*,Q_*$ satisfy~\eqref{eq:two}. For any polyhedron $H$ in the original marginals
$e$ and auxiliary variables $y$, any nonempty finite family of affine functions $a_r$
of $(e,y)$ and any signed score coefficients $w^r$, consider
\[
 \max\{\theta:(e,v)\in P_*,\ (e,y)\in H,\ 
           \theta\le a_r(e,y)+w^r\cdot v\quad\text{for all }r\}.
\]
Replacing $P_*$ by $Q_*$ preserves exactly the feasible pairs $(e,y)$. If the optimum
is finite, it changes by at most
\[
                      \eps\max_r\|w^r\|_{*,{\rm dual}} .
\]
\end{theorem}
\begin{proof}
Take a feasible point and choose a counterpart of $(e,v)$ by the first inclusion
in~\eqref{eq:two}. Keep $e,y$ and decrease $\theta$ by the displayed bound. The change
in each right-hand side is at most this amount by duality. In particular the
\emph{same} counterpart works for all $r$. The second inclusion gives the converse with
the same loss. This proves both assertions and also transfers infeasibility and
unboundedness.
\end{proof}

Conditions in $H$ constrain expectations. To require a property of every solution,
encode it in the layered graph. For instance, a distribution supported on sets of sizes
$b-1$ and $b+1$ can have expected size $b$. Counting to $b$ in the graph enforces size
$b$ in every realization. An arbitrary additional hard constraint involving $v$ need
not be preserved by~\eqref{eq:two}.

\paragraph{An equivalent criterion for proving the guarantee.}
A single objective without side constraints gives
\begin{equation}\label{eq:dual}
 \left|\max_{(e,v)\in Q_*}(c\cdot e+w\cdot v)-\max_x f(x)\right|
                      \le \eps\|w\|_{*,{\rm dual}}\quad\text{for all }c,w .
\end{equation}
Conversely, for a nonempty polytope $Q_*$,~\eqref{eq:dual} implies~\eqref{eq:two}. If a
point of $Q_*$ lies outside $P_*+B_*$, strict separation from this compact convex set
gives coefficients $(c,w)$ for which the value at that point exceeds $\max_x
f(x)+\eps\|w\|_{*,{\rm dual}}$. This contradicts~\eqref{eq:dual}. Interchanging the two
polytopes proves the other inclusion. Thus, for the proof, we may choose a different
distribution for each objective as long as $Q_*$ is fixed.

\paragraph{Choosing the norm.}
The following are the error bounds for a single objective.
\[
 \begin{array}{c|c|c}
 p=1 & p=2 & p=\infty\\ \hline
 \displaystyle\eps\max_i\frac{\alpha_i}{\mu_i} &
 \displaystyle\eps\biggl(\sum_i\frac{\alpha_i^2}{\mu_i}\biggr)^{1/2}&
 \displaystyle\eps W
 \end{array}
\]
If all contemplated objectives satisfy $\alpha_i\le\mu_i$ for every $i$, take $p=1$.
Each objective may distribute this weight differently over the cuts and functions. If
only $W\le1$ is known, $p=\infty$ suffices. For one prescribed objective with $W>0$,
drop zero-weight queries and use $p=1$ with $\mu_i=\alpha_i/W$ for error $\eps W$.

\paragraph{Changing units.}
Suppose $G$ is $D$-Lipschitz in the maximum norm on $[0,s_i]^2$ and we apply it to the
two sums truncated at $s_i$. For $D>0$ request $F(u,v)=G(s_i u,s_i v)/(D s_i)$. This
function is $1$-Lipschitz. Multiply the coefficient of $G$ by $D s_i$ when computing
$\alpha_i$. Constant functions can be included in the affine part of the objective.

\subsubsection{Tightness and a prescribed objective}
\begin{theorem}[Lower bound for truncated counts]\label{th:threshold-lower}
Let $1\le p\le\infty$ and $t=\min\{n,1/\eps\}$. For all sufficiently large $t$ there is
an instance on unrestricted binary words of length $n$ with at most $n$ distinct,
equally weighted intervals for which every LP lift satisfying~\eqref{eq:two} has at least
\begin{equation}\label{eq:sharp}
       2^{\Omega\left(t\log(2+\min\{p,\log(1+n/t)\})\right)}
\end{equation}
inequalities. Each query asks only for $\min\{1,\,\sum_{j\in I}x_j/s\}$ on an interval
$I$ with a positive integer scale $s$. The constants are absolute.
\end{theorem}

For binary words the matching upper bound follows from Theorem~\ref{t:tree} if $Q\le
n$. If $n<Q$, use one variable for the probability of each accepted word. This exact
formulation has at most $2^n$ inequalities. Thus the exponent in~\eqref{eq:sharp} is
tight up to absolute factors, allowing a polynomial factor in the size.

For example, for uniform error the worst-case exponent for binary decisions is of order
$Q$ at $n=\Theta(Q)$, $Q\log\log Q$ at $n=Q^2$ and $Q\log Q$ at $n=2^{\Theta(Q)}$.
Section~\ref{sec:threshold-lower} proves the lower bound independently of the upper bound.

For fixed $c,w$, maximizing $f$ over solutions is equivalent to maximizing the
corresponding linear function over $P_*$. In this case we can obtain a solution directly.

\begin{theorem}[Dynamic programming for a prescribed objective]\label{th:dp}
Under the computational assumptions of Theorem~\ref{t:tree}, given arbitrary signed
rational coefficients $c,w$, we can find a feasible solution $x$ with
\[
 c\cdot e(x)+w\cdot v(x)\ge
       \max_{x'\ {\rm feasible}}\{c\cdot e(x')+w\cdot v(x')\}-\eps\sum_d |w_d|
\]
in deterministic time $2^{O(Q)}\operatorname{poly}(\mathcal L)$, including the
coefficients in $\mathcal L$. The states and permitted transitions depend on $w$ only
through its absolute values. They are independent of $c$ and of the choice of the
$1$-Lipschitz functions.
\end{theorem}

Section~\ref{sec:letters} proves this result. The guarantee is additive. If
$\OPT\ge\gamma W$ for a known $0<\gamma\le1$, using accuracy $\gamma\eps$ gives value
at least $(1-\eps)\OPT$. In the absence of such a bound a small additive loss need not
imply a small relative loss.

\subsubsection{Length, endpoints and the number of queries}
\begin{corollary}[A bound independent of length]\label{cor:p}
For arbitrary lengths the optimal worst-case bound on formulation size, up to a
polynomial in $N$ of absolute degree, is
\[
                    2^{\Theta\big(Q\log(2+\min\{p,Q\})\big)}.
\]
\end{corollary}
\begin{proof}
The upper bound follows from Theorem~\ref{t:tree} since
$\min\{\beta,Q\}\le\min\{p,Q\}$. Conversely put $s=\min\{p,Q\}$ and $n=\lceil
Q2^s\rceil$ in Theorem~\ref{th:threshold-lower}. Then
$\min\{p,\log(1+n/Q)\}=\Theta(s)$. On these instances $N$ is polynomial in $n$. Every
fixed polynomial in $N$ contributes only $O(\log Q+s)=o(Q\log(2+s))$ to the exponent as
$Q$ grows, uniformly for $1\le s\le Q$.
Indeed, for $s\le\sqrt Q$ the numerator $\log Q+s$ is $O(\sqrt Q)$, whereas for larger
$s$ the denominator $Q\log(2+s)$ is $\Omega(Q\log Q)$.
\end{proof}

\begin{corollary}[Prescribed endpoints]\label{cor:endpoints}
Suppose all interval endpoints $a_i,b_i$ belong to a set of $A$ cuts, $2\le A\le n+1$.
Theorem~\ref{t:tree} holds with
\[
                  \beta_A=\min\{p,\log(1+A/Q)\}
\]
in place of $\beta$, even if every cut of each interval is queried. In particular we
may take $A=\min\{n+1,2m\}$ for $m$ queries. For $Q\le A\le n+1$ and sufficiently large
$Q$, the exponent $Q\log(2+\beta_A)$ is necessary up to absolute factors already for
binary words with at most $A$ truncated counts. The endpoints can be chosen from
\emph{any prescribed set} of $A$ cuts.
\end{corollary}

For instance, take $\lceil Q\rceil+1$ endpoints anywhere in a long sequence. Even for
uniform error the worst-case exponent is then $\Theta(Q)$. The upper bound uses the
number of distinct endpoints only within each group of intervals of comparable scale.
Appendix~\ref{sec:endpoints} gives this refinement and the proof.

\subsubsection{Selecting positions under several objectives}\label{sec:example}

We give an example in which the choice between Theorems~\ref{cor:reuse} and~\ref{th:dp}
matters. Select exactly $b$ of the $n$ positions, where $0\le b\le n$. Each query has a
demand $s_i$ and a nonempty set $J_i$ of interior cuts. At cut $j\in J_i$ we earn the
fraction of $s_i$ met on both sides. Use the binary alphabet with contributions zero
and one and the function $F_{ij}(u,v)=\min\{u,v\}$. A state of the layered graph gives
the number of positions chosen so far. We start at zero, add the chosen bit on each arc
and end at $b$. Thus the graph has $O(n(b+1))$ arcs.

First suppose that one cut $j_i$ is fixed per interval. With weights $\mu_i$ summing to
one, Theorem~\ref{th:dp} finds a set of size $b$ whose value is within $\eps$ of the
best set. Now suppose that we choose a distribution on sets of size $b$. An adversary
sees this distribution and chooses one cut per interval before we draw the set. We may
also be given bounds $\ell_t,u_t$ on the probability of selecting position $t$. The
objective becomes
\[
    \max_{\mathcal D}\ \sum_i\mu_i\min_{j\in J_i}
                  \E_{x\sim\mathcal D}\min\{u^L_{ij},u^R_{ij}\}.
\]
The constraints on $\mathcal D$ are $\ell_t\le\Prb_{\mathcal D}(x_t=1)\le u_t$ and
support on sets of size $b$.

We assume the probability bounds are feasible. With $P_*$ in place of $Q_*$ the
following LP is exact.
\[
\begin{aligned}
 \max\quad &\sum_i\mu_i y_i\\
 \text{subject to}\quad &(e,v)\in Q_*,\\
       &\ell_t\le e_{t,1}\le u_t && (1\le t\le n),\\
       &y_i\le v_{ij} && (1\le i\le m,\ j\in J_i).
\end{aligned}
\]
Indeed, for fixed $v$ the optimum over $y$ equals $\min_{(j_i)\in\prod_i
J_i}\sum_i\mu_i v_{ij_i}$. Each choice of cuts gives $\alpha_i=\mu_i$.
Theorem~\ref{cor:reuse} with $p=1$ therefore bounds the absolute error in the optimum
by $\eps$. We add only $2n+\sum_i |J_i|$ inequalities. The probability bounds and the
sets of allowed cuts can change without altering $Q_*$, provided we requested all the
cuts we use. The error remains $\eps$ if we add an arbitrary linear function of the
selection probabilities to the objective.

\paragraph{The order of choices.}
For a small instance, take $b=2$ and four positions and require the selected pair to be
consecutive. The graph accepts the words $1100,0110,0011$. Take the whole line, demand
one and cuts $1,2,3$. Only the pair $\{j,j+1\}$ earns one at cut $j$. For probabilities
$p_1,p_2,p_3$ of the three pairs, the objective is $\min_j p_j$. Since $p_1+p_2+p_3=1$,
this is at most $1/3$, attained by the uniform law. Adding $e_{1,1}=p_1\le1/4$ makes
$1/4$ optimal, attained by $(1/4,3/8,3/8)$. If the adversary could see the realized
pair, the value would be zero. Thus in this application we need the minimum of
expectations, and the guarantee concerns the LP value.

\subsection{Reusing counts at successive cuts}\label{sec:counterstatement}

A bound on the error of a score does not control how often a decision
based on that score changes. In this section we specify local tests for
the counters. We give lists of possible entries before we know the event
sets. The choice of an entry at a cut may depend on the entire sequence
of events. Section~\ref{sec:adaptivestatement} treats the case in which
one must update a state before later choices are revealed.

\subsubsection{Maintaining counters with few failed updates}
On $n$ positions let $\mathcal H_0\supseteq\cdots\supseteq\mathcal H_h$
be nested sets of events. Each query $i$ specifies an interval $(a_i,b_i]$,
a level $h_i\in\{0,\ldots,h\}$ and a nonnegative price $\omega_i$.
The cap at level $t$ is an integer $K_t\in[1,K]$. At every cut
$a_i\le j\le b_i$ we want the counts of events of $\mathcal H_{h_i}$ in
$(a_i,j]$ and $(j,b_i]$, each capped at $K_{h_i}$. Write $A_i(j),B_i(j)$
for proposed values in $\{0,\ldots,K_{h_i}\}$ and
$e_i(j)=\ind_{\{j\in\mathcal H_{h_i}\}}$. Charge a failure for each
violated equality
\begin{equation}\label{eq:countertests}
\begin{aligned}
 A_i(a_i)&=0,\qquad B_i(b_i)=0,\\
 A_i(j)&=\min\{K_{h_i},A_i(j-1)+e_i(j)\} &&(a_i<j\le b_i),\\
 B_i(j-1)&=\min\{K_{h_i},B_i(j)+e_i(j)\} &&(a_i<j\le b_i).
\end{aligned}
\end{equation}
Let $E_i$ be the number of failures for query $i$. If $E_i=0$, both
counters are correct at every cut of that query.

\begin{theorem}[Lists of counters]\label{th:counterlists}
Given the queries, caps, prices and $0<\rho\le1$, we can give at each cut
a list of pairs of counter vectors on its active queries. An entry uses
\[
       O\bigl(K(\log(2m)+(h+1)\log(2K/\rho))\bigr)
\]
bits, where $m$ is the number of queries. The lists are independent of
the event sets. For \emph{every} choice of nested sets we can select one
entry per cut such that
\begin{equation}\label{eq:counterprice}
                      \sum_i\omega_i E_i\le\rho\sum_i\omega_i .
\end{equation}
For rational data we can enumerate the lists in time polynomial in the
input length, $n,h,K$ and the number of candidate bit strings.
\end{theorem}

For example, with $h=O(\log n)$, fixed $K,\rho$ and prices $2^{h_i}$,
the lists have polynomial size and the total cost of failed updates is
at most $\rho\sum_i2^{h_i}$. To use the theorem in a layered graph, store a
list entry at each layer and evaluate the tests on successive layers.
Every path can be charged for its actual failures. The theorem guarantees
a choice with a small charge for each fixed sequence of events.

\paragraph{Example.}
Let the interval be $(0,6]$, with events at $1,4,6$ and cap three.
The following two proposals have the same maximum error. Bold entries
indicate the failed forward tests.
\[
\begin{array}{l|ccccccc}
\text{cut }j&0&1&2&3&4&5&6\\ \hline
\text{true count}&0&1&1&1&2&2&3\\
\text{first proposal}&0&1&\mathbf{2}&2&3&3&3\\
\text{second proposal}&0&1&\mathbf{2}&\mathbf{1}&\mathbf{3}&\mathbf{2}&3
\end{array}
\]
The first proposal counts a spurious event at step $2$. Its error
persists for four cuts but costs only one failure. At step $6$ the
true count catches up. The second proposal is wrong at only two cuts
and costs four failures. Thus a bound on the number of erroneous cuts
and a bound on the number of failed updates serve different purposes.

\paragraph{Decisions based on several counters.}
Suppose an interval chooses the bin with the smaller of two capped
counts, breaking ties in favor of the first bin. At each cut, the
algorithm adds the two counters of each bin and caps the sum. We would like to know when two
successive cuts can give different answers. We may also want to
identify the selected positions in the bin if there are few of them.

Allow $d$ streams of events, each nested as above. Query $i$ uses the
streams in $S_i\subseteq\{1,\ldots,d\}$ and specifies a level in each.
The caps may depend on the stream and level. Write $E_i$ for the
total number of failed tests of query $i$ over its streams.

Fix one such stream and level. Write $P_j$ for its exact number of
events through cut $j$, $C$ for its cap and $A_j,B_j$ for the two
proposed counters of the query. At cut $j$ report
\begin{equation}\label{eq:stable}
 T_j=\min\{C,A_j+B_j\}
 \quad\text{and, if }T_j<C,\quad
 (u_j,v_j)=(P_j-A_j,P_j+B_j).
\end{equation}
For exact counters below the cap, the events of the query have
indices $u_j+1,\ldots,v_j$ in this stream. We allow a symbol at
each index, shared by all queries at this level of the stream.
Two consecutive cuts must agree on each symbol they both report. Use integer indices
even for erroneous counters, with a fixed dummy symbol for indices
outside the stream. A decision is any fixed function of the reports
for the query, their symbols and the query data. This includes a
fixed rule for breaking ties.

\begin{corollary}[Simultaneous counters and changes of decision]\label{cor:stable}
Under the assumptions of Theorem~\ref{th:counterlists}, with at most
$h+1$ levels in each stream and all caps at most $K$, the joint
counter lists use
\[
 O\bigl(dK(\log(2m)+(h+1)\log(2K/\rho))\bigr)
\]
bits per entry. For every choice of the event sets there is a choice
of entries satisfying
\begin{equation}\label{eq:sparseprice}
              \sum_i\omega_i E_i\le \rho\sum_i |S_i|\omega_i .
\end{equation}
For \emph{every} choice of entries the decision of query $i$ changes
at most $E_i$ times between consecutive cuts of its interval.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{th:counterlists} to each stream using only the
queries that use it. Take the Cartesian product at each cut, using
one empty entry for a stream without queries. Summing the price
bounds counts $\omega_i$ once for each stream in $S_i$. This gives
\eqref{eq:sparseprice} even if the streams depend on the same choices.

Consider a step from $j$ to $j+1$ with increment $e$. If both updates
pass, then
\[
 T_j=\min\{C,A_j+e+B_{j+1}\}=T_{j+1}.
\]
Below the cap, $A_{j+1}=A_j+e$, $B_j=B_{j+1}+e$ and $P_{j+1}=P_j+e$.
Thus both indices in~\eqref{eq:stable} agree, as do the symbols.
At the cap only the total is reported. Hence a change of decision
requires a failed update in at least one stream of this query.
Different changes use different steps.
\end{proof}

If each query uses two streams, the right hand side of
\eqref{eq:sparseprice} is $2\rho\sum_i\omega_i$ irrespective of $d$.
The list bound counts only the counters. To obtain the indices in
\eqref{eq:stable} we also need the exact prefixes. When level $t$
takes every $\Delta_t$-th event of a base stream, one prefix per
stream suffices by integer division. All reported indices at a level
lie between $P_j-K$ and $P_j+K$. Thus we can retain the symbols in a
window of $2K+1$ places per level and check agreement on its overlap
with the preceding window. For a fixed alphabet this costs
$O(dK(h+1))$ additional bits.

\subsubsection{How many states do the counters require?}\label{sec:widthstatement}

\begin{theorem}[Width needed to remember the counters]\label{th:counterwidth}
Even at a single cut and with caps one, there are instances of size $N$
with $O(\log N)$ levels requiring
\[
                   2^{\Omega(\log N\min\{p,\log N\})}
\]
states under the following requirement. A state determines the proposed
forward counts. For each event sequence we may choose a distribution on
states. If $u_i$ is the probability of a wrong count, the unweighted
$L_p$ mean of the $u_i$ must be at most $1/8$, with the maximum for
$p=\infty$. This holds even when events at level $t$ are every $2^t$-th
event of level zero.
\end{theorem}

The lower bound also holds when $u_i$ is the probability of any failed
forward test through that cut. A wrong count requires a failed test.

The same limitation occurs if one asks only for a relative
approximation to ordinary counts in a single stream. We say an
estimate $y$ of a count $x$ is within a factor $c\ge1$ if
$x/c\le y\le cx$. In particular the estimate of zero must be zero.

\begin{corollary}[Relative estimates at one cut]\label{cor:relative}
For every fixed $c\ge1$, some families of intervals ending at a common
cut require $\Omega(\log^2 N)$ bits to report all their event counts
within a factor $c$. More generally, suppose that for each stream we
may choose a distribution on states. If the probabilities of failing
the factor-$c$ guarantee have unweighted $L_p$ mean at most $1/8$,
then $\Omega(\log N\min\{p,\log N\})$ bits are necessary in the
worst case.
\end{corollary}

The bounds of Theorem~\ref{th:counterwidth} and
Corollary~\ref{cor:relative} apply to states from which we can read
the individual answers. Theorem~\ref{th:threshold-lower} applies to
arbitrary LP lifts. In particular, a lower bound for reading the
counts need not apply to a dynamic program that optimizes their sum.

\subsubsection{Approximating several counts at a cut}\label{sec:multistatement}

Suppose each selected position is red or blue. At a cut we may want to match
selected red positions on the left with selected blue positions on the right.
The total numbers of selections on the two sides do not determine the size
of this matching. Even exact marginal distributions of the red and blue
counts separately need not determine its expected size. Take a red position
followed by a blue one, with a cut between them. Selecting both or neither
with equal probability gives expected reward $1/2$. Selecting exactly one,
uniformly, gives zero. The two individual count distributions agree.

Let each arc carry $d\ge1$ nonnegative integer contributions. Take arcs as
letters. Write $R_\ell(j)$ for the sum of contribution $\ell$ through
position $j$. For query $i$ give coordinate $\ell$ its own positive scale
$s_{i\ell}$. Replace the pair in Section~\ref{sec:evaluate} by
\[
  \left(\pi\left(\frac{R_\ell(j)-R_\ell(a_i)}{s_{i\ell}}\right),
        \pi\left(\frac{R_\ell(b_i)-R_\ell(j)}{s_{i\ell}}\right)
        \right)_{\ell=1}^d .
\]
A score is a $1$-Lipschitz function of these $2d$ arguments in the maximum
norm. We may choose a different function for each arc entering layer $j$,
using a fixed symbol at zero. Thus in the example we can also require the
position at the cut to be selected. As before, we take the maximum error
over the cuts and scores of each query before the weighted norm across
queries.

Let $N_+$ be $N+d$ plus the sum over positions of the largest
contribution of any arc in any coordinate at that position.
Set $\mathcal L_+=\mathcal L+N_+$. For polynomially bounded counts $N_+$
is polynomial in $N$ for fixed $d$. Theorem~\ref{t:tree} has no such
restriction on the numerical range.

\begin{theorem}[Several counts]\label{th:counts}
For the vector of counts above, there is one linear formulation satisfying
both inclusions in~\eqref{eq:two}, with exact arc marginals, of size
\begin{equation}\label{eq:countsize}
   N_+^{\,O\left(dQ\min\{\lceil p\rceil\log(2Q)+\log(2d),\,\log N_+\}\right)} .
\end{equation}
For $p=\infty$ use the second entry in the minimum. Under the computational
assumptions of Theorem~\ref{t:tree} we can construct it within the same
bound with $\mathcal L_+$ in place of $N_+$. For a prescribed signed
objective the guarantee of Theorem~\ref{th:dp} holds in deterministic time
$\mathcal L_+^{O(dQ\log(2dQ))}$.
\end{theorem}

For fixed $d$, $\eps$ and $p<\infty$, the formulation is polynomial in $N_+$.
The theorem for several counts allows joint functions of all the arguments.
For a single sum with a large numerical range, or for uniform error on a
single sum, the bound in Theorem~\ref{t:tree} is preferable.

\newpage
\subsection{Passing counts to both sides of a cut}\label{sec:adaptivestatement}

So far we have chosen contributions at positions and asked for sums over
intervals. We now choose intervals and ask for the load at a position.
Consider an interval $[\ell,r]$ containing $j$. When we decide at $j$ how
many copies to take, the left subproblem needs to know where these copies
start and the right subproblem needs to know where they end. We must update
both states before seeing the next choice.

Start with $[1,n]$. In a current interval $J=[a,b]$ choose a position
$j\in J$, called the pivot. Introduce a batch of intervals
$[\ell,r]\subseteq J$ with $\ell\le j\le r$, one at a time, each with a
nonnegative integer multiplicity. We call one copy a \emph{token}.
The batch may be empty. The children are $[a,j-1]$ and $[j+1,b]$, omitting
empty intervals. After the batch ends, each child can be processed using
its own state. The choice of the pivot, the order of the children and each
new interval and multiplicity may depend on all previous reports.

For $z\in J$ let $P_J(z)$ count the tokens covering $z$ introduced at
ancestor pivots to the left of $J$. Define $S_J(z)$ in the same way for
ancestor pivots to the right. Their intersections with $J$ are prefixes
and suffixes, respectively. If the batch at $j$ contains $q$ tokens in
total, the final load at $j$ is
\[
                        P_J(j)+S_J(j)+q .
\]
Indeed, no descendant can introduce an interval containing $j$.

\begin{theorem}[Two-sided counts at adaptive cuts]\label{th:adaptive}
Let $C\ge1$ be an integer and $h=\ceil{\log_2 n}$. There is a deterministic
rule that updates both child states upon each insertion. From the state of
$J$ we can read bounds
\[
  \underline P_J\le P_J\le\overline P_J,\qquad
  \underline S_J\le S_J\le\overline S_J
\]
with $\underline P_J,\overline P_J$ nonincreasing and
$\underline S_J,\overline S_J$ nondecreasing. Simultaneously for all $J$
and $z\in J$,
\begin{equation}\label{eq:adaptivewidth}
 (\overline P_J-\underline P_J)(z)+
 (\overline S_J-\underline S_J)(z)\le Ch .
\end{equation}
For each token $I$ introduced at $j$ there are intervals
$j\in I^{\rm in}\subseteq I\subseteq I^{\rm out}$ fixed at insertion
whose counts realize all the lower and upper bounds, respectively.

If $\overline P_J(j)+\overline S_J(j)+q\le T$ at every pivot, each state uses
\begin{equation}\label{eq:adaptivebits}
              O\bigl(\log(2n)+(1+T/C)\log(2C)\bigr)
\end{equation}
bits. Both upper profiles are then at most $T$ everywhere. With a bound
$T$ on the true loads one may replace $T$ in these space and profile bounds
by $T+Ch$. Queries, splits and insertions take time polynomial in the state
length and the bit length of the parameters and the operation, including
binary multiplicities.
\end{theorem}

For instance, take the midpoints of the two reported ranges, divide by
$D>0$ and truncate at one. Any $1$-Lipschitz function of the two normalized
counts in the maximum norm then has error at most $Ch/(2D)$.
For a capacity test we can use the sum of the upper bounds and add the
current batch size exactly. In both applications the error bound holds for
every history, independently of the depth of the recursion.

\paragraph{A gap between two pivots.}
On $[1,8]$ process position 3 first and take one copy each of $[2,5]$
and $[1,8]$. In the right child process position 7 and take two copies
of $[5,8]$. The gap $J=[4,6]$ now has
\[
 P_J=(2,2,1),\qquad S_J=(0,2,2),\qquad P_J+S_J=(2,4,3).
\]
The copy of $[1,8]$ covers both pivots. It contributes once to $P_J$
and never to $S_J$. The two copies of $[5,8]$ enter $S_J$ in the gap
and the prefix count of the continuation $[8,8]$ in the same update.
Section~\ref{sec:sweepexample} gives the bounds for a sweep with
recursive calls in the gaps.

\newpage
\subsubsection{Changing the unit of a token}
Suppose each token at scale $s>0$ contributes $s/L$, for fixed $L>0$.
We may pass to a new scale $t\ge2s$ on entering a child $J$. We keep
two nonnegative functions $F,G$ for earlier scales, initially zero,
with $F$ nonincreasing and $G$ nondecreasing. At the same scale we simply
restrict them to the child. When changing scales, let $P_J,S_J$ count
the tokens of the departing scale. We can also add exact contributions
$D^-,D^+$ on $J$, nonnegative and respectively nonincreasing and
nondecreasing, each accounted for once. With $\delta>0$ and
$[u]_t=\delta t\lceil u/(\delta t)\rceil$, pass
\begin{equation}\label{eq:adaptivescale}
 F'=\bigl[F|_J+(s/L)\overline P_J+D^-\bigr]_t,\qquad
 G'=\bigl[G|_J+(s/L)\overline S_J+D^+\bigr]_t .
\end{equation}
Start a fresh state with no local tokens at $t$.

\begin{corollary}[Changing scales]\label{cor:adaptscales}
At a pivot $j$ of scale $t$ the estimate
\[
         F(j)+G(j)+(t/L)\bigl(\overline P_J(j)+\overline S_J(j)+q\bigr)
\]
exceeds the true load by an amount in
$\bigl[0,2t(Ch/L+2\delta)\bigr]$. Here the load uses the given token
multiplicities at their original scales and all exact contributions.
If each function passed at scale $t$ is at most $Bt$, the pair takes
$O((1+B/\delta)\log(2n))$ bits besides the parameters.
\end{corollary}

\subsubsection{Imposing capacities at every position}\label{sec:capacitystatement}

Consider a recursion on $[1,n]$ with a finite list of states and rules.
A state specifies its nonempty interval $J$ and may carry other data.
At a state choose a rule specifying a pivot $j\in J$, a batch of intervals
as in Theorem~\ref{th:adaptive}, and one state for each nonempty child.
Each batch is a list of intervals with integer multiplicities given in binary.
We may also specify a batch by a finite acyclic graph local to the rule.
A path from its source to a terminal lists the insertions in order.
The rule fixes the pivot before the first insertion. The terminal may
specify the child states. An empty batch is allowed.

A derivation starts at an allowed root state on $[1,n]$ and makes these
choices recursively. Its output is the sum of prescribed vectors on
the chosen rules and batch arcs. In particular we may record the
multiplicities of the selected intervals. Let $P_{\rm rec}(u)$ be the
convex hull of the outputs of derivations with load at most $u_j$
at every position $j$. A negative capacity makes this hull empty.
Write $\ind$ for the all-ones vector.
Let $M$ count the states, rules, listed insertions and the vertices
and arcs of all batch graphs.

\begin{corollary}[Capacity constraints]\label{cor:capacity}
Let $u\in\mathbb Z_{\ge0}^n$, $T=\max_j u_j$, $C\ge1$ an integer and
$h=\ceil{\log_2 n}$. There is an LP lift with projection $R$ satisfying
\begin{equation}\label{eq:rec-capacity}
     P_{\rm rec}(u-Ch\ind)\ \subseteq\ R\ \subseteq\ P_{\rm rec}(u)
\end{equation}
and with at most
\[
           M\,2^{O\left(\log(2n)+(1+T/C)\log(2C)\right)}
\]
inequalities. For rational outputs we can construct it within the same
bound times a polynomial in the input length.
\end{corollary}

The right inclusion concerns a distribution supported on feasible
derivations. Imposing capacities on the expected loads alone would allow
a distribution to violate a capacity with positive probability.
The left inclusion specifies which derivations the construction is
guaranteed to retain. Both statements concern the same LP, independently
of the objective.

\newpage
\subsection{Combining the constructions}\label{sec:jointstatement}

A recursion may choose a word by concatenating solutions of smaller
intervals. A second algorithm may read the same word from left to right.
Agreement on letter marginals alone does not ensure that the two
algorithms use a common distribution on words. For example, choosing
uniformly from $00,11$ or from $01,10$ gives the same marginals.

\subsubsection{An interval recursion and a layered graph}

Consider a finite acyclic recursion with a set of allowed root states.
A rule at a state gives an ordered list of parts. A part is either one
letter or one occurrence of a child state. A derivation chooses a rule
at each occurrence and concatenates the words of its parts in order.
An empty list spells the empty word. Acyclicity means that the states
can be ordered so that every child precedes its parent.

\begin{theorem}[A common word]\label{lem:commonword}
Let the recursion have $s$ states and $t$ rules with at most $r$ parts
per rule. Let a layered graph have $V\ge1$ vertices and maximum
outdegree $\Delta$, counting parallel arcs. Pairs consisting of a
derivation and an accepting path spelling its word have an acyclic
recursion with at most
\[
           sV^2\ \text{ states}\qquad\text{and}\qquad
           tV\max\{V,\Delta\}^{r}\ \text{ rules}.
\]
Additive outputs on the original rules and arcs remain additive.
Their joint convex hull has a formulation with at most one inequality
per new state and one per new rule. If the interval of each state and
the position of each part are prescribed, we can replace $V$ in the
bounds by the maximum number of vertices in a layer.
\end{theorem}

For fixed $r$ this costs a polynomial factor in the size of the graph.
We may therefore use a graph of counter lists in an interval recursion
without keeping the list entries at interior cuts in its states.

\subsubsection{Two kinds of scores on one path}

We can also combine the two formulations. From the arc marginals of
the graph carrying the counters we can read both the vector estimates
and the mean price of failed updates.

\begin{corollary}[Using both kinds of scores on one path]\label{cor:compose}
On the same layered graph specify scalar scores as in Theorem~\ref{t:tree}
and vector scores as in Theorem~\ref{th:counts}. The intervals, weights,
norms and accuracies may differ. There is one LP approximating both score
vectors in both directions under a common distribution, with exact original
arc marginals. If the vector construction uses a graph of size $S$, the
size bound is that of Theorem~\ref{t:tree} with an additional factor
polynomial in $S$. For a prescribed objective with scalar and vector
coefficients $w^s,w^v$ we can return a path with additive loss at most
\[
                 \eps_s\sum_a |w^s_a|+\eps_v\sum_a |w^v_a|.
\]
The time is that of Theorem~\ref{th:dp} for accuracy $\eps_s$ times
a polynomial in the time for the vector objective at accuracy $\eps_v$.
\end{corollary}

\newpage
\subsubsection{Selecting positions and serving intervals}\label{sec:mixedstatement}

Suppose we open facilities at some positions on the line. A request can be
served if its interval contains an open facility. Its reward may depend on
how many facilities we open in the interval. Serving it uses one unit of
capacity at \emph{every} position of the interval.

Let $A_{ij}=\ind_{\{j\in I_i\}}$ for $m$ nonempty intervals $I_i=(a_i,b_i]$
on $[n]$. A path in a given layered graph spells the binary word $x$ of
open positions. Write $e$ for its arc incidence vector and
$y\in\{0,1\}^m$ for the requests we serve. With integer capacities $u_j\ge0$
we require
\[
           y\le Ax,\qquad A^\top y\le u .
\]
Thus $Ax$ counts open positions in the requests, and $A^\top y$ counts
served requests at the positions. For scales $s_i>0$ and $1$-Lipschitz
functions $f_i:[0,1]\to[0,1]$ put
\[
       v_i=y_i f_i\left(\pi\left(\frac{(Ax)_i}{s_i}\right)\right).
\]
The function $f_i(u)=u$ gives~\eqref{eq:opening}. We seek the
expectation of the product. Knowing the expectations of its two
factors does not suffice.

Let $P(u)$ be the convex hull of these $(e,x,y,v)$, with the convention that
a negative capacity makes the hull empty. Use weights $\mu_i>0$ summing to
one, $1\le p\le\infty$ and $Q=1/\eps$ as above. Write
$B=\{(0,0,0,z):\|z\|_{p,\mu}\le\eps\}$. Here $N$ counts positions,
requests, vertices and arcs of the input graph, and $\mathcal L$ includes
the capacities and $C$ in binary.

\begin{theorem}[Both directions of the incidence matrix]\label{th:mixed}
For an integer $C\ge1$ put $h=\lceil\log n\rceil$ and $T=\max_j u_j$.
There is one linear formulation with projection $R$ such that
\[
         P(u-Ch\ind)\subseteq R+B,\qquad R\subseteq P(u)+B .
\]
The formulation has size at most
\[
  2^{O((1+T/C)\log(2C))}
    N^{O\left(Q\min\{\lceil p\rceil\log(2Q),\,\log N\}\right)} .
\]
For $p=\infty$ use the second entry in the minimum. Under the computational
assumptions of Theorem~\ref{t:tree} we can construct it within the same
bound with $\mathcal L$ in place of $N$.

Under the same assumptions, for the objective $F=\sum_i\mu_i v_i$ we can construct
an acyclic recursion with additive output $H$ in time
\[
          2^{O((1+T/C)\log(2C))}\,
                 \mathcal L^{O(Q\log(2Q))}.
\]
Every derivation yields a solution at capacities $u$ with
$H\le F+\eps/4$. Each solution at capacities $u-Ch\ind$ has a
derivation with $H\ge F-3\eps/4$. Each derivation uses $O(n+m)$ rules.
\end{theorem}

Both inclusions preserve the marginals of the original arcs, the open
positions and the served requests exactly. Every point of $R$ has a
counterpart supported on solutions obeying all the original capacities.
The loss of $Ch$ units applies only to the solutions against which we
compare. If any $u_j<Ch$, the first inclusion is vacuous.
To find one solution
we maximize $H$ by dynamic programming.

For example, with $C=1$ and $u_j=\lceil h/\eps\rceil$ for every
$j$, the capacity loss is at most an $\eps$ fraction at each position.
For fixed $\eps$ and finite fixed $p$ the formulation then has polynomial
size.

\newpage
\subsubsection{Comparison with the original capacities}\label{sec:thinning}

What does the slack in Theorem~\ref{th:mixed} cost us? For the requests
in~\eqref{eq:opening} we can answer this question without knowing which
facilities are open. Fix $0<\eta<1$ and put
\[
  S_\eta(e,x,y,v)=\bigl(e,x,(1-\eta)y,(1-\eta)v\bigr).
\]

\begin{corollary}[Serving requests at the original capacities]\label{cor:serve}
Suppose $\eta u_j\ge Ch$ for every $j$. Then
\[
  S_\eta P(u)\subseteq P(u-Ch\ind)\subseteq R+B,
  \qquad R\subseteq P(u)+B .
\]
Let $\OPT$ be the maximum of $\sum_i\mu_i v_i$ at capacities $u$.
Under the computational assumptions of Theorem~\ref{th:mixed}, a
deterministic algorithm finds a path and a feasible set of requests of
reward at least $(1-\eta)\OPT-\eps$ in time
\[
          2^{O((1+T/C)\log(2C))}\,
                 \mathcal L^{O(Q\log(2Q))}.
\]
\end{corollary}

\begin{proof}
Fix a solution at capacities $u$ and keep its path. Consider the polytope
\[
        0\le z\le y,\qquad A^\top z\le u-Ch\ind .
\]
It contains $(1-\eta)y$ since $(1-\eta)u\le u-Ch\ind$. All its vertices
are integral. Indeed, expand a square subdeterminant of the constraint
matrix along rows from the bounds, obtaining zero or, up to sign, a
minor of $A^\top$. Keep the selected rows in position order. The ones
in every column are consecutive. Subtract the preceding row from each
row except the first, working from bottom to top. Each column now has
at most one $+1$ and at most one $-1$. If all columns have two nonzero
entries, the rows sum to zero. Otherwise expansion along a column with
at most one entry proves by induction that the determinant is $0$ or
$\pm1$. The right hand sides are integral, so the vertex claim follows
by Cramer's rule.

Consequently there is a distribution on subsets of the served requests
with mean $(1-\eta)y$ and the smaller capacities. Each retained request
still earns its full reward since the path did not change. The mean
reward vector is $(1-\eta)v$. Taking mixtures proves the first inclusion.
The other two follow from Theorem~\ref{th:mixed}.

For the algorithm, maximize the additive output $H$ of
Theorem~\ref{th:mixed}. The first inclusion shows that some solution at
the smaller capacities earns at least $(1-\eta)\OPT$. Hence for a
maximizing derivation the true reward $F$ satisfies
\[
           F\ \ge\ H-\eps/4
             \ \ge\ (1-\eta)\OPT-3\eps/4-\eps/4 .
\]
This derivation respects the original capacities.

Process the states in child-before-parent order. At each state take the
maximum over its rules of the local value plus the values of the
children, counting occurrences. Ignore rules with an infeasible child.
Induction on the order proves optimality since choices at distinct
child occurrences are independent. Following maximizing rules from a
best allowed root recovers the path and requests. After discarding
states that occur in no complete derivation, each value is the sum of
$O(n+m)$ rational outputs. The arithmetic thus costs polynomial time
in the lengths of the outputs and the input. With the local evaluations
of Theorem~\ref{th:mixed} this gives the stated bound.
\end{proof}

The counter lists, the width bounds and the graph for several counts
are proved in Section~\ref{sec:counts}. Section~\ref{sec:adaptive} proves
the adaptive-cut theorem and its two corollaries. Section~\ref{sec:composition}
proves Theorem~\ref{lem:commonword}, Corollary~\ref{cor:compose} and
Theorem~\ref{th:mixed}.

\clearpage
\section{Main ideas}\label{sec:ideas}

We first explain why the scalar formulation can be much smaller than a
table of exact continuation values. Section~\ref{sec:ideas-cuts} then
explains the two kinds of counters and how to use them together.

We return to the example of Section~\ref{sec:example}. Even with a common demand and a
prescribed cut, a table of exact continuation values can distinguish exponentially many
prefixes.

\subsection{Which positions do we have to remember?}
Take three blocks of $r$ positions, select exactly $r$ positions and score the
intervals $(a,2r]$ for $0\le a<r$ at their common cut $r$. Each interval has demand $r$
and weight one. Restrict attention to prefixes with $k=\lfloor r/2\rfloor$ selected
positions in the first block. The second block may contain any number $t$ of selections
between zero and $k$. We can put the remaining $r-k-t$ selections in the last, unscored
block.

Let $S_a$ count the selected positions in $(a,r]$. The value of a continuation with $t$
selections in the second block is
\[
          G(t)=\frac1r\sum_{a=0}^{r-1}\min\{S_a,t\}.
\]
It determines the entire prefix. Indeed, for $1\le t\le k$,
\[
             r\bigl(G(t)-G(t-1)\bigr)=|\{a:S_a\ge t\}|
\]
is the position of the $t$th selected element counted from the right in the first
block. Since $G(0)=0$, distinct prefixes give different functions even up to an
additive constant. A left-to-right dynamic program representing every prefix by its
exact continuation values up to such a constant needs at least $\binom{r}{k}$ states at
this cut.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.18cm,y=.59cm,font=\normalsize]
\foreach \x/\bit in {0/1,1/0,2/1,3/0}{
  \draw[ink!60] (\x,0) rectangle (\x+1,1);
  \node at (\x+.5,.5) {$\bit$};
}
\filldraw[fill=ink!4,draw=ink!45] (4,0) rectangle (8,1);
\draw[accent,very thick] (4,-.14)--(4,1.22);
\node at (6,.5) {$t$ ones in block two};
\foreach \x/\h in {0/2,1/1,2/1,3/0}{
 \filldraw[draw=ink!60,fill=ink!10] (\x,-.75) rectangle (\x+1,-.75-\h);
}
\fill[accent!28] (0,-1.75) rectangle (1,-2.75);
\draw[accent] (0,-1.75) rectangle (1,-2.75);
\draw[ink!55] (0,-1.75)--(3,-1.75);
\draw[ink] (0,-.75)--(4,-.75);
\foreach \x in {0,1,2,3}{\node at (\x+.5,-.35) {$\x$};}
\node[left] at (0,-.35) {$a$};
\node[left] at (0,-1.25) {$t=1$};
\node[left] at (0,-2.25) {$t=2$};
\node[right] at (4.25,-1.25) {$4(G(1)-G(0))=3$};
\node[right] at (4.25,-2.25) {$4(G(2)-G(1))=1$};
\end{tikzpicture}\par\smallskip

\parbox{.9\linewidth}{\normalsize\refstepcounter{figure}\textbf{Figure \thefigure.} The first two blocks for $r=4$.
Column $a$ has height $S_a$. The lengths of the rows recover the positions of the ones
in the prefix.}
\end{minipage}\end{center}

This also suggests how to approximate the counts. If we record only every tenth
selected position, ten times the number of records up to an endpoint differs from the
count there by at most nine. Moving a recorded position can affect a comparison only at
cuts that it passes. Thus we can move it a long way if these cuts carry little weight.

Two difficulties remain. First, the demands can differ by an arbitrary factor. Second,
even $q$ selected positions give $\binom nq$ possible lists. We need an exponent of $n$
independent of $q$.

\paragraph{Different demands.}
Partition the range of cumulative sums into blocks of length $S$, the least power of
two at least as large as the demand. If the two ends of a sum lie in blocks with an
entire block between them, the normalized truncated sum is one. Hence, at this scale,
only a block and its immediate neighbors matter. Subdivide the range by repeated
bisection. The blocks for different demands now belong to one tree. Neighboring blocks
can meet high in this tree. A uniform shift makes the probability that a given cut
needs $k$ or more steps to meet the neighbor in a prescribed direction at most
$2^{1-k}$. We can spend fewer bits on these comparisons.

\paragraph{Many positions.}
In a block of length $S$ record where the cumulative sum crosses each multiple of $S/q$
relative to its origin. These positions are ordered, even if a single choice crosses
several thresholds. We call them marks. For a known objective we can round the
positions on a grid adapted to the absolute coefficients. A sorted list of $q$ cells
among $2q$ possibilities has $\binom{3q-1}{q}<2^{3q}$ choices. As we descend the tree,
each child verifies only the marks whose thresholds lie in its half. The lengths of
these lists decrease geometrically. Section~\ref{sec:letters} uses this observation to
keep all lists at a state in $O(Q+\log N)$ bits.

\subsection{Postponing the choice of comparisons}
In the LP for the adversarial example, we know the weight $\mu_i$ of each interval. We
do not know which of its cuts will receive that weight. A grid chosen for one set of
cuts can be useless for another set. We include information about many possible
comparisons in the LP. Only when proving~\eqref{eq:dual} do we choose a small
collection of them for the given objective.

Two facts make this possible. First, the event that exactly $s$ marks precede a cut is
determined by the two marks bracketing the cut, with sentinels at the ends. For a
function of the two sums we need the two endpoints and the cut, so six exact positions
suffice to evaluate a proposed combination of counts. Second, to obtain a distribution
over whole solutions, we can use less precise information about many marks
simultaneously. We keep the answers to short tests of their positions. We compare both
the LP value and the value on the sampled solution with the value computed from these
answers.

\paragraph{Consistency.}
For each legal tree write down the indicators of its possible local answers. We ask for
a nonnegative vector in the affine hull of these vectors, subject to additional
inequalities for the shifts. This preserves all identities between the local answers.
In particular, two different ways of computing the mass of a test give the same result.
We can compute the equations of the affine hull by counting trees passing two tests at
a time. The coefficients expressing an LP point as an affine combination may be
negative. Accordingly we use this representation only to prove identities. Before
estimating errors we construct a probability distribution from the nonnegative local
masses. Section~\ref{sec:walk} gives the construction.

\paragraph{Average and uniform error.}
For uniform error the short tests use $O(Q\log Q)$ bits in addition to the polynomial
part of the description. For weighted average error we can use the prescribed weights
of the intervals to locate their endpoints more accurately where it matters. The
intervening cut is still unknown. We pass samples of the information on the endpoints
down the tree until the sum at the cut is known. Theorem~\ref{th:renew} bounds the cost
of decreasing the sample size in terms of the number of distinct continuations on a
sample. Here the possible cumulative sums are ordered. This makes the loss small enough
to use $O(Q)$ bits for fixed $p$. Sections~\ref{sec:uniform} and~\ref{sec:weighted}
give the two bounds.

\subsection{Why the dependence on the norm is necessary}
Partition the positions into blocks and consider solutions choosing one position per
block. A prefix of block $i$ gives a bit $z_i$ indicating whether we chose a position
in the prefix. The interval from just after this prefix to the end of a chosen prefix
of block $j>i$ contains $j-i-z_i+z_j$ selected positions. Truncating at $j-i$ leaves a
deficit of one exactly for $(z_i,z_j)=(1,0)$. Thus the truncated count and a linear
term give the product $z_i z_j$.

Include the intervals for all prefix choices in advance. By changing only the
objective, we can now test a quadratic function of the bits for many different choices
of thresholds. Each objective uses a small fraction of the available counts. Under
average error the entire error allowance can be concentrated on this fraction. Under
uniform error we can afford many more thresholds. Section~\ref{sec:threshold-lower}
turns this distinction into the lower bound of Theorem~\ref{th:threshold-lower}.

\subsection{What has to survive a cut?}\label{sec:ideas-cuts}

Suppose the open positions of~\eqref{eq:opening} form a binary word.
There are two reasons to remember an endpoint. To evaluate the reward
of a request at position $j$, we need the number of openings between
its left endpoint and $j$, and between $j$ and its right endpoint.
To evaluate the load at $j$, we need to know how many of the requests
accepted elsewhere still reach $j$. These tasks lead to different
ways of measuring the error.

\paragraph{Counting a wrong update once.}
Consider an interval with one opening. Moving the opening one position
in a proposed word changes a prefix count at only one cut. Moving it
farther changes the count at many cuts, but in both cases only two
updates disagree with the original word. The latter observation is useful
when we pay for changing a decision. At a fixed scale we describe the
most recent openings by their order relative to the starts of the
active intervals. Rounding this order may move an opening across many
starts. We arrange that for a given start, an extra opening can enter
and leave the proposed count only once during its lifetime. We can
then bound the cost of the failed updates by charging pairs consisting
of an opening and a start. Section~\ref{sec:counts} treats all scales
simultaneously.

\paragraph{Bounding a wrong answer at every position.}
Suppose instead that the algorithm has accepted some intervals and is
about to process a subinterval $J$. Each previous acceptance reaching
$J$ contributes on a prefix or a suffix of $J$, possibly on all of $J$.
We can round a prefix endpoint to the right and a suffix endpoint to
the left to obtain upper bounds on all loads. Rounding anew at every
cut could accumulate an error proportional to the depth.

We fix a dyadic cell for each relevant endpoint when the interval is
accepted. At any later position $z$ an endpoint is ambiguous only if
its cell contains $z$. All ambiguous cells therefore lie on a single
root-to-leaf path. We give both kinds of endpoints a common allowance
at each node. A split restricts the old reports exactly and inserts the
new endpoints into the two children. Section~\ref{sec:adaptive} uses
this invariant to obtain simultaneous bounds for every history.

\paragraph{Where the two constructions meet.}
When we accept a request we know which open position is responsible
for the offer. We need the number of openings in its entire interval,
including positions whose choices belong to the children. The graph
of Section~\ref{sec:countsgraph} can propose the two counts at this cut.
We prescribe the graph vertices delimiting each child's word. As a result,
the proposed counts are checked along precisely the word produced by the
recursion. The estimate of the reward incurs the charge for failed
updates. The capacity test uses the upper load bound independently of that
charge. This is the reason for combining the recursion and the graph
before taking their convex hull in Section~\ref{sec:composition}.

\section{A dynamic program for a prescribed objective}\label{sec:letters}

For the selection problem of Section~\ref{sec:example} we can remember the number of
selected positions in a prefix by adding a counter to the state of the layered graph.
To evaluate an interval ending at the current position we also need the value of the
counter at the beginning of that interval. Many such values may be needed. We use the
inverse description. For selected values of the counter we record where it first
attains or exceeds that value. We can move such a position across many cuts if the
total cost of the affected comparisons is small.

We first describe the tree that determines which positions to record. We use it both in
Theorem~\ref{th:dp} and in the linear formulations. The rounding of positions in
Section~\ref{sec:dp} uses the given objective.

\subsection{A tree of cumulative sums}

In the binary example with integer demands between one and $n$, put $H=\lceil\log
n\rceil$. For an integer $0\le C<2^H$, call $r(j)=C+R(j)$ the \emph{rank} of the cut at
position $j$, where $R(j)$ is the prefix count. The shift $C$ leaves all differences
unchanged. Bisect $[0,2^{H+1})$ recursively down to unit intervals and keep the nodes
whose intervals contain at least one rank. The cuts at a retained node are consecutive
since the ranks are nondecreasing. To distinguish these positions in $[0,n]$ from
values of the counter we call them \emph{physical cuts}.

\paragraph{Local choices.}
A node of height $t$ has a half-open rank interval of length $2^t$ and a nonempty
interval $[l,u]$ of physical cuts. The root has height $H+1$ and cuts $[0,n]$. At a
node of positive height we can send all cuts to either child, recording which half they
occupy. Alternatively we split the cuts into $[l,j-1]$ and $[j,u]$ with $l<j\le u$, in
the left and right child respectively, and choose the letter at position $j$. At a leaf
choose letters of zero contribution in positions $l+1,\ldots,u$. Every pair of
successive cuts either separates at a unique split or lies in a single leaf. Thus each
letter is chosen just once. The left and right turns on the path from the root to a
leaf specify the binary digits of the common rank of its cuts, including leading zeros.

A \emph{state} records the height, the physical interval and the information shared
with the parent. A transition consists of a state, a local choice and the child states.
We also call this collection a \emph{tuple}. To enforce feasibility we include in each
state the two vertices of the layered graph at layers $l,u$. A binary split joins the
two paths of its children by the arc for letter $j$. A unary node inherits both
vertices. A leaf takes a path between them with the indicated zero contributions,
possibly an empty path. At the root we require initial and final vertices.
Concatenation gives an accepted solution. Conversely, cutting an accepting path
according to the tree supplies the required vertices.

For general contributions a rank may require more bits than we can afford in a state.
The following reduction bounds the height of the tree and allows us to check a gap
between consecutive ranks using only a few of its leading digits. We give its proof in
Appendix~\ref{sec:numbers}.

\begin{lemma}[Checking the gaps]\label{lem:gaps}
For accuracy $\eps$ one can assign a nonnegative integer contribution to every
available letter at every position and rescale the queries so that $1\le s_i\le 2^H$
and $\sum_j X_j\le 2^H$ for $H=O(m\log(nQ))$, where $X_j$ is the contribution of the
chosen letter. With $O(\log(H+2)+\log Q)$ additional bits per state, local checks give
the following guarantees.
\begin{enumerate}
\item Every accepted solution and every integer shift $0\le C<2^H$ give a permitted
tree with ranks $r(j)=C+\sum_{a=1}^j X_a$.
\item In every permitted tree, evaluating any requested score with the rank differences
and the rescaled query changes its value by at most $3\eps/8$ from its original value
on the solution.
\end{enumerate}
\end{lemma}

We use $s_i$ for the current scale also after a change of units. At a leaf, zero
contribution henceforth means $X_j=0$. We call the shifted trees in the first assertion
\emph{exact trees}. In other permitted trees the rank gaps need only pass the local
checks. The cost of the scores on such trees is controlled by the second assertion.

\subsection{Neighbors at the scale of a query}

Set $h_i=\lceil\log s_i\rceil$ and $S_h=2^h$. At height $h=h_i$ we have $S_h/2<s_i\le
S_h$. Call each occupied node at that height a \emph{block}. Two blocks are neighbors
when their rank intervals touch. If a whole rank interval of length $S_h$ separates two
blocks, a sum between them is already saturated, even if the intervening interval is
empty.

A query compares the cut $j$ with its two endpoints $a_i,b_i$, which we call its
\emph{anchors}. We need only a single block or a pair of neighbors for either
comparison. Call each singleton or unordered pair of neighbors an \emph{interaction}.
Its distance $k$ is zero for a singleton. For neighbors $k$ is the height of their
least common ancestor minus $h$. Adjacent blocks may have a distant common ancestor. A
uniform shift makes this unlikely.

\paragraph{The resolution.}
Suppose we use $q_k$ subdivisions for a comparison at distance $k$, with error of order
$1/q_k$. If a fixed cut needs such a comparison with probability $O(2^{-k})$, its
expected error is of order $\sum_k 2^{-k}/q_k$. We can therefore decrease $q_k$
geometrically and still obtain error $O(1/q_0)$. Let $q_0$ be the least power of two at
least $2^{18}Q$ and put
\[
 q_k=q_0\,2^{-\lfloor k/2\rfloor},\qquad K=2(\log q_0+1).
\]
The large constant pays for the separate estimates below. Discard distances at least
$K$ and charge them to $K$, the first index with $q_K<1$. In particular $q_K=1/2$ and
\begin{equation}\label{eq:series}
            \sum_{k\ge0}2^{-k+\lfloor k/2\rfloor}
               =\sum_{d\ge0}\left(2^{-d}+2^{-d-1}\right)=3.
\end{equation}

\paragraph{The shift inequalities.}
On ascent from a block, its possible right neighbor first meets it at the first
ancestor reached from a left child. Indeed the block is the rightmost descendant in
that child and the neighbor is the leftmost descendant in the other child at the same
depth. The left neighbor uses the opposite turn. In each direction record the distance
$k$ of this turn if $k<K$. If there is no such turn within the first $K-1$ steps and
there are at least $K$ ancestors, record $K$. Otherwise omit the direction. These
records concern potential neighbors, irrespective of occupancy.

For a fixed physical cut $j$, query height $h$, direction and $1\le k\le K$ we will use
the inequalities
\begin{equation}\label{eq:shift}
   \Prb(\text{the height-$h$ block of $j$ records $k$ in this direction})
                   \le 2^{1-k}.
\end{equation}
For an exact tree of one solution, take $C$ uniformly in $\{0,\ldots,2^H-1\}$. A record
$k$ requires a prescribed sequence of the first $k-1$ turns on ascent. If $k\le H+1-h$,
then $2^{h+k-1}$ divides $2^H$. Consequently $r(j)$ modulo $2^{h+k-1}$ is uniform, and
the low $k-1$ bits of $\lfloor r(j)/2^h\rfloor$ give the prescribed sequence with
probability $2^{1-k}$. Larger distances cannot occur. We use~\eqref{eq:shift} to
exhibit a good tree for the dynamic program. In the linear formulations we impose these
inequalities on the state masses.

At every node keep the last $2K$ turns, or all turns if fewer. Also keep two bits at
each distance up to $K$ within its height to tell whether the geometrically first and
last descendants are occupied. The turns are checked on descent and the bits on ascent.
For instance, for a positive distance take the first bit from the left child at
distance one less, with zero for an absent child. At distance zero both bits are one.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=0.76cm,y=0.8cm,font=\normalsize]
\fill[ink!6] (0,0) rectangle (4,.7);
\fill[accent!13] (4,0) rectangle (8,.7);
\fill[ink!6] (8,0) rectangle (12,.7);
\draw[ink] (0,0) rectangle (16,.7);
\foreach \x in {4,8,12} \draw[ink] (\x,0)--(\x,.7);
\foreach \x/\name in {2/{[0,4)},6/{[4,8)},10/{[8,12)},14/{[12,16)}} \node at (\x,.35) {$\name$};
\draw[ink] (2,.7)--(4,1.56)--(6,.7);
\draw[ink] (10,.7)--(12,1.56)--(14,.7);
\draw[ink] (4,1.56)--(8,2.52)--(12,1.56);
\foreach \x/\y in {4/1.56,8/2.52,12/1.56} \fill[ink] (\x,\y) circle (2pt);
\node[left,ink] at (3.9,1.72) {$k=1$};
\node[above,ink] at (8,2.57) {$k=2$};
\foreach \x/\name in {3/a,5/j,8/b} {
   \fill[accent] (\x,0) circle (2pt);
   \node[below,accent] at (\x,-.06) {$r(\name)$};
}
\end{tikzpicture}\par\smallskip

\parbox{.94\linewidth}{\normalsize\refstepcounter{figure}\textbf{Figure \thefigure.} The cut $j$ has rank five in
$[4,8)$. The anchors of ranks three and eight lie in the two neighboring blocks. On the
left the blocks meet at distance one, on the right at distance two. To compare all
three ranks at once we use the higher meeting and $q_2=q_0/2$.}
\end{minipage}\end{center}

\subsection{Evaluating a score at a meeting}\label{sec:marks}

Fix a score at $(i,j,\lambda)$ and abbreviate $a=a_i$, $b=b_i$, $F=F_{ij\lambda}$,
$h=\lceil\log s_i\rceil$ and $S=2^h$. One answer may be saturated while the other still
depends on the solution. To charge the two answers separately when this happens, write
\begin{align*}
 F(u,v)={}&F(1,1)\\
 &+\bigl(F(u,1)-F(1,1)\bigr)+\bigl(F(1,v)-F(1,1)\bigr)\\
 &+\bigl(F(u,v)-F(u,1)-F(1,v)+F(1,1)\bigr).
\end{align*}
For the score $\min\{u,v\}$ of Section~\ref{sec:example}, the three terms added to the
constant one are $u-1$, $v-1$ and $1-\max\{u,v\}$. If the right side already meets the
demand, only $u-1$ remains.

The three corrections use the cuts $(a,j)$, $(j,b)$ and $(a,j,b)$, respectively. Each
has magnitude at most two and is $3$-Lipschitz in the maximum norm. Indeed the last
correction is the difference of two increments in the first argument of magnitude at
most one, and only three of its summands vary. A correction vanishes if any of the
answers it uses is saturated. Thus for a nonzero correction each anchor it uses must
lie in the height-$h$ block of $j$ or in its immediate neighbor on the appropriate
side. Indeed, an intervening rank block has length $S\ge s_i$.

\paragraph{The meeting node.}
For a correction satisfying this condition let $M$ be the least common ancestor of the
blocks of its cuts. Write $k=\operatorname{height}(M)-h$. Omit corrections with $k\ge
K$. Otherwise evaluate the correction at $M$. A \emph{pattern} specifies the blocks for
the cuts relative to the split of $M$. At $k=0$ all the cuts are in $M$. For $k>0$ the
blocks must span the split. They are consecutive, with at most three distinct blocks,
so only the nearest two blocks on each side are candidates. To enumerate these patterns
extend the occupancy bits in Section~\ref{sec:letters} to the first two and last two
geometric descendants at each distance up to $K$. Missing descendants supply zeros, and
the extra space is $O(K)$ bits.

\paragraph{The marks of a block.}
Fix $M,h$ and a participating block $B$ of rank origin $\rho_B$ and physical cuts
$[l_B,r_B]$. Put $q=q_k$. The \emph{group} for $B$ consists of the following $q+1$
ordered positions, called marks,
\[
 y_0=l_B-1,\qquad y_q=r_B,\qquad
 y_\nu=\max\{t\in[l_B,r_B]:r(t)<\rho_B+\nu S/q\}
            \quad(0<\nu<q).
\]
Use $l_B-1$ for an empty maximum. Several marks can coincide. For any cut $t$ let
$V(t)=\sum_{\nu=0}^q\ind_{\{y_\nu<t\}}$. The endpoints test membership in the block.
More precisely,
\[
  t\in B\ \Longleftrightarrow\ 1\le V(t)\le q,\qquad
  V(t)-1=\left\lfloor\frac{q(r(t)-\rho_B)}S\right\rfloor
          \quad(t\in B).
\]
Indeed, for $t\in B$ an internal mark precedes $t$ exactly when the rank at $t$ has
reached its threshold.

At each candidate pattern give the correction value zero if any cut fails membership in
its assigned block. Otherwise replace each rank by $\rho_B+(V(t)-1)S/q$. Only
differences of origins enter the answers, and these are known multiples of $S$. We call
the resulting sum over meetings and patterns, including the constant $F(1,1)$ once, the
\emph{full evaluation}.

For example, let $S=8$, $q=4$, and let the five cuts of a block have ranks $0,1,1,5,7$
relative to its origin. Number the cuts $0,\ldots,4$ locally. The thresholds $2,4,6$
give internal marks $2,2,3$. At cut $3$ the first two marks precede the cut, so its
rank estimate is $4$. At cut $2$ neither of the tied marks precedes the cut, and the
estimate is zero.

\paragraph{The error before rounding positions.}
In one tree at most one pattern over all meetings can match a correction. The actual
blocks of its cuts fix both the pattern and the least common ancestor. If the blocks
fail the neighbor condition, the correction is zero. Otherwise a retained pattern
changes each rank by less than $S/q_k$. Hence a difference changes by at most $2S/q_k$,
and dividing by $s_i>S/2$ and clipping costs at most $4/q_k$ in each argument. The
$3$-Lipschitz bound gives $12/q_k$ per correction. For a discarded distance use the
bound $2\le 12/q_K$.

For a cut $j$ and height $h$, let $D_{hj}$ be the multiset of the two directional
distance records of the block of $j$, including the tail value $K$ when present and
omitting absent records. Each positive meeting distance, truncated at $K$, belongs to
this multiset. Indeed, the meetings of the block of $j$ with its two neighbors are
ancestors of that block. If a correction uses both neighbors then the higher meeting is
its least common ancestor. Thus, writing $v^{\rm rank}_d$ for the score at the checked
rank differences and $v^{\rm full}_d$ for its full evaluation, we have
\begin{equation}\label{eq:rankwise}
 \bigl|v^{\rm full}_d-v^{\rm rank}_d\bigr|
 \le 36\left(\frac1{q_0}+\sum_{k\in D_{h_i j}}\frac1{q_k}\right)
 \qquad(d=(i,j,\lambda)).
\end{equation}
For any distribution on trees satisfying~\eqref{eq:shift}, summing over the two
directions and using~\eqref{eq:series} yields
\begin{equation}\label{eq:uniform-full}
 \E\bigl|v^{\rm full}_d-v^{\rm rank}_d\bigr|
 \le \frac{36}{q_0}\left(1+4\sum_{k=1}^K 2^{-k+\lfloor k/2\rfloor}\right)
 \le \frac{324}{q_0}.
\end{equation}

\subsection{Verifying a list of marks}\label{sec:verify}

The meeting node uses marks whose positions are determined farther down the tree. We
describe how to verify any claim about such a position. In the dynamic program the
claim specifies a cell containing the mark. In the LP we also test individual bits
computed from its position.

For each participating block $B$ follow the path from $M$ to $B$ specified by the
pattern. At $B$ we can verify $y_0,y_q$ from its physical interval. For an internal
mark put $z=\lceil\rho_B+\nu S/q\rceil$. Since the ranks are integral, we seek the last
cut of rank strictly below $z$. On descent the cuts of $B$ strictly before the current
node all have rank below $z$, and the cuts strictly after it have rank at least $z$.
This invariant holds at $B$ and yields the following rules for a current rank interval
$[A,A+2^t)$ and physical cuts $[l,u]$.
\begin{itemize}
\item If $z=A+2^t$, return $u$. This includes the case of a leaf, since $A<z\le A+2^t$
throughout.
\item At the split value $z=A+2^{t-1}$, return the last cut of the left child, or $l-1$
if that child is absent.
\item For $z$ below the split, descend to the left child if present and return $l-1$
otherwise. For $z$ above the split, descend to the right child if present and return
$u$ otherwise.
\end{itemize}
The ranks of all cuts in the opposite half preserve the invariant. Returning $l-1$ is
correct also at the beginning of $B$, by our convention for the empty maximum. The node
making the return is the \emph{verifier}. The path from $M$ to this node is the
\emph{original path} of the mark.

If $q\le S$, the thresholds are boundaries after at most $\log q$ descents from $B$.
For $q>S$ we reach a leaf even earlier. At a fixed descendant at depth $i$ inside $B$
the surviving thresholds form a consecutive interval of indices. Indeed, at each step
we restrict to one side of the split and remove any resolved boundary. Since its rank
interval has length $S/2^i$, at most $q/2^i+1$ indices remain. To see the bound also
for rounded thresholds, use $\lceil x\rceil\in(A,A+2^t]$ if and only if $x\in(A,A+2^t]$
for integral endpoints. The turns from $B$ determine $A-\rho_B$, so no absolute rank is
needed. The last $2K$ turns suffice for the entire path since $k+\log q<2K$.

\subsection{The dynamic program}\label{sec:dp}

Fix coefficients $c,w$ and let $W=\sum_d|w_d|$. If $W=0$, a longest path in the layered
graph suffices. Otherwise apply the rank tree construction and Lemma~\ref{lem:gaps} at
accuracy $\eps/2$. For the rest of this section this gives
\[
                        q_0\ge 2^{19}/\eps .
\]
Storing the positions of all marks of a single group would already cost up to
$O(q_0\log n)$ bits. We reduce the space to $O(q_0+\log n)$ bits for \emph{all} groups
at a state by rounding positions according to their effect on the objective.

\subsubsection{Rounding positions according to their cost}

Write $W_h$ for the sum of the $|w_{ij\lambda}|$ at height $h$. At heights with $W_h=0$
retain only the constant $F_{ij\lambda}(1,1)$ for each score and omit the lists. At
every other height count each score at each of its three cuts $a_i,j,b_i$, with
multiplicity. For $-1\le t\le n$ put
\begin{equation}\label{eq:weight-coordinate}
 T_h(t)=t+1+\frac n{W_h}
 \sum_{i,j,\lambda:\,h_i=h}|w_{ij\lambda}|
 (\ind_{\{a_i\le t\}}+\ind_{\{j\le t\}}+\ind_{\{b_i\le t\}}).
\end{equation}
The coordinate starts at zero and ends at most at $5n$. The increments
$[T_h(t-1),T_h(t)]$ have disjoint interiors. The total weight of cuts whose increments
lie in an interval of length $u$ is therefore at most $W_h u/n$. A large weight at one
cut creates a long increment. A grid with mesh at most the length of this increment
distinguishes the cut from its predecessor.

Fix a meeting $M$ with physical interval $[l_M,r_M]$, a height $h$, and
$k=\operatorname{height}(M)-h<K$. Let $g$ be the least power of two at least
$T_h(r_M)-T_h(l_M-1)$. Put
\[
        R_k=q_0(k+1)^2,\quad
        \Delta=g/R_k,\quad o=g\lfloor T_h(l_M-1)/g\rfloor .
\]
The factor $(k+1)^2$ makes the rounding costs summable over all meeting distances, even
for a tree chosen by the algorithm. It adds only $O(\log(k+1))$ bits per mark.

All coordinates $T_h(y)$ for marks of the meeting lie in $[o,o+2g)$ since
$T_h(l_M-1)<o+g$ and the span is at most $g$. Divide each of the two consecutive
intervals of length $g$ into $R_k$ half-open cells of length $\Delta$. For a mark $y$
store the cell of $T_h(y)$. If $u$ is its left endpoint, replace the test $y<t$ by
$u\le T_h(t-1)$. The exact test is $T_h(y)\le T_h(t-1)$ by strict monotonicity. Hence
we can err only by accepting a test with $y\ge t$, in which case
\begin{equation}\label{eq:charge}
             u\le T_h(t-1)<T_h(t)\le T_h(y)<u+\Delta .
\end{equation}
In particular the whole increment of $t$ lies in one cell.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.02cm,y=.64cm,font=\normalsize]
\fill[accent!11] (3,-.24) rectangle (7,.24);
\draw[ink,->] (0,0)--(10,0);
\foreach \x in {3,7}{\draw[ink,thick] (\x,-.4)--(\x,.43);}
\draw[accent,very thick] (3.85,0)--(5.15,0);
\foreach \x in {3.85,5.15,6.2}{\fill[accent] (\x,0) circle (2.1pt);}
\node[below] at (3,-.38) {$u$};
\node[below] at (7,-.38) {$u+\Delta$};
\node[above left] at (3.98,.1) {$T_h(t-1)$};
\node[above] at (5.15,.1) {$T_h(t)$};
\node[above right] at (6.02,.1) {$T_h(y)$};
\draw[->,accent] (6.2,-.25) to[bend left=27] (3.07,-.25);
\end{tikzpicture}\par\smallskip

\parbox{.9\linewidth}{\normalsize\refstepcounter{figure}\textbf{Figure \thefigure.} Moving a mark to the beginning of
its cell can reverse the test at $t$ only if the move crosses the entire increment of
$t$.}
\end{minipage}\end{center}

Use the rounded tests in the full evaluation of Section~\ref{sec:marks}. As before,
only test a pattern if all of its argument cuts belong to $[l_M,r_M]$. The rounded
marks are still ordered. Write $\widehat v$ for the resulting vector and $v^{\rm full}$
for the evaluation before rounding the positions.

\begin{lemma}\label{lem:fixed-round}
For every tree of permitted transitions,
\[
                 \sum_d |w_d|\,|\widehat v_d-v^{\rm full}_d|
                                \le 57600 W/q_0 .
\]
\end{lemma}
\begin{proof}
Fix one correction and one pattern. If membership fails for both evaluations, both
contributions vanish. If precisely one evaluation passes all membership tests, the
difference is at most two and at least one endpoint test changes. Otherwise both
evaluations use the correction. Each changed internal test moves a rank estimate by
$S/q_k$ and changes either normalized argument by at most $2/q_k$. The $3$-Lipschitz
property therefore allows a charge of $6/q_k$ for this change. Here one can bound the
rank differences by the sum of the individual changes before applying the Lipschitz
bound. For each of the at most three argument cuts the sum of the cost coefficients
over its possible tests is bounded by
\[
                      2+2+(q_k-1)6/q_k\le10.
\]
By~\eqref{eq:charge} each test changes on addresses of weight at most $W_h\Delta/n$.
This estimate is for one mark at a time, so it also covers coincident marks.

There are at most four candidate blocks for each argument cut, hence at most
$2\cdot4^2+4^3=96$ choices of correction and pattern at the meeting. Each has at most
three argument cuts. The cost at this meeting is at most $96\cdot3\cdot10\,W_h
g/(nR_k)$. At fixed $h,k$ the meetings have disjoint physical intervals. Their
coordinate spans sum to at most $5n$, so their $g$ values sum to at most $10n$. Sum
over $k$ using $\sum_{k\ge0}1/R_k\le2/q_0$ and over $h$ using $\sum_h W_h=W$.
\end{proof}

\subsubsection{States and transitions}

A state contains the rank tree data and the ordered lists of cell indices needed on the
verification paths entering it. A transition at a meeting guesses a full list for each
participating block. It uses the same list in all patterns involving that block at this
meeting and height. It sends a list to its block and, inside the block, passes to each
child the subsequence of still undecided marks routed there. At each verifier compute
the cell of the actual mark by~\eqref{eq:weight-coordinate} and compare it with the
claimed cell. Check the endpoints at the block itself. At a leaf no mark can remain
undecided. The rules require exactly the lists initiated at this transition and the
continuations of the incoming lists, with no others. Following the original path of any
claim now proves that every tree passing the checks has its correct rounded lists.
Conversely, those lists extend any permitted rank tree to a tree of permitted transitions.

Only the exponent of $g$ and a relative origin need accompany a list. At a descendant
$u$ the number
\[
             o/g-\left\lfloor T_h(l_u-1)/g\right\rfloor
\]
is zero or $-1$. The physical interval of the descendant is contained in the meeting
interval. On a transition recover the origins and check equality. The meeting checks
$g$ and $o$ directly.

\paragraph{Counting the states.}
There are $\binom{2R_k+s-1}{s}$ nondecreasing lists of $s$ indices in $2R_k$ cells. For
$s\ge1$ this gives $O(s\log(2+R_k/s))$ bits by $\binom{a}{s}\le(ea/s)^s$. For a full
group the cost is $O(q_k(1+k))$ since $R_k/q_k=2^{\lfloor k/2\rfloor}(k+1)^2$. At depth
$i$ inside the block at most $q_k/2^i+1$ consecutive indices remain, with $i\le\log
q_k$. The bound for the largest possible list also covers shorter lists since
$s\log(2+R_k/s)$ increases with $s$. Thus the cost there is
\[
                         O\bigl(q_k 2^{-i}(1+k+i)\bigr).
\]
At a given node and fixed $k$, the meeting can lie at any of $k$ distances before the
path reaches the block. Inside the block, $k,i$ determine the meeting height. In each
case only a constant number of groups occur. Hence all lists at the node together take
\[
 O\left(\sum_{k<K}q_k\left(k(1+k)+
                  \sum_{i\ge0}2^{-i}(1+k+i)\right)\right)=O(q_0)
\]
bits. Here the inner sum is $2(1+k)+2$ and $\sum_{k\ge0}2^{-\lfloor k/2\rfloor}(k+1)^2$
converges. The last $2K$ turns identify the candidate blocks and index ranges. Use one
presence bit per candidate list. Each transition checks that precisely the prescribed
lists are passed.

There are $J=O(\log^2(2q_0))$ possible lists at a node. Their relative origins use
$O(J)$ bits. Each length $g$ is a power of two between $1$ and $10n$, hence has at most
$a=O(1+\log n)$ choices, including the case of an absent list. Since $a^J\le J!\exp(a)$
by the exponential series, all lengths together use $O(\log n+J\log(2J))=O(\log n+Q)$
bits. Including the interval, layer vertices, height, truncated distances and turn and
occupancy bits gives $O(\log N+Q)$ bits per state. In particular $H=O(m\log(nQ))$
enters the state count only polynomially.

We enumerate nondecreasing lists by appending only indices at least as large as the
last one. Every generated prefix extends to a full list of its prescribed length. For
truncated distances enumerate the leading digits and their exponent as in
Appendix~\ref{sec:numbers}. For each parent state we can test every local choice,
including the new lists, and every pair of candidate child states, discarding illegal
combinations. A leaf retains just the endpoints of its path and solves for its interior
separately. The resulting number of operations, apart from the local tests and cost
calculations, is $2^{O(Q)}\operatorname{poly}(N)$.

\subsubsection{Choosing the tree}

A uniform shift bounds the mean loss for any fixed solution. To maximize over trees we
need to control the loss of the very tree the algorithm chooses. For a permitted tree
$\mathcal T$ put
\[
        P(\mathcal T)=36\sum_{d=(i,j,\lambda)} |w_d|
           \left(\frac1{q_0}+\sum_{k\in D_{h_i j}}\frac1{q_k}\right).
\]
This penalty is a sum of local costs at the blocks containing the indicated cuts. Let
$f(x)=c\cdot e(x)+w\cdot v(x)$ denote the original objective. By the triangle
inequality, Lemma~\ref{lem:gaps},~\eqref{eq:rankwise} and Lemma~\ref{lem:fixed-round},
every permitted tree with solution $x$ satisfies
\begin{equation}\label{eq:dp-sandwich}
\begin{aligned}
 \bigl|f(x)-(c\cdot e(x)+w\cdot\widehat v)\bigr|
   &\le \sum_d |w_d|\,|v_d(x)-\widehat v_d|\\
   &\le P(\mathcal T)+E W,
      \qquad E=3\eps/16+57600/q_0 .
\end{aligned}
\end{equation}
For any fixed solution, a uniform shift gives $\E P(\mathcal T)\le 324W/q_0$ by the
same calculation as in~\eqref{eq:uniform-full}. Thus some exact tree of that solution
has penalty at most $324W/q_0$.

\begin{proof}[Proof of Theorem~\ref{th:dp}]
We maximize
\[
     g(\mathcal T)=c\cdot e(x)+w\cdot\widehat v-P(\mathcal T).
\]
Charge a letter at the split or leaf where it is chosen, a correction at its meeting,
and a penalty at its block. Add the constant $\sum_d w_d F_d(1,1)$ once. If $b(\tau)$
denotes the local value of a permitted transition $\tau$ at state $s$, the recursion is
\[
       D(s)=\max_{\tau\text{ at }s}
                 \left(b(\tau)+\sum_{s'\text{ child of }\tau}D(s')\right).
\]
Use $-\infty$ when no transition is feasible. A leaf optimizes its zero-contribution
letters by a longest path between the prescribed vertices. For a fixed transition the
child subproblems have disjoint positions and all prescribed boundary data are in the
child states. Any feasible child trees can therefore be combined and their local values
add. Induction on height proves the recursion. Choose a maximizing root among the
accepting states with no incoming lists, then follow maximizing transitions to obtain a
solution $x$.

Let $\mathcal T$ be the resulting tree and let $\mathcal T^*$ be an exact tree with
penalty at most $324W/q_0$ for an optimal solution $x^*$.
Applying~\eqref{eq:dp-sandwich} twice gives
\[
\begin{aligned}
 f(x)&\ge g(\mathcal T)-EW
       \ge g(\mathcal T^*)-EW\\
     &\ge f(x^*)-2P(\mathcal T^*)-2EW
       \ge f(x^*)-\left(3\eps/8+115848/q_0\right)W
       \ge f(x^*)-\eps W .
\end{aligned}
\]
The last step uses $q_0\ge 2^{19}/\eps$.

For rational inputs the scale changes in Appendix~\ref{sec:numbers} and the
grids~\eqref{eq:weight-coordinate} use rational arithmetic. The products defining the
scales have at most $m$ factors of input or computed polynomial bit length. Powers of
two have exponent $O(H+\log q_0+\log n)$. The sums defining the grids contain only
polynomially many input terms. All tests and the evaluation of a local value therefore
take time polynomial in $\mathcal L$ and $Q$ under the score evaluation assumption. To
see that the recursion also uses polynomial bit lengths, each finite value is a sum
over one subtree with at most $(n+1)(H+2)$ nodes, since at each height the intervals of
cuts are disjoint. A sum of rationals needs at most the sum of their denominator
lengths for a common denominator and only logarithmically many additional bits for the
number of terms in its numerator after scaling. Combining this with the state and
transition counts proves the claimed time bound. No random choices enter the algorithm.
\end{proof}

\section{From dynamic programs to linear formulations}\label{sec:walk}

Return to the choice of cuts in Section~\ref{sec:example}. The adversary may put the
weight $\mu_i$ on any cut in $J_i$. A change of cut changes the
coordinate~\eqref{eq:weight-coordinate} and hence the states of the dynamic program.
Theorem~\ref{t:tree} requires a single polytope. We first determine what we get by
writing the dynamic program as an LP. We then add tables that let us choose the
comparisons later.

\subsection{From transitions to distributions}\label{sec:flows}

In an acyclic dynamic program with the states and tuples of Section~\ref{sec:letters},
let $\lambda_s$ be the mass at state $s$ and $\lambda_\tau$ the mass using tuple
$\tau$. Require nonnegativity, root mass one in total, and
\begin{equation}\label{eq:flow}
 \lambda_s=\sum_{\tau\text{ at }s}\lambda_\tau,\qquad
 \lambda_s=\sum_{\tau\text{ using }s\text{ as a child}}\lambda_\tau .
\end{equation}
Omit the second equation for root states. Its sum includes \emph{all} possible parents
of $s$. For the letters inside a leaf, use a path flow of the leaf mass between the
prescribed automaton states using only arcs with $X_j=0$.

These equations describe exactly the convex hull of trees of transitions~\cite{MRC,KK}.
Choose a root state according to its mass and at a visited state $s$ choose a tuple
with probability $\lambda_\tau/\lambda_s$. No state can occur twice in one tree, since
different nodes at the same height have disjoint physical intervals. Suppose by
induction that every tuple above $s$ occurs with its prescribed probability. The events
that the different parent tuples send a child to $s$ are disjoint. By the second
equation their probabilities sum to $\lambda_s$. The choice at $s$ now gives each tuple
$\tau$ probability $\lambda_s(\lambda_\tau/\lambda_s)=\lambda_\tau$. We never visit a
state of mass zero, and all its tuples have mass zero by the first equation. The
argument starts at the roots by normalization.

At a leaf divide each outgoing arc flow by the total flow at its tail to obtain a
transition probability whenever this total is positive. Induction on the layers gives
each arc its prescribed unconditional probability, by flow conservation. This includes
the case of a zero-length path, for which the two states must agree. Conversely the
indicators of any tree with its paths satisfy the equations, and averaging preserves
them. The expected sum of any local outputs is their sum against the given masses. In
particular we obtain the letter marginals exactly.

\paragraph{When the lower bound applies to dynamic programs.}
Suppose a fixed family of transitions emits a vector of letter and score coordinates
additively, and every objective is evaluated by taking the scalar product with these
outputs. If the values satisfy~\eqref{eq:dual},~\eqref{eq:flow} gives a lift with one
nonnegativity constraint per transition, after eliminating state masses and counting
any internal flow arcs as transitions. Theorem~\ref{th:threshold-lower} then bounds the
number of transitions. In Theorem~\ref{th:dp} the very cells used by a state depend on
the weights.

\paragraph{What the dynamic program already gives.}
Fix nonnegative weights $\omega_d$ on all score addresses with $\sum_d\omega_d=1$.
Suppose we charge the error $\sum_d\omega_d |z_d|$. Use the states of
Section~\ref{sec:dp} built for these weights, with their local outputs $(e,\widehat
v)$. Add the single linear inequality that the mean penalty be at most $324/q_0$. This
gives a formulation of size $2^{O(Q)}\operatorname{poly}(N)$ for this error measure.
Indeed, the uniform shift of each word satisfies the inequality. Conversely, every
feasible flow is a distribution on trees, and the bounds of Section~\ref{sec:dp} give
mean weighted absolute error at most $E+324/q_0\le\eps$. The proof
of~\eqref{eq:dp-sandwich} bounds the sum of absolute errors before multiplying by
signs. It also applies when some weights vanish.

In Theorem~\ref{t:tree} even $p=1$ allows the full weight of an interval to be put on
\emph{any one} of its cuts. If we divided the weight equally among its cuts, an error
at a single cut could be as large as the number of cuts times its average. We have to
choose where to spend the weight later.

\subsection{One LP from local observations}\label{sec:gram}

Suppose we want to know whether a mark lies before a cut. We can
record its position, or we can ask for a few bits of the position.
If we do both, the answers have to agree. More generally, the same
test may occur in many tables and on several edges. We give one
construction that enforces all these agreements.

Call the states and tuples before adding observations \emph{ordinary}.
Let $\mathcal T$ consist of all trees passing the ordinary local
checks, including the paths in the leaves. In particular we allow
the inexact ranks of Lemma~\ref{lem:gaps}. A tree determines every
mark, even when its states do not store the mark. Fix a finite list
of requests. A request specifies a state or tuple, the observations
there and, when needed, a seed for the comparisons. For every possible
answer include a coordinate equal to one if the state or tuple occurs
and gives this answer, and zero otherwise. Include the empty requests,
the letter indicators and the indicators needed in~\eqref{eq:shift}.
Use the \emph{same tree} for all seeds. Denote the resulting vector,
with a leading one, by $v_T\in\{0,1\}^D$. We call its coordinates
records. A possible slot occurs at most once since the height and
physical interval identify a node. One may include impossible answers.
Their coordinates vanish.

\begin{lemma}[Formulation by records]\label{lem:records}
Put $G=\sum_{T\in\mathcal T}v_Tv_T^\top$. The system
\begin{equation}\label{eq:records}
             z=Gu,\qquad z_0=1,\qquad z\ge0
\end{equation}
describes in the $z$-coordinates exactly the nonnegative vectors in
the affine hull of the records. It preserves every affine identity
of the records and uses $D$ inequalities, with $u$ unrestricted.
\end{lemma}
\begin{proof}
For every $a$, $a^\top Ga=\sum_T(a^\top v_T)^2$. Hence
$\ker G=(\operatorname{span}\{v_T\})^\perp$. By symmetry the image
of $G$ is this span. The first coordinate fixes the sum of the
coefficients to one. If there are no trees, $G=0$ and the system
is infeasible.
\end{proof}

We add~\eqref{eq:shift} explicitly. These inequalities hold under
the uniform mixture of shifts of any word and may fail on an
individual tree. Our output is a linear function of $z$ specified
below. The record region is bounded. Indeed, the empty requests
satisfy~\eqref{eq:flow}, so their masses are at most one. Every
answer mass is at most the corresponding empty mass since the
answers partition the event. The same argument applies to the
letter and shift indicators.

\paragraph{Where signs matter.}
In the proof we may write
\[
             z=\sum_T s_Tv_T,\qquad \sum_Ts_T=1.
\]
We have no bound on $\sum_T|s_T|$. For instance, for the four
records $(1,i,j)$, $i,j\in\{0,1\}$, we may add any multiple of
$v_{00}+v_{11}-v_{01}-v_{10}=0$ to a representation.
Thus we use the coefficients only for identities. We pass to
nonnegative masses before estimating any error.

\subsection{Local distributions for adaptive tests}\label{sec:adaptivetests}
Fix a seed and an objective. At a state or tuple consider a deterministic sequence of
tests in which the answers determine the next test or terminate the search. Record a
repeated answer only once. The complete sequence of tests and answers is a
\emph{transcript}. We will run several searches together. Include the tests needed to
make every decision in the searches, including any searches on which they depend.

\begin{lemma}[Selecting tests]\label{lem:select}
Assume that the union of tests in each realizable transcript is a permitted request at
the corresponding state or tuple. At each edge suppose the two incident tuples use the
same searches on the edge, with the same rules determined by the edge state and the
preceding answers there. Suppose these searches are closed under dependencies on both
sides. Then a feasible point of~\eqref{eq:records} gives nonnegative masses on the
enlarged states and tuples obtained by adjoining the transcripts. They
satisfy~\eqref{eq:flow}, with the prescribed ordinary masses as marginals. Any further
permitted joint requests retain their marginal identities jointly with the transcripts.
\end{lemma}
\begin{proof}
Fix a site and a complete transcript there. Its indicator on a tree is the indicator
that the site occurs and the indicated tests have the indicated answers. Indeed the
answers fix the sequence of tests by induction, including the stopping decision. The
corresponding coordinate of $z$ is nonnegative. Impossible transcripts have mass zero.
On each tree the transcripts at a site partition the occurrence of the site. Hence
their masses sum to its ordinary mass by Lemma~\ref{lem:records}.

A subcollection closed under dependencies can be read first. Once its answers are fixed
the remaining searches merely subdivide its event. Thus summing all extending
transcripts recovers the mass of the subcollection. This is again a linear identity on
each tree. It remains valid if we intersect the events with specified answers to
further tests for which the unions fit the request budget.

For an edge, apply this calculation to its retained searches. On every tree, the
indicator of the edge state with a specified transcript is the sum of the corresponding
tuple indicators at the lower end. It is also the sum over \emph{all} referring tuples
at the upper end with this restriction. The two restrictions agree since they use the
same rules and the same observations on this tree. Transferring both identities gives
precisely the two equations of~\eqref{eq:flow}. The same partition at the root gives
total mass one.
\end{proof}

After this enlargement we may sample by~\eqref{eq:flow}. All copies of an answer along
a connected set of selected tests agree. If this set includes a verifier, the answer in
the sampled tree is correct, since an enlarged tuple contradicting its verifier has
mass zero. No joint probability law for \emph{unselected} tests is asserted.

\paragraph{Counting occurrences.}
Suppose a test starts at a tuple and follows a unique path to a verifier. Group these
paths by the data shared along them and by the answer. In each tree, counting the
starts gives the same number as counting the terminations. Whenever the two counts are
sums of records, their equality holds on $z$. If the terminating tuple determines the
answer and all the grouping data, its ordinary mass alone suffices at that end.
Consequently any sampling preserving ordinary tuple masses preserves the grouped counts
in expectation. It need not preserve them conditional on the tuple at the start.

\subsection{Computing the matrix}\label{sec:computeGram}

The following counting argument applies to other acyclic dynamic programs as well. A
test of a tree assigns auxiliary states to its edges, including a formal edge entering
the root. Local predicates inspect the tuple, the incoming auxiliary state and the
outgoing ones. A root condition specifies the permitted initial states. We call the
test unambiguous if a tree passing it has precisely one accepting assignment and every
other tree has none.

\begin{lemma}[Computing the record formulation]\label{lem:compute}
Consider a finite acyclic system of transitions of arity at most two with $B$ states
and transitions in total. Assume that each of $D$ binary records, including the
constant one, is recognized by an unambiguous test with at most $A$ auxiliary states.
We can compute~\eqref{eq:records} using $O(D^2BA^6)$ local predicate evaluations and
arithmetic operations, in addition to writing the system. If all derivations, including
those from individual states, have at most $b$ nodes, the integer counts have
$O(b\log(2AB))$ bits.
\end{lemma}
\begin{proof}
For each pair of records run their tests simultaneously, using one pair of auxiliary
states on each edge. In increasing order from the leaves compute
\[
 C(s,a)=\sum_{\tau\text{ at }s}
       \ \sum_{\substack{a_1,\ldots,a_d\\
               \text{both tests pass at }\tau}}
             \prod_{i=1}^{d} C(s_i,a_i),
\]
where $s_1,\ldots,s_d$ are the children of $\tau$ and $a,a_i$ are pairs. An empty
product equals one. Conditional on the tuple and edge states, the choices in the
subtrees are independent in the counting sense. Their Cartesian product accounts for
every extending assignment once. Induction therefore counts all trees from $s$ together
with the local assignments allowed below $a$. Summing over the accepting root pairs and
possible roots counts each tree passing both tests exactly once, by unambiguity. This
is the corresponding entry of $G$.

There are at most $A^{2(d+1)}\le A^6$ combinations per transition. A tree with its
assignments can be encoded in preorder by its transitions and incoming pairs, since
each transition specifies its arity. The number of encodings of length at most $b$ is
at most $(2BA^2)^{b+1}$. This bounds the counts even when assignments on incomplete
subtrees are ambiguous. Intermediate nonnegative partial sums and products satisfy the
same bit bound up to a constant.
\end{proof}

For the interval problem we include \emph{all} locally legal trees in this count.
Restricting to the exact shifts of feasible words could require checking exact ranks.
The price for allowing the other trees is the numerical error in Lemma~\ref{lem:gaps}.
We explain how to implement the record tests in Appendix~\ref{sec:readers}. The
important bound is $2^{O(r)}$ auxiliary states for a request concerning $r$ marks,
irrespective of how many bits of any one mark are tested.

\subsection{A short comparison with an arbitrary threshold}

A mark is an unknown position $y$ and an objective supplies a threshold $a$. We need
the order of $y$ and $a$. In a binary search for their first differing bit, a test of a
prefix might fail. Repeating every test to high accuracy would make the comparison too
long. Instead we check at the current node whether the search should still be there. We
use the search of
\href{https://cadmo.ethz.ch/education/lectures/HS18/SAADS/papers/computing_noisy_information.pdf}{Feige,
Raghavan, Peleg and Upfal, Theorem~3.2} with tests for equality of prefixes. See also
\href{https://arxiv.org/abs/1806.03102}{Bille, Ettienne, Grossi, G\o rtz and Rotenberg}
for the communication problem of finding the longest common prefix. For our tables we
must count the possible probe requests as well as their answers.

\begin{lemma}[Comparison by prefix tests]\label{lem:walk}
Let $y,a$ be $d$-bit integers and $U\ge d+10$. There is an enumerable
family of seeds, specified with $O(\log^2 U)$ bits. For a uniform seed,
a comparison of $y$ with $a$ errs with probability at most $U^{-32}$
for each fixed pair. For a fixed seed the comparison reads $O(\log U)$
probes of $y$, each with a constant number of possible answers.
Even allowing arbitrary thresholds and arbitrary answers, a subset of
the probes on one execution and their answers can be specified in
$O(\log U)$ bits. These requests can be enumerated in time polynomial
in $U$, without enumerating the thresholds.
\end{lemma}

\begin{proof}
Put $T=128\lceil\log U\rceil$. Choose a prime $p_0$ between
$4096\lceil U\rceil$ and $8192\lceil U\rceil$ by Bertrand's postulate and
trial division. For each of $T$ steps the seed contains three independent
uniform triples $(z,A,B)$ modulo $p_0$, independently across steps.
For a prefix $v$ of length $e$, the probe returns the value
\[
          \left(\left(A\sum_{i=1}^{e}v_i z^{i-1}+B\right)
                         \bmod p_0\right)\bmod 1024 .
\]
Two unequal prefixes of the same length have equal polynomial values
with probability at most $d/p_0$, since their difference is a nonzero polynomial of
degree less than $d$ over the field of residues. For two distinct field elements $x,x'$
the map $(A,B)\mapsto(Ax+B,Ax'+B)$ is bijective, since subtraction determines $A$ and
then either equation determines $B$. Thus conditional on distinct values the images are
independent and uniform modulo $p_0$. Their final residues then agree
with probability at most $1/1024+1/p_0$. Thus the probability of a
false equality is at most $1/128$.

Use a balanced binary tree whose leaves represent the possible longest
common prefix lengths $0,\ldots,d$. A vertex represents an interval
$[l,r]$. Extend every leaf by a chain of length $T$ carrying the same
singleton interval. Start at the root. At each step check that the
prefixes of length $l$ agree and those of length $r+1$ differ, omitting
vacuous tests. Move to the parent if either check fails, staying at the
root if necessary. Otherwise move to the child indicated by the equality
test at length $\lfloor(l+r)/2\rfloor+1$ if there are two children,
and to the unique child if there is only one. Use the three triples
of this step for its three tests. After $T$ steps use the indicated
length if the interval is a singleton, and length zero otherwise.
One final probe reads the next bit of $y$ if needed.

For fixed inputs, conditional on earlier steps, a step tests some
equality incorrectly with probability at most $3/128<1/32$.
For any specified $T/4$ steps, successive conditioning bounds the probability that all
are faulty by $(1/32)^{T/4}$. Taking the union over at most $2^T$ choices, the
probability of at least $T/4$ faulty steps is at most
$2^T(1/32)^{T/4}=2^{-T/4}$. On the correct root-to-chain path give
a vertex potential equal to its depth. Elsewhere use the depth of its
last ancestor on the correct path minus the distance to that ancestor.
Off the path the true prefix length lies outside $[l,r]$, so a correct step moves to
the parent. On the path a correct step moves toward the correct chain. It therefore
increases the potential by one, and any other step loses at most one. With fewer than
$T/4$ faults the final potential exceeds $T/2$. Potential greater than $T/2$ implies
the correct
singleton since the binary part has depth at most $\lceil\log(d+1)\rceil$.

At a correct singleton of length $e<d$ the two bits at $e+1$ differ, and reading the
bit of $y$ gives the order. The singleton $d$ means equality. The error probability is
at most $2^{-T/4}\le U^{-32}$.

The sequence of equality outcomes determines every probe index,
including the length of each prefix and the final bit position. Three
bits per step suffice to specify this sequence without knowing $a$.
A mask and the answers cost $O(T)$ additional bits. Enumerating all
sequences, masks and answers proves the last assertion.
\end{proof}

\section{Uniform error at all cuts}\label{sec:uniform}

Consider first the maximum error over all queries, cuts and scores. We use the rank
tree of Section~\ref{sec:letters} with the same nonnegative contributions, scales and
automaton.

\begin{theorem}[Uniform approximation]\label{th:uniform}
Under the assumptions of Theorem~\ref{t:tree}, put
$B_\infty=\{(0,z):\|z\|_\infty\le\eps\}$. There is a polytope $Q_*$ with
\[
 P_*\subseteq Q_*+B_\infty,\qquad Q_*\subseteq P_*+B_\infty
\]
and an LP lift of size $2^{O(Q\log(2Q))}\operatorname{poly}(N)$. The polynomial degree
is absolute and the same rational construction guarantee holds.
\end{theorem}

We devote the rest of this section to the proof. Use the construction of
Section~\ref{sec:letters} at accuracy $\eps/c$ for a sufficiently large absolute
integer $c$. The full evaluation, including the three corrections and the paths
verifying their marks, is unchanged. The error from the numerical data is at most
$3\eps/(8c)$. What we lack is the coordinate~\eqref{eq:weight-coordinate} when we
construct the states.

The distinction between two uses of a position will be useful. A score involves at most
three cuts. To test a proposed location of each cut in an ordered list we need only the
two marks bracketing that location. We can afford to ask for these six positions in
full. To combine the choices of the dynamic program, we need information on \emph{all}
the positions simultaneously. For this purpose we shall use the short comparisons of
Lemma~\ref{lem:walk}.

The records of Section~\ref{sec:gram} give tables of possible probes. Only in proving
the second inclusion do we fix an objective and choose comparisons from these tables.
We then compare the positions with quantiles of the absolute coefficients. With $q$
quantiles, a separate binary search for each of $q$ positions would require $O(q\log
q)$ comparisons. We will use $O(q)$ by first locating the median position. Its answer
restricts the searches on both sides. The main point is to retain this saving when the
positions are verified in different subtrees.

\subsection{Which positions must be available together?}

We use the original verification paths of Section~\ref{sec:verify} and add a few more
occurrences of the same marks. We need each edge to repeat the search decisions that
led to its tests.

The search for a position among quantiles will use the earlier answers at pivots in a
binary search tree. Arrange $1,\ldots,q-1$ with the median at the root and recurse on
the two halves. There are no pivots for $q=1$. Wherever an original path carries an
internal mark, include all its ancestors in this search tree. Also include the meeting
endpoints $l_M-1,r_M$ wherever any path for $M,h$ occurs, verifying these endpoints at
$M$. In particular a pivot may occur in a branch other than the one in which it is
verified. All its occurrences are connected since each added path starts at $M$.

\paragraph{A common interval.}
The same searches have to be specified on each edge carrying a mark. Passing the exact
interval of every meeting down its paths would be expensive. Put
\[
 G_M=\lceil\log(r_M-l_M+1)\rceil,\qquad
 o_M=2^{G_M}\left\lfloor(l_M-1)/2^{G_M}\right\rfloor,
\]
and use the cover
\[
 J_M=[o_M,o_M+2^{G_M+1})\cap\{-1,\ldots,n\}.
\]
Then $[l_M-1,r_M]\subseteq J_M$. At a descendant $u$ store $G_M$ and the difference
\[
            o_M/2^{G_M}-\lfloor(l_u-1)/2^{G_M}\rfloor\in\{0,-1\}.
\]
Check agreement after recovering the absolute origins. This specifies $J_M$ in
$O(\log(2+\log n))$ bits per active meeting.

\paragraph{Number of marks at a node.}
Fix $k$. Before reaching $B$ there are at most $k$ possible distances to the meeting,
each with a constant number of groups of $O(q_k)$ marks. At depth $i$ inside $B$ the
original indices form a consecutive interval of size $O(q_k/2^i+1)$ by rank alignment.
There are none for $i>\log q_k$. Closing an interval under search ancestors adds at
most two pivots per pivot depth, along the two paths to its extremes. For fixed $k,i$
the height of $M$ is determined. Summing over $i,k$ gives at most $O(\log^2(2q_0))$
groups and
\[
        O\left(\sum_{k<K}(k+1)q_k+\log^3(2q_0)\right)=O(q_0)
\]
mark occurrences at a node. The last $2K$ turns identify the candidate intervals of
indices and block offsets since $k+\log q_k<2K$. Use masks on these slots to
distinguish original paths from additional occurrences. Each tuple checks starts,
continuations, terminations and the prescribed closure. No separate absolute height or
rank is needed per mark.

\subsection{A linear formulation independent of the objective}

Put $d=\lceil\log(n+2)\rceil$, $U_0=d+10$, $U=q_0 U_0$ and $T=\lceil\log U\rceil$.
Apply Lemma~\ref{lem:walk} to the $d$-bit codes of $y+1$ for $-1\le y\le n$. Call one
execution a walk. Include the answers for every seed in the record vector of
Section~\ref{sec:gram}. We call the tables for one seed a copy. All comparisons within
a copy use that seed.

\paragraph{Requests and answers.}
For each ordinary state and tuple make a table of nonnegative masses for the answers to
the following simultaneous requests on the marks present, including meeting endpoints.
\begin{itemize}
\item Distribute up to $R_*=C_0(q_0+\log^2(2q_0)T)$ walks arbitrarily among the marks,
for a sufficiently large absolute constant $C_0$. Allow any subset of the probes from
these walks, including walks with arbitrary search outcomes.
\item In addition request the exact positions of up to six marks in total.
\end{itemize}
Identify repeated probes. A probe specifies its mark, step, test number and prefix
length, or its mark and bit index for a direct bit query. Exact positions must respect
the order within a group. At the meeting they must lie in $[l_M-1,r_M]$. Wherever an
exact position is present, all probes of that mark must agree with it. At a verifier
the actual answer is known. Every violation has zero mass since it occurs on no tree.

Use~\eqref{eq:records} and~\eqref{eq:shift}. By Lemma~\ref{lem:records} the empty
masses agree across seeds, summing out answers gives the smaller request and the edge
equations hold for every shared request.

\paragraph{One mark at a time.}
Fix $h,k$, a block offset relative to the split and a mark index, or fix $h,k$ and one
of the two meeting endpoints. We count each group once, regardless of how many patterns
use it. The original path retains the offset and index or the endpoint role. For each
$G,y$ count starts with $G_M=G$ and position $y$. This count is independent of the seed
on each tree. It also equals the number of terminations with these data, since each
original path has one verifier. Both identities carry over to the LP. At termination
the ordinary tuple determines the position. Thus the sampled tree preserves the
expected count even if the sampling depends on the seed. We count only the original paths.

\paragraph{Projection.}
Preserve the letters by the ordinary transition marginals. At a meeting use the local
expectation of the full evaluation for each correction and pattern, skipping the
correction whenever one of its cuts lies outside $[l_M,r_M]$. To see why six positions
suffice, put
\[
 A_\nu(t)=\ind_{\{y_\nu<t\}}\quad(0\le\nu\le q),\qquad A_{-1}(t)=1,\qquad A_{q+1}(t)=0 .
\]
A proposed label $s\in\{0,\ldots,q+1\}$ has indicator $A_{s-1}(t)-A_s(t)$. Take the
expectation of the product of these factors for the at most three cuts, using the table
on the at most six indicated marks. The product is an event indicator on every tree.
Its mass is nonnegative since we can sum the entries of this one table on which the
event holds. Normalization and all marginal identities hold tree by tree and hence by
Lemma~\ref{lem:records}. In particular
\[
                       \Prb(V(t)>\nu)=\Prb(y_\nu<t).
\]
The same calculation holds conditionally on any allowed probe answers of positive mass.
With unnormalized masses the calculation is linear.

More explicitly, fix an address $d$ and a seed. Let $\tau$ range over the meeting
tuples, $P$ over the corrections and their candidate patterns there, and $\mathbf s$
over the at most $(q+2)^3$ choices of labels for their cuts. Write $m(\tau,P,\mathbf
s)$ for the mass just computed and $C_d(\tau,P,\mathbf s)$ for the correction from
Section~\ref{sec:marks}, with value zero on failed membership. The projected coordinate
for this seed is
\[
 F_d(1,1)+\sum_{\tau,P,\mathbf s} C_d(\tau,P,\mathbf s)\,m(\tau,P,\mathbf s).
\]
All coefficients are known before an objective is given. On a single tree the sum uses
exactly its labels and hence gives the full evaluation. Average these coordinates over
the seeds.

For each accepted word the uniform mixture of its exact shifted trees with truthful
answers in every copy satisfies all constraints. Equation~\eqref{eq:uniform-full} and
the preliminary error $3\eps/(8c)$ bound the error in each expected score by
$324/q_0+3\eps/(8c)\le\eps$ for sufficiently large $c$. Taking convex combinations
gives $P_*\subseteq Q_*+B_\infty$.

\paragraph{Size.}
Encode the allocation of walks by unary lengths in the order of the mark slots.
Lemma~\ref{lem:walk} bounds the cost of requests and answers by $O(R_*T)$ bits, plus
$O(\log(n+q_0))$ bits for the six positions. The masks take $O(q_0)$ bits. The
$O(\log^2(2q_0))$ group headers each take $O(\log U_0)$ bits for the cover. Together
with the ordinary state of Section~\ref{sec:letters} without its position cells, this
costs $O(\log N+q_0 T)$ bits. The seed takes $O(T^2)$ bits. In total an entry requires
\[
   O\big(\log N+q_0 T+\log^2(2q_0)T^2\big)
       =O\big(\log N+Q\log(2Q)\big)
\]
bits of indexing information. If $U_0\le q_0^2$, use $T=O(\log q_0)$ and
$\log^4(2q_0)=O(q_0\log(2q_0))$. Otherwise $q_0\le\sqrt{U_0}$ and both $\sqrt{U_0}\log
U_0$ and $\log^4 U_0$ are $O(U_0)=O(\log n)$. The height range $H=O(m\log(nQ))$ enters
only polynomially. The number of marks tested per entry is $O(q_0)$.
Section~\ref{sec:computeGram} and Appendix~\ref{sec:readers} therefore give the same
bound, up to absolute constants in the exponent and polynomial factors in the input
length, for constructing the LP.

\subsection{Which comparisons to use for a given objective}

Fix a feasible LP point with projection $(\bar e,\bar v)$. To prove the reverse
inclusion it suffices, for each vector $w$ of score coefficients, to sample a word $x$
with
\begin{equation}\label{eq:uniform-goal}
       \E e(x)=\bar e,\qquad
       |w\cdot\bar v-\E[w\cdot v(x)]|\le\eps\|w\|_1 .
\end{equation}
Indeed, adding arbitrary letter coefficients gives the support inequality for
$P_*+B_\infty$. The distribution of $x$ may depend on $w$. This is where we use the
freedom to choose the comparisons.

\paragraph{Quantiles of the objective.}
Use $W$, $W_h$ and $T_h$ from Section~\ref{sec:dp}, skipping zero-weight heights.
Recall that $T_h$ starts at zero and ends at most at $5n$. In the dynamic program the
meeting could give all its descendants the length exponent for a grid in this
coordinate. The ordinary LP states know only the physical cover $J_M$. We first find
the span of the meeting inside the cover.

Divide the interval from $T_h(\min J_M)$ to $T_h(\max J_M)$ into $r_*=q_0^3 U_0^2$
equal bins of length $\eta_M$. Use half-open bins except for the final right endpoint.
For each internal boundary $b$ take the first physical cut $t$ with $T_h(t)\ge b$.
Testing $T_h(y)<b$ amounts to testing $y<t$. Every edge carrying a mark of the meeting
knows this list of thresholds from $J_M,h$ and the fixed objective. Repetitions are
allowed.

An erroneous membership test can cost a constant. We therefore use the fine grid for
endpoints. Use binary search with comparison walks to find the bins of the two meeting
endpoints and of the two endpoints of every participating block. Each search takes
$O(T)$ walks. The block endpoints will only test membership. The two meeting endpoints
delimit an estimated span of consecutive bins. If their answers are reversed use the
whole grid.

For an internal mark, a wrong test costs only $O(1/q)$. Here we use a coarser
partition. Put $r_k=q_0(k+1)^2$. Divide the estimated span into $r_k$ consecutive parts
of sizes differing by at most one, or use one bin per part if there are fewer bins. For
classification only, extend the first and last parts to include the rest of the grid.
If the meeting endpoints are classified correctly, every mark lies in the span. Before
extension each part then has length at most
\begin{equation}\label{eq:uniform-part}
        \frac{T_h(r_M)-T_h(l_M-1)}{r_k}+3\eta_M,
\end{equation}
since the endpoint bins add at most $2\eta_M$ to the span and rounding adds at most one
bin per part.

\paragraph{Merging the ordered lists.}
Find the part of the median internal mark of each block by binary search. If its answer
is $b$ in a range $[l,r]$, continue with $[l,b]$ for the left subtree of pivots and
$[b,r]$ for the right. Keeping $b$ on both sides allows ties. A binary search always
returns an index in the given range, even with faulty comparisons. The transcript of a
pivot is determined by the meeting endpoint transcripts, the transcripts of its pivot
ancestors and its own tests. Every edge retaining the pivot also retains these
dependencies.

For a range of $m$ parts the search takes $O(1+\log m)$ walks. The two new ranges have
sizes $m_1,m_2$ with
\[
                     (m_1-1)+(m_2-1)=m-1 .
\]
Thus at every pivot depth the sum of the excess sizes $m-1$ is at most $r_k$,
regardless of the answers. By concavity the cost of a full group is
\[
 O\left(\sum_{a=0}^{\log q-1}2^a\left(1+\log(1+r_k/2^a)\right)\right)
       =O\left(q(1+\log(1+r_k/q))\right)=O(q(1+k)).
\]
For the middle bound substitute $a=\log q-j$ and use $\sum_{j\ge1}2^{-j}j=2$. In
particular the cost is linear in $q$ at $k=0$.

Inside a block at depth $i$ we only retain a consecutive interval of $O(q/2^i+1)$
original indices and their ancestors. At pivot depth $a$ the indices are spaced by
$q/2^a$. Hence at most $O(1+2^{a-i})$ remain, including the two possible extra ancestor
pivots. For $a<i$ pay $O(1+\log(1+r_k))$ per depth. For $a\ge i$ the same concavity
bound, now with $O(2^{a-i})$ pivots, gives a total of $O((q/2^i)(1+k+i))$. Sum over
$i\le\log q$ and allow the $k$ distances before reaching the block at full cost. At one
node for fixed $k$ this takes $O(q(1+k)^2+\log^3(2q_0))$ walks. Summing over $k<K$
costs $O(q_0)$ since $q=q_0 2^{-\lfloor k/2\rfloor}$. Endpoint searches over all groups
cost an additional $O(\log^2(2q_0)T)$. Choosing $C_0$ large enough covers the union at
a tuple and each incident edge.

\paragraph{Sampling a tree.}
Fix a seed and perform the searches in dependency order. A retained pivot has all its
ancestors, and the common cover determines the same tests at either end of an edge.
Lemma~\ref{lem:select} therefore applies, also jointly with the six exact positions.
Choose a uniform seed and sample from the enlarged flow~\eqref{eq:flow}. Every selected
probe agrees with its verifier by connectedness. A comparison based on these truthful
probes may still err.

\subsection{The error of the comparisons}

The LP and the sampled tree agree on the law of each meeting tuple with its
transcripts. Their conditional laws of the exact positions may differ. We compare both
evaluations with a third one determined by the tuple and transcripts alone.

\paragraph{Replacing a mark by an endpoint.}
For a block endpoint let $u$ be the lower end of its estimated bin in $T_h$
coordinates. For an internal mark take the lower end of its estimated part before
extension. Replace each test $\ind_{\{y<t\}}$ by $\ind_{\{u\le T_h(t-1)\}}$. Require
the first endpoint test to succeed and the last to fail for membership. Approximate the
rank by adding $S/q$ to the block origin for each successful internal test. As before
give a correction value zero on failed membership and skip it if a required cut lies
outside the meeting interval. Call this the proxy evaluation.

Condition on a positive-mass meeting tuple and its transcripts. In the LP the label
$V(t)$ determines a prefix of successful tests, and $\Prb(V(t)>\nu)=\Prb(y_\nu<t)$
holds under this conditioning. Compare the prefix with the fixed list of proxy tests,
which need not be ordered. A difference of memberships requires an endpoint mismatch.
If both memberships hold, the difference of the internal counts is at most the number
of mismatches. Thus the expected absolute discrepancy for a correction is at most a
constant times the sum over its cuts of
\begin{equation}\label{eq:uniform-mismatch}
 \sum_{\nu\in\{0,q\}}\Prb(\text{mismatch at }\nu)
 +\frac1q\sum_{\nu=1}^{q-1}\Prb(\text{mismatch at }\nu).
\end{equation}
Indeed a change of membership costs at most two, since one of the two evaluations
vanishes. Otherwise one wrong internal test changes a rank by $S/q$, hence each clipped
argument by at most $2/q$ and the correction by at most $6/q$. This reasoning compares
the joint labels of the cuts to the fixed proxy. For each cut the indicator that its
label exceeds $\nu$ has the required one-mark marginal. Linearity of expectation then
suffices for~\eqref{eq:uniform-mismatch}, without a joint law of all marks. The same
estimate holds in the sampled tree.

\paragraph{The cost of rounding within a part.}
When the meeting endpoints and the mark are correctly classified, a mismatch requires
$u\le T_h(t-1)<T_h(t)\le T_h(y)$. The entire increment of $t$ lies in the closure of
the indicated bin or unextended part. The coefficient weight charged to a mark is
therefore at most $W_h/n$ times the length of that bin or part. The weights of the
marks in~\eqref{eq:uniform-mismatch} sum to at most three.

At fixed $h,k$ the meeting intervals are disjoint, with total length in $T_h$
coordinates at most $5n$. The covers $J_M$ with fixed $G_M=G$ have constant overlap.
The corresponding disjoint intervals have lengths greater than $2^{G-1}$, and those
whose covers contain a given cut are within distance $2^{G+1}+1$ of it. At fixed $G$
these disjoint intervals therefore fit in a window of length $O(2^G)$, so there are
only constantly many. Summing over the $O(U_0)$ choices of $G$ bounds the number of
covers charging any increment of $T_h$ by $O(U_0)$. Since we divide each covered span
by $r_*$, we obtain $\sum_M\eta_M=O(nU_0/r_*)$. These estimates hold in expectation
under the LP tuple masses as well, since sampling preserves those masses.
By~\eqref{eq:uniform-part} the total rounding charge for fixed $h,k$ is
\[
              O\left(W_h\left(\frac1{r_k}+\frac{U_0}{r_*}\right)\right).
\]

\paragraph{Seeds and selected positions.}
For fixed $h,y$ call a seed bad if the comparison of $y$ with any grid threshold from
any possible cover containing $y$ is wrong. There are at most two origins per exponent
since $o_M$ is a multiple of $2^{G_M}$. Thus at most $O(U_0r_*)$ thresholds enter the
definition, covering even adaptive searches. By Lemma~\ref{lem:walk} the fraction of
bad seeds is bounded by
\[
                          \delta=O(U_0r_*U^{-32}).
\]

We cannot apply this bound after conditioning on the meeting. Instead fix $h,k$, a cut
$j$ and one role and index as in the count of starts. Let $m_{G,y}$ be the common
expected number of starts for this role with data $G,y$. A meeting containing $j$
requires $|y-j|\le 2^G+1$. Drop the condition that the meeting contains $j$ but retain
this necessary inequality. Averaging over seeds, the expected number of bad occurrences
in these meetings is at most
\[
          \delta\sum_{G,y:\,|y-j|\le 2^G+1}m_{G,y}=O(\delta U_0).
\]
Indeed, at any fixed seed the counts are realized at the verifiers in the sampled tree.
For each $G$ only constantly many disjoint meeting intervals of length greater than
$2^{G-1}$ can satisfy the distance test. This argument bounds both the LP and the
sampled tree.

\paragraph{Propagation of search errors.}
Condition again on the seed, the ordinary meeting tuple and its transcripts. If a
meeting endpoint is misclassified, charge the full constant error to this event. An
unrestricted endpoint search fails only on a bad seed for its position. Now suppose
both meeting endpoints are correctly classified. Write $c_\nu$ for the true part of an
internal mark and $\widehat c_\nu$ for its reported part, fixed by the transcripts. In
either evaluation,
\[
 \Prb(c_\nu\ne\widehat c_\nu)
 \le 2\sum_{\gamma\text{ on the pivot path to }\nu}
          \Prb(\text{bad seed for }(h,y_\gamma)).
\]
Here the pivot path includes $\nu$ itself. Every comparison boundary for a part is a
boundary of the fine grid. If the seed is good for a mark, binary search returns its
true part clamped to the search range, even if an earlier error excluded the true part.
Indeed, every comparison retains the half containing the clamped index. Now suppose
$c_\nu<\widehat c_\nu$. Either a comparison of this mark failed or the lower bound of
its search was too large. In the latter case the bound was the answer at a smaller
ancestral pivot $\gamma$. The pair law has $c_\gamma\le c_\nu$, so the probability of
this event is at most $\Prb(c_\gamma<\widehat c_\gamma)$. Iterate and use the symmetric
argument for the other inequality. This needs only pairwise order, available even under
the conditional LP laws.

Remove the conditioning before applying the estimate on bad occurrences. Summing over
meetings containing $j$, the charge per score at distance $k$ is $O(\delta
U_0\log(2q_0))$ since a pivot path has at most $1+\log q$ vertices and the $q-1$
internal terms in~\eqref{eq:uniform-mismatch} have weight $1/q$ each. There are only
constantly many choices of correction, pattern and cut at this distance. Now sum both
kinds of error over heights and distances. Since $\sum_{k\ge0}1/r_k=O(1/q_0)$, the
expected absolute discrepancy in the objective between either evaluation and the proxy
is at most
\[
 O\left(W\left(\frac1{q_0}+\frac{U_0\log(2q_0)}{r_*}
                      +\delta U_0\log^2(2q_0)\right)\right)=O(W/q_0).
\]

For the last equality use $U_0r_*=q_0^3U_0^3=U^3$, so $\delta=O(U^{-29})$. There are
$K=O(\log(2q_0))$ distances and $\sum_h W_h=W$.

The expected proxy values coincide by construction. The sampled tree also preserves the
letter marginals and satisfies the shift inequalities. Applying~\eqref{eq:uniform-full}
to that tree gives
\[
      |w\cdot\bar v-\E[w\cdot v(x)]|
          \le O(W/q_0)+3\eps W/(8c)\le\eps W
\]
for a sufficiently large absolute $c$. This proves~\eqref{eq:uniform-goal} and
Theorem~\ref{th:uniform}.\hfill\qedsymbol

For $\beta>\sqrt Q$ we have $\log(2Q)=O(\log(2+\beta))$. Since the maximum norm
dominates the weighted norm, Theorem~\ref{th:uniform} proves Theorem~\ref{t:tree} in
this range. It remains to obtain the smaller exponent when $\beta\le\sqrt Q$.

\section{Approximation in weighted \texorpdfstring{$L_p$}{Lp} norms}\label{sec:weighted}

We prove Theorem~\ref{t:tree} for $\beta\le\sqrt Q$.
The construction of Section~\ref{sec:uniform} treats the two anchors and
the intermediate cut $j$ alike. This is wasteful when $p$ is small.
We know the weight $\mu_i$ of each pair of anchors before choosing the
objective. We can therefore adapt a subdivision of the line to those
weights. When the line itself is short, we can even distinguish all
positions of the anchors. In both cases each interval still pays for
its worst cut.

We evaluate the score in the block of $j$, the \emph{target}. We pass
information about each anchor from its block, the \emph{source}, to
the target and continue down the tree until the rank of $j$ is known
to the required precision. At each of $\log q$ successive levels a new
block might supply a list of $q$ marks. Keeping every list would cost
$q\log q$ bits even at constant cost per mark. At depth $t$ in a
target, however, only $q/2^t$ consecutive labels remain possible for
the rank. We exploit this decrease to pass successively less information
about the sources.

\subsection{Sampling on a tree}\label{sec:glue}

We first give the sampling argument independently of intervals. A
computation starts with a label for each address and ends with a score
that depends on the label and on a continuation. The addresses split
between the children of a node. Even a child of small total weight may
receive all addresses of a sample. We give each child its own sample
and fill part of the parent sample by copying distinct slots from the
children. Theorem~\ref{th:renew} bounds the cost of the slots we cannot
copy.

\subsubsection{A sampling estimate}
The continuation eventually chosen by the rounding can depend on the sampled records.
We therefore bound the error simultaneously over the possible continuations. For a
class $\mathcal F$ of bounded functions define
\[
  \mathcal R_r(\mathcal F)=
  \sup_{z_1,\ldots,z_r}\frac1r\mathbb E_\xi\sup_{f\in\mathcal F}
                      \left|\sum_{j=1}^r\xi_j f(z_j)\right|,
\]
where the $\xi_j$ are independent fair signs and the records may repeat. We use this
absolute version of worst-case Rademacher complexity throughout.

Write $N_r$ for the largest number of distinct evaluation vectors of the functions on
$r$ records. If every function has magnitude at most $A$, then
\begin{equation}\label{eq:rad}
                \mathcal R_r\le A\sqrt{2\ln(2N_r)/r}.
\end{equation}
To see this, fix $r$ records and a possible evaluation vector $v$.
For $\tau>0$,
\[
 \E_\xi \exp\left(\tau\sum_j \xi_jv_j\right)
     =\prod_j\cosh(\tau v_j)
     \le \exp\bigl(\tau^2 r A^2/2\bigr),
\]
where $\cosh x\le\exp(x^2/2)$ follows by comparing coefficients.
Bound the exponential of the maximum by the sum over both signs
of every vector. Jensen's inequality for the logarithm bounds the
expected maximum divided by $r$ by
$\ln(2N_r)/(\tau r)+\tau A^2/2$.
For $A>0$ choose $\tau=\sqrt{2\ln(2N_r)/r}/A$. For $A=0$ the
claim holds directly.

Suppose each record has a position and the continuation assigns
nondecreasing labels from a set of $M$ ordered labels to the positions.
The score at a record may be any fixed function of the label there.
Then
\begin{equation}\label{eq:monotone}
                     N_r\le\binom{r+M-1}{M-1}.
\end{equation}
Sort the records by position, breaking ties in a fixed order.
The multiplicities of the $M$ labels determine the entire sorted
sequence and hence every score, including those of records at the
same position with different scoring functions. Inserting $M-1$
separators among $r$ identical objects counts the possible multiplicity
vectors. Ties can only reduce the count.

\subsubsection{Local data}

Consider a finite rooted tree of choices. A state at a node specifies the information
shared with its parent. A permitted tuple at that node consists of its state, a local
choice and the states of its at most two children. We call these the ordinary states
and tuples. A tree of compatible tuples is a solution. Nonnegative masses on tuples sum
to one at the root and agree on every common state. As usual, one can sample a solution
with the prescribed tuple marginals by conditioning on each incoming state~\cite{KK}.
Additive outputs of the tuples then have their prescribed expectations.

We describe the additional data for one computation. Several computations may run
simultaneously on overlapping parts of the tree. All choices, addresses and labels form
finite sets.
\begin{enumerate}
\item At the node where the computation starts there is a set of addresses $a$ of
nonnegative weights $w_a$. The starting tuple knows a label $x_a$ for each address. At
each visited tuple the computation either stops for all its remaining addresses or
partitions them among the participating children. Every branch stops. A shared state
specifies the active computations, their list lengths and label domains, and the
addresses and weights reaching it. Write $W_u$ for their sum at $u$.
\item Each address and label specify a record $z(a,x_a)$, usually the pair itself. Each
complete solution supplies a function $f$ of the records. Its intended value is $\sum_a
w_a f(z(a,x_a))$. Each address reaches exactly one terminal tuple. The terminal tuple
determines its score without any further information from ancestors, for \emph{every}
label. At each tuple $u$ the possible restrictions of $f$ to the records at $u$ belong
to a specified class $\mathcal F_u$, including the case when the computation starts and
ends at the same tuple. The class is fixed given the tuple, before any lists are
sampled. A sign of a coefficient can be included in the score.
\item Give node $u$ a list length $k_u\ge1$. At an ordinary tuple there are joint label
laws for arbitrary lists of $k_u$ requests at $u$ and $k_v$ requests at each
participating child $v$. Shorter lists are allowed. The requests may repeat and a
repeated address has a common label. The laws are consistent under deletion and
permutation of slots, including moving the same requests between the parent and child
lists whenever admissible. At the starting tuple the labels are the known ones.
\item The laws on the list shared across an edge agree after multiplying by the tuple
masses and summing over the other choices on the two sides. With several computations,
require the joint versions of these laws and identities. The local value is the sum of
the terminal scores evaluated in their respective one-address laws, weighted by tuple
masses and address weights.
\end{enumerate}
These requirements concern distributions of queried labels. They do not require a table
indexed by every possible address list. Section~\ref{sec:local} constructs the laws
from much smaller tables.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
\node[draw=ink,rounded corners=2pt,minimum width=3.45cm,minimum height=.72cm,fill=ink!4] (u) at (0,0) {$k_u$ slots at $u$};
\node[draw=accent,rounded corners=2pt,minimum width=3.45cm,minimum height=.72cm,fill=accent!5] (l) at (-3.15,-1.55) {$k_l$ slots at $l$};
\node[draw=accent,rounded corners=2pt,minimum width=3.45cm,minimum height=.72cm,fill=accent!5] (r) at (3.15,-1.55) {$k_r$ slots at $r$};
\draw[->,thick,ink] (u) -- node[above left] {$W_l$} (l);
\draw[->,thick,ink] (u) -- node[above right] {$W_r$} (r);
\node[align=center] at (0,-2.36) {$W_l+W_r=W_u$};
\end{tikzpicture}\par\smallskip

\parbox{.91\linewidth}{\small\refstepcounter{figure}\textbf{Figure \thefigure.} The children partition the addresses of
$u$. Each child has its own sample. We fill part of the parent list from distinct slots
in the child lists. A single joint law labels all three lists.}
\end{minipage}\end{center}

\begin{theorem}[Replacement on a tree]\label{th:renew}\normalfont
Under the preceding assumptions, for each computation and each of its nonterminal
tuples $u$ choose a positive integer $r_u\le k_u$ at most the length available at every
participating child. Write $o$ for the starting node. There is a distribution on
solutions preserving every ordinary tuple marginal with the following guarantee. Sum
over the computations the absolute differences between their local values and their
expected intended values. The sum is at most the expectation of the total of the
following charges, one per computation
\begin{equation}\label{eq:renew}
  2W_o\,\mathcal R_{k_o}(\mathcal F_o)
  +2\sum_{\substack{u\ {\rm internal}\\r_u<k_u}}
       W_u\left(1-\frac{r_u}{k_u}\right)
                 \mathcal R_{\min(r_u,k_u-r_u)}(\mathcal F_u).
\end{equation}
The sum in~\eqref{eq:renew} runs over the nonterminal nodes of the computation in the
realized solution. The distribution may depend on the weights. In particular a split
costs nothing if each child can accommodate the incoming length and we choose $r_u=k_u$.
\end{theorem}
\begin{proof}
The construction is local. We specify a joint distribution on the incoming and outgoing
lists at every tuple. The incoming list will use slots from the outgoing lists,
although the final sampling of the tree proceeds from the root to the leaves.

\paragraph{Filling the lists.}
A computation with $W_u=0$ at $u$ uses empty lists and contributes zero throughout that
subtree. Ignore children of weight zero in the following draws. Condition on the
ordinary tuple at $u$ and abbreviate $r=r_u$. Draw independent lists at its children,
$k_v$ addresses at child $v$, independently with replacement with probabilities
$w_a/W_v$. Fill the first $r$ slots at $u$ as follows. Draw $r$ names of children
independently with probabilities $W_v/W_u$. For each named child use distinct slots of
its list in uniform random order, one for each occurrence of its name. Copy those
addresses to the first $r$ slots. Draw the remaining $k_u-r$ addresses independently
from the distribution $w_a/W_u$ at $u$. At a terminal tuple draw all its addresses
directly. Do this independently for the address lists of all computations. Then label
all slots jointly by the given law. A copied address has the same label in both lists.

Conditional just on the ordinary tuple, the $k_u$ addresses at $u$ are independent with
law $w_a/W_u$. Indeed, given the child names, distinct slots of each independent list
are used. Mixing the names with the indicated probabilities gives the required product
law since the address sets partition. The joint law of their labels depends only on
these requests by deletion. In particular the labeled list is exchangeable.

\paragraph{Gluing the lists.}
At a common edge keep the state, its lists and their labels. At each tuple keep also
the selected child names and indices as private local choices. At either endpoint the
kept addresses have the prescribed product law given the ordinary tuple. Their label
law after deleting the other slots is precisely the one for the kept requests. The
address probabilities are determined by the common state. The agreement of the
unnormalized label laws now gives equal enlarged edge marginals. Draw an enlarged root
tuple and sample enlarged tuples down the tree independently conditional on their
incoming enlarged states. Indeed the root has the prescribed law. If an edge has its
prescribed enlarged marginal, multiplying that marginal by the conditional distribution
at the lower end recovers the enlarged tuple law there. Edges of zero mass are never
reached. This proves the assertion by induction and recovers the ordinary tuple masses
after forgetting the lists.

\paragraph{The copied slots.}
Let $Z_u(g)$ be $W_u$ times the empirical average of $g$ on the labeled list at $u$.
Write $Z'_u(g)$ for the corresponding average using just the first $r$ slots, with the
same multiplier $W_u$. For the eventual continuation $f$,
\begin{equation}\label{eq:copy}
       \mathbb E[Z'_u(f)\mid\text{ordinary tuple at }u]
       =\mathbb E\left[\sum_v Z_v(f)\ \middle|\ \text{ordinary tuple at }u\right].
\end{equation}
To verify this identity, keep the ordinary tuple and all outgoing enlarged states, and
forget the incoming lists. Given the ordinary tuple, the selections of names and slot
indices are independent of the outgoing address lists by construction. After deleting
the incoming labels, the outgoing label law also does not depend on these selections.
Hence they retain their original probabilities even after the outgoing enlarged states
are fixed. Conditional on these states the subtrees below them are sampled
independently of the selections. Every child score on every slot is determined there,
since a terminal tuple evaluates its address for every possible label. We may therefore
average over the selections with all child scores fixed. In particular, the value
assigned to a copied record by the eventual continuation is the same at the parent and
the chosen child. Each copied slot selects a given slot at $v$ with probability
$(W_v/W_u)/k_v$, so its expected score is $\sum_v Z_v(f)/W_u$. This
proves~\eqref{eq:copy}. Conditioning also on the incoming list would invalidate this
calculation.

\paragraph{The discarded slots.}
For $r=k_u$ we have finished the comparison. Otherwise bound $|Z_u(f)-Z'_u(f)|$ by the
supremum over $g\in\mathcal F_u$. This difference is $W_u(1-r/k_u)$ times the
difference of the two averages on the first $r$ and the remaining $k_u-r$ slots, up to
sign. Shorten the larger group to $m=\min(r,k_u-r)$ uniformly without replacement,
independently of the observations. For each fixed $g$ the shortened average has
conditional expectation equal to the old average. Moving the supremum and absolute
value inside this conditional expectation therefore gives an upper bound.

Conditional only on the ordinary tuple, the two lists
$z_1,\ldots,z_m$ and $z'_1,\ldots,z'_m$ are jointly exchangeable.
Independently swap the two members of each pair with probability
one half. This preserves the distribution. For any fixed two lists,
averaging over the swaps gives
\[
  \E_\xi\sup_{g\in\mathcal F_u}
   \frac1m\bigg|\sum_{j=1}^m\xi_j(g(z_j)-g(z'_j))\bigg|
       \le 2\mathcal R_m(\mathcal F_u)
\]
by the triangle inequality. Multiplying by $W_u(1-r/k_u)$ gives
the term at $u$ in~\eqref{eq:renew}. We need exchangeability only
before the eventual continuation is fixed.

\paragraph{The endpoints.}
At the starting tuple the labels are known. Let
$P_o(g)=\sum_a w_a g(z(a,x_a))$. Conditional on this tuple,
an independent second list with the same product law has empirical
sum $\widetilde Z_o(g)$ with expectation $P_o(g)$. Consequently
\[
 \E |P_o(f)-Z_o(f)|
 \le \E\sup_{g\in\mathcal F_o}|\widetilde Z_o(g)-Z_o(g)|
 \le 2W_o\mathcal R_{k_o}(\mathcal F_o).
\]
The first inequality uses the supremum and Jensen's inequality,
and the second uses the same swaps as above. At a terminal tuple
$u$, the expectation of $Z_u(f)$ conditional on this tuple equals
the sum of its local values, since the score of every possible
labeled address is already determined there.

For each realized computation we have
\[
 P_o(f)-\sum_{u\ {\rm terminal}}Z_u(f)
 =P_o(f)-Z_o(f)+
 \sum_{u\ {\rm internal}}\bigg(Z_u(f)-Z'_u(f)
      +Z'_u(f)-\sum_{v\ {\rm child\ of}\ u}Z_v(f)\bigg).
\]
Every noninitial list cancels once. Take expectations.
The last two terms inside the parentheses cancel in expectation
by~\eqref{eq:copy}. Apply the triangle inequality to the remaining
differences and sum over the computations.
\end{proof}

\paragraph{Alternative parents.} The proof also permits alternative subtrees described
by a finite acyclic system of states. A state may be reached from several parent
tuples. Use its total incoming mass, with the same summation for each enlarged
marginal. Sampling conditionally on the incoming enlarged state recovers these masses
by induction in topological order. In our application a type occurs at most once in a
solution. When a shared state identifies a computation but forgets which root started
it, we sum the signed expectations in~\eqref{eq:copy} over all occurrences of that
computation before taking absolute values. Every outgoing list then occurs once as an
incoming list farther down. The local bounds add as before. No equality conditional on
a forgotten root is required.

\subsection{Short descriptions of the anchors}\label{sec:medium}

For each interaction we describe the two ends of the source and $q-1$ internal marks.
We can afford high precision at the two ends. Using the same precision at every mark
would give an exponent linear in $p$.

Consider a cell of width $u$ containing $m$ marks. If it contains an anchor as well,
the normalized error at that anchor may be of order $m/q$. At the $P$th moment the cell
then costs a quantity proportional to $u(m/q)^P$. To pay for it by charging
proportionally to its $m$ marks, we want $u m^{P-1}$ to be small. We will subdivide
crowded cells until this holds. In a cell with few marks we can instead use the short
comparisons of Lemma~\ref{lem:walk}.

For the remainder of this section take the rank tree of Section~\ref{sec:letters} at
the original accuracy $\eps$.

Put
\[
 P=\max(2,\lceil\beta\rceil),\qquad D_k=P+k+6,\qquad A_k=D_k^4.
\]
Use the \emph{weighted case} if $p\le\lceil L\rceil$ and the \emph{physical case}
otherwise. In the former case $P\ge p$. In the latter case $P\ge L$ and we prove a
uniform bound using the length of the word. Ignore heights with no queries.

All choices of parameters can be made exactly on rational inputs. Compute $\lceil
L\rceil$ as the first integer $d\ge0$ with $2^d\ge 1+n/Q$. Then
$\lceil\beta\rceil=\min\{\lceil p\rceil,d\}$, using $d$ for $p=\infty$. Use the
construction of this section whenever $\lceil\beta\rceil\le\lceil\sqrt Q\rceil$ and the
uniform construction otherwise. Integer squaring suffices for the latter comparison.
This rule includes all $\beta\le\sqrt Q$ and throughout its first branch we have
$P=O(\sqrt Q)$, the only restriction on $P$ needed for the size bound.

\subsubsection{The coordinate system}
Here $T_h$ will count just the anchors. Unlike~\eqref{eq:weight-coordinate}, it must be
defined before the score coefficients are known. In the weighted case, for each
nonempty height class put
\[
 \mu(h)=\sum_{i:h_i=h}\mu_i,\qquad
 T_h(j)=j+1+\frac n{\mu(h)}\sum_{i:h_i=h}\mu_i
   \bigl(\ind_{\{a_i\le j\}}+\ind_{\{b_i\le j\}}\bigr)
 \quad(-1\le j\le n).
\]
In the physical case put $T_h(j)=j+1$. The coordinate starts at zero, ends at most at
$3n+1\le4n$, and has increments at least one. In the weighted case the total weight of
anchors whose entire increment lies in an interval of length $u$ is at most $\mu(h)
u/n$. This holds even with tied anchors, counting both types with multiplicity.

For a height-$h$ block $B$ with physical interval $[L_B,U_B]$ put
\[
 M_B=T_h(U_B)-T_h(L_B-1),\qquad G_B=2^{\ceil{\log M_B}}.
\]
For an interaction $E$ let $g=\max_{B\in E} G_B$. Thus $M_B\le g\le 2\sum_{B\in E}M_B$
for each participating block. The numbers $G_B$ are checked locally at $B$ and their
maximum is checked where the blocks meet.

\subsubsection{One block at one resolution}\label{sec:desc}
Fix a retained interaction with $q=q_k\ge1$ and one of its blocks $B$. Temporarily
write $[L,U]$ for its physical interval, $S=S_h$ and $r_0$ for the left endpoint of the
full rank block. All cells are half-open and aligned at integer multiples of their
lengths. At $q=1$ we omit the comparison and leave the affected argument at one,
incurring error at most $1/q$. We describe the case $q\ge2$.

\paragraph{Membership.}
For each of $z=L-1,U$ record the cell containing $T_h(z)$ at mesh
$\gamma=\max(1,g/q^{D_k})$. For an anchor $a$ and any stored cell $[u,v)$ of $T_h(z)$,
\begin{equation}\label{e:test}
 \ind_{\{T_h(a-1)<u\}}\le\ind_{\{a\le z\}}
                    \le\ind_{\{T_h(a)<v\}}.
\end{equation}
Indeed $T_h(a-1)<u\le T_h(z)$ implies $a-1<z$, and $a\le z$ implies $T_h(a)\le T_h(z)<v$.

We certify $a\in[L,U]$ if the upper test for $L-1$ is zero and the lower test for $U$
is one. A true membership can fail certification only when an endpoint test is
ambiguous. Then the entire increment of $a$ lies in its cell. At mesh one this is
impossible. In the weighted case the lost anchor weight is at most $2\mu(h)g/(nq^P)$.
Indeed, ambiguity for either endpoint requires $u\le T_h(a-1)<T_h(a)<v$. Each ambiguous
cell of length greater than one has length $g/q^{D_k}\le g/q^P$ and there are two
endpoints. There are no false certifications. In the physical case $n/Q\le 2^P$, and
$g\le 8n$ and $q=q_0 2^{-\lfloor k/2\rfloor}$ imply
\[
           g/q\le 8(n/Q)2^{\lfloor k/2\rfloor}\le 2^{D_k-2}.
\]
Since $q\ge2$, this yields $g/q^{D_k}\le1$ and hence mesh one.

The two endpoint cells, the first length-$g$ cell containing $T_h(L-1)$ and the lengths
are the \emph{header}. We include the orientation and distance needed to identify the
interaction. The state stores its absolute height once. Each header uses a relative
height and a distance, both $O(K)$, so only $O(\log(2K))$ additional bits are needed
per header.

\paragraph{Marks.}
For $\nu=1,\ldots,q-1$ let $z_\nu$ be the last cut of $B$ of rank strictly below
$r_0+\nu S/q$, using $L-1$ if no such cut exists. The marks are sorted and may
coincide. If $a$ is in $B$, then $z_\nu<a$ exactly when $r(a)\ge r_0+\nu S/q$. Thus the
number of such marks is $\floor{(r(a)-r_0)q/S}$. After multiplication by $S/q$ and
addition of $r_0$ this gives $r(a)$ to within $S/q$.

Use the two consecutive cells of length $g$ beginning with the one in the header. They
contain all $T_h(z_\nu)$. Bisect occupied cells down to length $\max(1,g/q)$. At and
below this length, bisect a cell of length $u$ containing $m$ marks precisely when
\begin{equation}\label{e:split}
             u>1,\qquad m>A_k,\qquad u q m^{D_k-1}>g.
\end{equation}
The resulting ordered tree and its leaf multiplicities form the \emph{coarse
description}. Every mark in a nonunit leaf with $m\le A_k$ has an additional local
position. Subdivide such a leaf uniformly a further
\[
                  d_k=\lceil D_k\log A_k\rceil
\]
levels, stopping at length one if reached earlier. Use the index of the resulting
subcell as the local position, padding its binary code to $d_k$ bits. These positions
are \emph{not} part of the coarse description. In every other leaf take the leaf itself
as the final cell.

\paragraph{Accuracy with the local positions available.}
Write $y_\nu$ for the left endpoint of the final cell of $T_h(z_\nu)$. Estimate the
number of marks before anchor $a$ by
\[
                 U(a)=\sum_{\nu=1}^{q-1}\ind_{\{y_\nu\le T_h(a-1)\}} .
\]
This test is the complement of the lower test in~\eqref{e:test}. Let $m(a)$ be the
number of ambiguous tests. The entire increment $[T_h(a-1),T_h(a)]$ must lie in the
cell of an ambiguous test. Thus all ambiguous tests occur in a single final cell. In
the physical case every final cell is a unit cell. Indeed $g/q\le 2^{D_k-2}$, so for
$u>1$ and $m>A_k$ we have $um^{D_k-1}>g/q$. The remaining nonunit leaves reach length
one since $2^{d_k}\ge A_k^{D_k}\ge g/q$. Thus $m(a)=0$.

In the weighted case every nonunit final cell of length $u$ with $m$ marks satisfies $u
q m^{P-1}\le g$. For an unrefined nonunit leaf this follows from~\eqref{e:split} and
$P\le D_k$. For the uniform subdivisions use $m\le A_k$ and $u\le g/(q A_k^{D_k})$. Thus
\[
 |\widehat r(a)-r(a)|\le (1+m(a))S/q,\qquad
 \sum_{a\text{ in } B}\mu(a)m(a)^P\le \frac{\mu(h)g}{n},
 \qquad \widehat r(a)=r_0+U(a)S/q .
\]
Here we count each anchor incidence separately with $\mu(a)=\mu_i$ for an endpoint of
query $i$. A nonunit cell contributes at most $\mu(h) u m^P/n\le \mu(h)g m/(nq)$, and
unit cells contribute zero. Sum over the at most $q-1$ marks.

\paragraph{A comparison with all source marks available.}
For each retained interaction with $q\ge2$ designate a source block $B$ containing the
anchor and a target block $B'$ containing the cut $j$. For a singleton they coincide.
Use $\sigma=+1$ for a left anchor and $\sigma=-1$ for a right anchor. For distinct
blocks use only orientations consistent with the direction. Call the choice of blocks
and direction a comparison. The present comparison includes all queries of this height
whose indicated anchor is certified in $B$. Each contributes only at allowed cuts in $B'$.

Write $r_0,r_1$ for the left endpoints of the full source and target rank blocks. Define
\[
 V(j)=\floor{(r(j)-r_1)q/S},\qquad
 f_i(v,u)=\pi\left(\frac{\sigma S}{qs_i}(v-u+c_0)\right),\qquad
 c_0=(r_1-r_0)q/S .
\]
Thus $0\le U(a),V(j)\le q-1$. Start every coordinate at one. Where a comparison
applies, add $f_i(V(j),U(a))-1$. There is at most one correction per coordinate, since
membership tests have no false positives. Nonneighboring distinct blocks give a
saturated answer. The resulting two estimates are the arguments of the requested scores.

At depth $d=\min(h,\log q)$ below $B'$ the label $V$ is constant throughout each
retained node. More generally, at depth $t\le d$ the possible labels belong to a known
consecutive range of
\begin{equation}\label{eq:range}
                         M_t=q/2^t
\end{equation}
integers. Indeed, the last $t$ turns of the node encode an integer $c\in[0,2^t)$, and
its ranks lie in
$[r_1+cS/2^t,r_1+(c+1)S/2^t)$.
Hence its labels lie in $[c M_t,(c+1)M_t)$. This calculation needs no absolute rank. If
$q>S$, some of these integers are skipped, and each node at depth $h$ has a single
physical rank and hence a fixed label. The estimate $r_1+V(j)S/q$ has error less than
$S/q$.

\subsubsection{The error of complete descriptions}\label{sec:energy}

First compute each argument separately, with the resolution of its own interaction. At
a given cut the argument is one unless its source is certified and the comparison is
retained. For a fixed tree let $e_{ik}$ be the maximum over direction--cut pairs of
query $i$ whose own source and target have distance parameter $k$, counting only the
error in the indicated direction. Use zero for an empty set. Compare here with the
clipped differences of the certified integer ranks $r(j)$, and include missing
certifications and the discarded tail at $k=K$.

In the physical case the rank errors at both ends are at most $S_h/q_k$, so
$e_{ik}\le4/q_k$ since $s_i>S_h/2$. This also holds if $q_k\le1$ by clipping. We next
prove the corresponding moment bound for the weighted case.

Consider one actual interaction $E$ at $k$, and let $e_{iE}$ denote this error
restricted to $E$. Each affected query has an anchor in $E$. The weight of these
anchors, counted with multiplicity, is at most $(\mu(h)/n)\sum_{B\in E} M_B$. A failed
certification costs at most one. For a certified anchor $a$ the error is at most
$2(2+m(a))/q_k$ since $s_i>S_h/2$. Consequently
\begin{equation}\label{e:energy}
       \sum_i\mu_i e_{iE}^P
       \le (128/q_k)^P\,\frac{\mu(h)}{n}\sum_{B\in E}M_B .
\end{equation}
For details, write $M=\sum_{B\in E}M_B$ and $R=\mu(h)M/n$.
For $q_k\ge2$, the failed certifications have weight at most
$2|E|\mu(h)g/(nq_k^P)\le8R/q_k^P$.
For the remaining incidences the ambiguity moment is at most
$|E|\mu(h)g/n\le4R$. Using $(2+m)^P\le2^{P-1}(2^P+m^P)$, we get
\[
  \sum_i\mu_i e_{iE}^P
   \le \frac{R}{q_k^P}\left(8+2^{2P-1}(2^P+4)\right)
   \le \frac{R}{q_k^P}128^P .
\]
Here the maximum for a query is bounded by the sum of the
corresponding powers over its two anchors. The bound for an anchor
does not depend on the cut. For $q_k\le1$, including a discarded
pair charged to $K$, the error is at most one, so the bound $R$
on the affected weight suffices.

\begin{lemma}\label{lem:mean}
Under any distribution of ordinary trees satisfying the shift inequalities,
\[
       \left\|\left(\sum_{k=0}^K\mathbb E e_{ik}\right)_i\right\|_{p,\mu}
                         \le 6144/q_0 .
\]
In the physical case the stronger bound $96/q_0$ holds even in the maximum norm.
\end{lemma}
\begin{proof}
Write $\delta_k=2^{-k}$. For a fixed query and $k>0$, a positive error needs a neighbor
at distance $k$ at one of its two anchors, in one of two directions. Thus
$\Prb(e_{ik}>0)\le8\delta_k$ by~\eqref{eq:shift}. For $k=0$ the same bound follows from
$\delta_0=1$. In the physical case this gives, for each $i$,
\[
  \sum_{k=0}^K \E e_{ik}\le\sum_{k=0}^K (4/q_k)8\delta_k
      \le 96/q_0
\]
by~\eqref{eq:series}. In the weighted case we have
\[
  \mathbb E\sum_i\mu_i e_{ik}^P
       \le 16\delta_k(128/q_k)^P .
\]
To see this, bound each maximum to power $P$ by the sum of the powers
in~\eqref{e:energy}. Distribute $M_B$ over the physical cut increments of $T_h$. Each
such increment is counted in expectation at most $4\delta_k$ times by the two shift
inequalities. Use $T_h(n)\le4n$ and $\sum_h \mu(h)=1$. At $k=K$ the same charge applies
to all discarded pairs together, since at most one pair per direction is possible and a
discarded pair forces the record $K$. At $k=0$ the individual blocks count each
increment once.

Apply H\"older's inequality to $e_{ik}\ind_{\{e_{ik}>0\}}$ separately for each query.
Since $P\ge 2$,
\[
 \left(\sum_i\mu_i(\mathbb E e_{ik})^P\right)^{1/P}
 \le (8\delta_k)^{1-1/P}
           \left(\mathbb E\sum_i\mu_i e_{ik}^P\right)^{1/P}
 \le 16\delta_k\frac{128}{q_k}.
\]
The triangle inequality and~\eqref{eq:series} give $16\cdot128\cdot3/q_0=6144/q_0$ for
the $P$-norm. As the weights sum to one and $p\le P$, this bounds the $p$-norm as well.
\end{proof}

We used the small probability of a long interaction twice. Taking a moment of the
realized error and only then averaging over trees would leave just the factor
$\delta_k^{1/P}$. The additional factor $\delta_k^{1-1/P}$ lets the resolutions
decrease at a rate independent of $P$.

\subsection{Certifying short descriptions}\label{sec:certify}

We specify the information crossing each edge. A \emph{descriptor} of a mark gives its
coarse cell. In a nonunit leaf with at most $A_k$ marks it also gives the first and
last indices there, specified relative to the mark by two offsets. For other leaves it
includes a flag indicating that no refinement is used. A \emph{raw request} gives the
final cell as well. In the formulation only constantly many raw requests at a time will
be needed.

\begin{lemma}\label{lem:prune}
Within one description, any $s\ge1$ selected descriptors, including the choice of
marks, can be specified relative to the header in
\[
           O\big(s\log(4q/s)+s\log D_k+\sqrt{qs}\big)
\]
bits. A full description uses $O(q\log D_k)$ bits.
\end{lemma}
\begin{proof}
Keep the paths to the selected leaves, including their orientations, the number of
selected marks in each leaf and both root slots. At depth $i<\log q$ there are at most
$\min(2^{i+1},s)$ nodes, totaling $O(s\log(4q/s))$. At depth $\log q+j$ there are at most
\[
             \min\{s,q/A_k,q2^{-j/(D_k-1)}\}
\]
retained internal nodes by~\eqref{e:split}. Bound the minimum by the product of the
three arguments to powers $1/2,1/4,1/4$, respectively. Summing costs
$O(D_k\sqrt{sq}/A_k^{1/4})=O(\sqrt{sq})$. Parentheses, child flags and unary counts
give the tree encoding. Indeed the first levels through $\lfloor\log s\rfloor$ cost
$O(s)$, and the next cost $O(s)$ per level until depth $\log q$. At larger depths the
geometric factor is $2^{-1/(4(D_k-1))}$, whose series sums to $O(D_k)$. A selected set
of indices costs at most $\lceil\log\binom{q}{s}\rceil\le 1+s\log(eq/s)$ bits. Each
offset is at most $A_k$, so the subset and all offsets take $O(s\log(4q/s)+s\log D_k)$
more bits. Empty children need only a flag, and leaves not followed by further
bisections cost at most a constant per retained path end.
\end{proof}

Enumerate pruned shapes within these bounds, including the offsets of the selected
marks. A record tests the specified descriptors against the full list at its source or
target root, or its checked restriction on a verification path. An inconsistent
assignment has zero mass by Lemma~\ref{lem:records}. In particular, two marks in the
same refined cell specify the same interval of indices.

The header needs $G_B,g$, its first root index, and the two boundary cell indices. Each
length uses $O(\log(2+\log n))$ bits for its exponent. Relative to the first root, the
boundary cells need $O(1+D_k\log q)$ bits. To store the first root at a tree node we
need a known physical reference cut with coordinate distance $O(g)$ from $T_h(L-1)$.
Store the difference of the two length-$g$ cell indices in constant space. The
following routing supplies such a reference at every node. A transition reconstructs
absolute indices from its local endpoints before comparing descriptions.

\paragraph{Paths to the meeting node.}
For each retained neighboring interaction send both summaries from their blocks to
their least common ancestor. Check equality along these paths, including the guessed
common length $g$, and verify $g=\max G_B$ at the meeting. At the block itself check
$G_B$, the root origin, the endpoint cells and the partition rule using subtree
multiplicities. A singleton uses $g=G_B$ locally. On a path from a block to the
meeting, strictly below the meeting, the block is extreme in the path node's rank
interval, on the side of its neighbor. It shares an extreme physical cut with that
node. At the meeting the two blocks touch at the split, so the adjacent child endpoints
give the references. Here a summary may be read directly from the incoming child state
without storing it in the parent state.

On an edge whose lower node has height $t$, at most two such paths start at any height
$h\le t$ and leave the subtree. For them $k\ge t+1-h$. Thus the sum of their $q$ values
is $O(q_0)$ by the geometric series. Only $O(\log(2q_0))$ headers are present, since we
discard interactions with $q<1$. The total cost of the tree shapes and descriptors is
$O(q_0\log(2P))$ bits since $\log D_k=O(\log(2P)+k)$.

\paragraph{Routing without absolute ranks.}
At a split of height $h+k$ with $1\le k<K$, the only possible crossing
pair of neighboring height-$h$ blocks consists of the rightmost
geometric descendant of the left child and the leftmost geometric
descendant of the right child at depth $k-1$ in the children.
The occupation bits of Section~\ref{sec:letters} tell whether both exist. If so,
initiate the
two paths of the comparison at this split and verify both full
descriptions along those paths. Each tuple checks that its children
receive precisely the paths initiated there and the continuations of
the paths entering it. The shared boundary gives the same physical
references for the cells as before. 

\paragraph{Checking the marks.}
For a threshold $r_0+\nu S_h/q$ follow the route of Section~\ref{sec:verify}. At the
verifier check the claimed coarse cell and all requested probes or raw positions
against the actual cut. The final cell must contain its $T_h$ coordinate. The stored
turns give the required offsets even when a child is missing.

At a descendant only the consecutive subsequence of marks with thresholds still
unresolved there is needed. Its index range follows from the rank intervals and $q$.
Pass the tree pruned to the paths of these marks, preserving the two root slots and the
left or right orientation of every edge, with their leaf multiplicities restricted to
the subsequence. Each transition checks that the two child lists are exactly the
indicated restrictions and that all locally resolved marks pass their tests. Since the
marks are sorted, these checks verify precisely the original assignments. The node's
first physical cut provides the reference for the root index. Empty subsequences need
no data. The refined-group offsets of a retained mark refer to the full group at the
source, even if the child has only one mark from that group. They are passed unchanged.
Only the counts in the pruned tree are restricted. In this way a verifier knows both
the cell and the original index range needed for a comparison.

\paragraph{Returning to the target block.}
For a retained pair, pass the full source description from the meeting node to the
target block, checking equality along the path. This adds at most a constant factor to
the upward cost. At a singleton the full description is already present. Store it in
the target root state. Below that root, down to depth $\min(h,\log q_0)$, retain the
source header, namely the lengths, first root index and the two boundary cells needed
for membership. Equality is checked using absolute coordinates. At each node inside the
target the first physical cut provides the reference for the root index, since the two
blocks touch or coincide and their combined coordinate length is at most $2g$. On the
return path above the target use the extreme cut on the source side.

The tree data, headers and coarse descriptions specified so far form the \emph{ordinary
states}. They suffice to verify the coarse descriptions, even when some marks are later
omitted inside the target. Additional local positions and probe answers are excluded. A
local tuple consists of an ordinary state and the states of its at most two children,
subject to all the checks already specified.

\paragraph{Counting ordinary states.}
At most a constant number of comparisons with a given target height use a fixed node
inside their targets. A header descends at most $\log q_0$ levels. Including upward
paths and their reversals, there are $J=O(\log(2q_0))$ length exponents per node. These
take $O(\log n+J\log(2J))$ bits in total, by $(1+\log n)^J\le J!\exp(1+\log n)$. The
boundary indices take $O((P+K)\log^2(2q_0))$ bits in total. The height and the two
truncated gap distances add $O(\log(H+2)+\log Q)$ bits. The choices of an automaton
transition or an endpoint state cost $O(\log N)$ bits. Section~\ref{sec:local} counts
the remaining path data together with their probes.

\subsubsection{Comparisons for a fixed objective}\label{sec:quantile}

We derive the number of probes that the formulation has to allow by considering a
single objective. Fix the score coefficients $w_{ij\lambda}$ and recall
$\alpha_i=\sum_{j,\lambda}|w_{ij\lambda}|$. Every source description has a header,
hence a known set of certified anchors of the indicated direction at that height. For a
singleton use a single search for both directions. Pool the certified left and right
anchors, counting both incidences if both are certified. Give each incidence weight
$\alpha_i$, independently of the location of the target cut. The rule below uses only
this header, the objective, the requested descriptors and probes. In particular no
unobserved ancestor of a node may be used to select its tests.

\paragraph{One refined leaf.}
Let $C$ be a coarse cell with $m\le A_k$ marks and additional local positions. Use the
certified anchors $a$ with $T_h(a-1)\in C$. Their total weight is $W_C$. For each
possible left endpoint $y$ of a final subcell define
\[
             D(y)=\sum_{a:\ T_h(a-1)\in C,\ T_h(a-1)<y}\alpha_{i(a)},
\]
where the sum uses just these anchors with their multiplicities. If $W_C>0$, assign $y$
the bin $\min\{m-1,\lfloor mD(y)/W_C\rfloor\}$. If $W_C=0$, use a single bin. Delete
empty bins. Use the smallest possible endpoint in a bin as its representative.
Replacing $y$ by the representative changes the tests $\ind_{\{y\le T_h(a-1)\}}$ on
anchors of total weight at most $W_C/m$. Indeed, if $y_1\le y_2$ are the extreme
endpoints in a bin, the total weight of disagreements is $D(y_2)-D(y_1)\le W_C/m$. This
includes the last bin where equality is possible. Every other disagreement in this bin
is among these. The internal bin boundaries are at most $m-1$ thresholds on the
$d_k$-bit local position.

\paragraph{Finding the bins.}
Arrange indices $1,\ldots,q-1$ as a perfect binary search tree with median root. We
call the ancestors of an index, including itself, its pivot path. In each refined leaf
process marks in ancestor order. A pivot searches by ordinary binary search among the
bins still possible between the answers of its smaller and larger ancestors in this
leaf. Both bounds are inclusive. Absent bounds are replaced by the two extremes. Use
Lemma~\ref{lem:walk} for each comparison with
\[
                   U_k=(D_k+10)^6 .
\]
Use one seed per $k$ for every comparison at that distance. Each binary search returns
an index in its allowed range for \emph{any} answers, so the representatives $\widehat
y_\nu$ are ordered. The first pivot in the leaf is well defined since its indices form
an interval. A pivot outside the leaf sends all indices of the leaf to one side. At
unrefined leaves set $\widehat y_\nu=y_\nu$ without probes.

The proxy label $\widehat U(a)$ counts the tests $\widehat y_\nu\le T_h(a-1)$. For any
fixed ancestor-closed set of indices its answers can be computed without any other
indices. A pivot knows the bounds it needs from precisely the ancestors in its own
leaf. Their descriptors specify the same leaf, its multiplicity and usable local
positions.

\paragraph{Number of comparisons.}
For a single description suppose $s$ indices are needed and include their pivot paths.
At pivot depth $j$ at most $v_j=\min(2^j,s)$ searches are required. The sum of the
numbers of candidate bins minus one over the searches at this depth is at most $q$.
Indeed, a search over $b$ possibilities gives two inclusive ranges whose excess sizes
sum to $b-1$. Apply this separately in each leaf, forwarding an unsplit range unchanged
through pivots outside that leaf. The original bin counts sum to at most $q$. For a
partial description the searches coincide with the corresponding searches in the full
description on each legal tree. The bound therefore covers every realizable transcript.
Concavity bounds the number of comparisons by
\[
 C_1\sum_{0\le j<\log q}v_j\big(1+\log(1+q/v_j)\big)
             = O\big(s\log^2(4q/s)\big).
\]
Indeed $v\log(1+q/v)$ is nondecreasing in $v$, so we may use the upper bound $v_j$ in
Jensen's inequality. For $j=\lfloor\log s\rfloor-a$ the summand is
$O(2^{-a}s(\log(4q/s)+a))$. The remaining $O(\log(4q/s))$ terms are each
$O(s\log(4q/s))$. There are $O(s\log(4q/s))$ indices after adding the ancestors. By
Lemmas~\ref{lem:prune} and~\ref{lem:walk} the descriptors, choices of probes, arbitrary
subsets of these probes and answers together cost at most
\begin{equation}\label{e:budget}
                   C_2 q (s/q)^{1/3}\log D_k
\end{equation}
bits, with an absolute constant $C_2$. Here one may encode the number of walks per
pivot in unary. For the estimate use the boundedness of $x^\eta\log^a(4/x)$ on $(0,1]$
for fixed $\eta>0$ and $a\ge0$. More explicitly, with $x=s/q$ the walk cost divided by
$q$ is $O(x\log^2(4/x)\log D_k)$. After adjoining ancestors the relative number of
descriptors is $O(x\log(4/x))$. Their square-root term divided by $q$ is
$O(\sqrt{x\log(4/x)})$. Both fit~\eqref{e:budget}. The bound for $s=0$ is zero.

\subsection{The local tables}\label{sec:local}

We define the tables on the rank tree as in Section~\ref{sec:flows}. The LP is
independent of the objective. There are two uses of a source description.

\begin{enumerate}
\item From the verifiers to the source root, on to the meeting, and back down to the
target root, we transmit the coarse data and allow enough probes to perform all needed
searches. We call these the verification paths. Their purpose is to make the proxy
positions known at the target root.
\item Below the target root the number of possible target ranks decreases. Here we
request only subsets of the source data. We first specify the list lengths required by
the sampling argument.
\end{enumerate}

At a target root start a separate copy of the source data for transmission below that
root. Tie its requests to the original data there. Below the root the copies are
distinguished by role, even when a verification path runs along the same edge. Thus we
need no identification of remote occurrences of a mark in a sampled solution.

\subsubsection{One resolution for two arguments}\label{sec:joint}

We use this rule both for all true final cells and for all proxy positions. For a
target block, an argument is active if there is a retained comparison of resolution at
least two certifying its anchor. For either direction the source is the target itself,
the neighbor on the appropriate side, or absent. Group the queries at that height
according to these two choices. The headers determine the groups throughout the target.
Begin with the constant $F_{ij\lambda}(1,1)$. If neither argument is active there is no
correction.

In one of the at most eight remaining patterns, use the smaller resolution $q$ of the
active comparisons, or the only one available. From a source of resolution $q_c$ retain
marks with indices $\nu q_c/q$ for $1\le\nu<q$. The resulting source label is $\lfloor
U_c(a) q/q_c\rfloor$ since the tests form a prefix. Compute $V$ at resolution $q$ as
well. This changes either rank estimate by less than $S_h/q$, hence each clipped answer
by at most $4/q$. Inactive arguments remain one.

For a score address $a=(i,j,\lambda)$ write $G_a(v,\mathbf u)$ for $F_{ij\lambda}$
applied to the two estimated arguments, using the common target label $v$ and the one
or two active source labels $\mathbf u$. Round all entries of $\mathbf u$ down to
multiples of $b$ to obtain $\mathbf u_b$. In particular $\mathbf u_q=\mathbf0$. Use the
identity
\begin{equation}\label{eq:tel}
 G_a(v,\mathbf u)=G_a(v,\mathbf 0)+\sum_{\ell=0}^{\log q-1}
 \left(G_a(v,\mathbf u_{2^\ell})-G_a(v,\mathbf u_{2^{\ell+1}})\right).
\end{equation}
In an active pattern the first term replaces the baseline and needs only the target
label and the headers. The sum telescopes since $\mathbf u_1=\mathbf u$ and $\mathbf
u_q=\mathbf0$. In each coordinate the two rounded values at $b$ and $2b$ differ by zero
or $b$. Each difference at $b=2^\ell$ has magnitude at most $2b/q$, since each entry
changes by at most $b$ and $F$ uses the maximum norm. We use no continuity of this
difference as a function of $v$. The common resolution is at least two whenever the
pattern is active.

For example, at $q=8$ a source label $5$ passes through the values $0,4,4,5$ as $b$
decreases from $8$ to $1$. The last step changes a clipped answer by at most $2/8$. The
first step may cost a constant, but it needs only the mark with index $4$ at this
resolution.

\subsubsection{The number of simultaneous requests}

For each grid $b=2^\ell$ take one computation in Theorem~\ref{th:renew}. An address has
weight $|w_{ij\lambda}|$, and its label consists of the active proxy counts at the
common resolution, rounded down to multiples of $b$. The score at the terminal tuple is
the corresponding difference in~\eqref{eq:tel} multiplied by $\sgn w_{ij\lambda}$.
Rounding from $b$ to $2b$ requires no additional information. At a node $u$ let
$\mathcal F_u$ consist of the scores obtained by allowing every nondecreasing
assignment of the possible target labels to the physical cuts there. For each fixed
address and source label the target label alone determines the score.

The computation for a pattern starts at the target block and ends at depth
$d=\min(h,\log q)$. By~\eqref{eq:range} there are at most $M_t=q/2^t$ consecutive
possible labels at depth $t$, and at depth $d$ the label is fixed. At $b=2^\ell$ the
score difference has size $O(b/q)$. With $M_t$ ordered labels, the estimate
in~\eqref{eq:rad} and~\eqref{eq:monotone} costs roughly $(b/q)\sqrt{M_t/K_{t,\ell}}$,
up to a logarithm. To obtain a summable multiple of $1/q$, we include $b^2$ in the list
length and use fourth powers in $t+1$ and $\ell+1$. The fourth powers also pay for the
logarithm. More precisely, take
\begin{equation}\label{eq:k}
                K_{t,\ell}=2M_t b^2(t+1)^4(\ell+1)^4
                \quad (0\le t\le d).
\end{equation}
Use $K_{d+1,\ell}=0$. A slot will request both active labels rounded to multiples of
$b$. Each label can be recovered in distribution from two marks with their pivot paths.

For each pattern, source occurrence and $\ell$, the allowed indices in the original
description are $jbq_c/q$ for $1\le j<q/b$. On the incoming edge at depth $t>0$ allow
any subset of at most $2K_{t,\ell}$ such indices. At a local tuple allow up to
\begin{equation}\label{eq:capacity}
                    2(K_{t,\ell}+2K_{t+1,\ell})
\end{equation}
indices, enough for the incoming and the two outgoing lists. The capacities bound the
number of distinct marks. A full coarse description and all its verification searches
are available at the initial tuple. The target height, source pattern, grid and
relative orientation identify each list. The edge state includes these data regardless
of the referring parent. More precisely, the physical interval filters the addresses by
$j$, the headers decide both memberships, and the relative heights determine the
resolutions and $t$. The last $t$ turns specify the target range as
in~\eqref{eq:range}. Thus the same address arriving through different parent tuples has
the same score on any given continuation below the edge. Allocate requests for all
possible patterns before testing which queries they serve. Take the union of the
requests simultaneously across patterns, source occurrences, grids and all computations
at this state or tuple. Identify repeated indices of the same original description.
Include all subsets. This prescription also covers a terminal node that still has
children for other computations.

\subsubsection{The request families}

Use the records of Section~\ref{sec:gram} for every vector of seeds in
Section~\ref{sec:quantile}, using the same seed at all occurrences of a given $k$. The
vector costs $O(\sum_{k<K}\log^2 U_k)=O(\log^3(2q_0))$ bits, since $K=O(\log q_0)$ and
$D_k=O(\sqrt Q+K)$. For each ordinary source-root tuple the joint mass of that tuple
and any one raw mark is independent of the seed, since its indicator on a tree is
independent of the seed. Average the projected vectors over the seeds.

At each edge state and each tuple take the following requests simultaneously.
\begin{itemize}
\item On a verification path use all its needed marks, including the additional
ancestors specified below. The entire coarse data for them are ordinary state or tuple
data.
\item Inside targets use the subsets in~\eqref{eq:capacity} and the preceding edge
rule. Include the pivot paths of the selected indices in the original description. Ask
for the descriptors of the resulting set. Also allow up to a fixed constant number of
extra single indices per description with their pivot paths. In particular allow eight
such extra indices on an edge, and their union over the incident edges in a tuple, plus
eight new ones.
\item On these sets allow arbitrary executions of the comparison walks with their
probes, up to the comparison count of Section~\ref{sec:quantile} with a sufficiently
large absolute constant for each set before adding its pivot paths. For several lists
one may add the budgets. Include all subsets. The choice of an execution is specified
by its walk through the tree of prefix lengths. No choice of an objective or of a list
of thresholds occurs in these requests.
\item Additionally allow up to eight raw mark requests in total, with their
descriptors. These are for local comparisons and the projection. No enumeration of
joint raw values on an entire strip of marks is needed.
\end{itemize}
Here and below take downward closure, retaining descriptors for marks whose probes are
read. Allow at a tuple the union of the incident probe and descriptor budgets, and also
the budget for the local requests. For the raw values the bound of eight is a single
bound, not a sum over the edges. This suffices since we transport raw tests only by
marginalization, and glue only probe transcripts. Identify equal probes within a copy
of a description. At a local start identify the requests tied there, including any
requests on the incoming and outgoing lists of the computation.

Use~\eqref{eq:records} with the shift inequalities~\eqref{eq:shift}. In a legal tree
the descriptors and raw answers are those of the source list, including in its copies
below a target. Every requested probe is evaluated on the corresponding mark. This
specifies the vector $v_T$ without any choice of objective.

\paragraph{Additional verification paths.}
Whenever an original verification path uses an edge or tuple, keep also the marks on
its pivot path in the same description, with their descriptors and probes. Each added
occurrence is connected to its original path through the source root. An added copy
simply branches with a common answer at the branch point. The path to the actual
verifier is singled out by the threshold routing rule. The header accompanies each
path. The set added to an original path is determined by the index interval of the
original marks and the fixed pivot tree. A child receives the pivot closure of its own
interval. This closure is contained in the closure at the parent, so the tuple can test
equality of all shared fields. Added marks whose own threshold runs through another
child do not create a second verifier. The ordinary data on a pruned path are the
restriction of the full coarse description, including the offsets of the refined
groups. In particular, when checking whether a mark has reached its verifier we still
use its own rank threshold.

\paragraph{Counting.}
On a verification edge at distance $i$ inside the source block at most $O(q/2^i)$
original thresholds for that description remain, with $i\le\log q$. At each $i$ and $k$
a node has at most a constant number of such descriptions. At the $k$ levels up to the
meeting and on the way back use the full budget. Thus~\eqref{e:budget} gives in total
\[
 O\left(\sum_{k<K}q_k\log D_k
                 \left(1+k+\sum_{i\ge0}2^{-i/3}\right)\right)
                =O(q_0\log(2P)).
\]
On a target at depth $t$, grid $b=2^\ell$, a source at distance $k_c$ has $q_c=q_{k_c}$
marks up to one. The number $s$ requested before adding the pivot paths satisfies
\[
 \frac{s}{q_c}\le
 \theta_{t\ell}:=\min\{2^{-\ell},C_3 2^{2\ell-t}(t+1)^4(\ell+1)^4\}.
\]
Indeed $q\le q_c$, and the second bound follows from~\eqref{eq:k}
and~\eqref{eq:capacity}, since $K_{t+1,\ell}\le8K_{t,\ell}$. This estimate is for the
grid requests alone. Taking the two bounds to powers $3/4$ and $1/4$ gives
$\theta_{t\ell}\le C_3^{1/4}(t+1)(\ell+1)2^{-(t+\ell)/4}$. At a fixed node and depth
$t$ the target height is fixed, so at most eight patterns are active.
By~\eqref{e:budget} their cost, allowing every possible $k_c$, is bounded up to
constant factors by
\[
  \bigg(\sum_{k_c<K}q_{k_c}\log D_{k_c}\bigg)
  \bigg(\sum_{t,\ell\ge0} (t+1)^{1/3}(\ell+1)^{1/3}
            2^{-(t+\ell)/12}\bigg)
  =O(q_0\log(2P)).
\]
The second sum is the square of a convergent series, and
$\log D_k=O(k+\log(2P))$ in the first. The extra indices cost
$O(q_0^{2/3}\operatorname{polylog}(2q_0))=O(q_0)$ across the polylogarithmically many
roles. Each of the constantly many raw positions uses $O((P+K)\log(P+K)+\log n)$ bits
including its cell and mark name.

The headers on the paths use $O(\log n+(P+K)\log^2(2q_0))$ bits by the length encoding
above. Since $P=O(\sqrt Q)$ all data of one tuple, request and answer cost $O(\log
N+Q\log(2P))$ bits. The sets are enumerable in the resulting size bound. For example,
enumerate allowed subsets, pruned shapes and the unary allocations of walk lengths and
use Lemma~\ref{lem:walk}. Allowing all subsets of the resulting probes costs only one
more mask. Scan all strings of the indicated lengths and reject malformed codes using
the combinatorial syntax. To recover a subset from its lexicographic index, count the
completions at each successive choice using binomial coefficients. Coarse trees are
checked by a traversal, including the relative offsets, counts and stopping conditions.
The walk strings specify probe locations and answers without requiring any bin
boundaries. We never enumerate lists of addresses. Only the distinct mark indices,
their descriptors and the corresponding probes enter a request. A syntactically valid
but impossible event is a zero row by~\eqref{eq:records}. The encoding includes the
selected leaves and unary multiplicities, so the number of distinct tested marks also
fits the bit bound. Section~\ref{sec:computeGram} and Appendix~\ref{sec:readers} now
give the construction time. The numerical data have polynomial bit length in the input
length and the parameters, since the compressed scales are products of at most the
number of queries of input ratios or copies of $8n/\eps$.

\subsubsection{From tables to distributions}

For the proof fix the objective and a seed vector. First expose only the verification
searches. Read the descriptors on the pivot paths and perform the bin searches in
ancestor order. The incoming header, list lengths, grids and orientation are determined
by the state. They identify the addresses with cut in its physical interval. The pivot
paths are closed under ancestors, so Lemma~\ref{lem:select} gives an enlarged flow with
the verification transcripts. At a target root these transcripts determine all proxy
labels. Each selected probe agrees with its verifier because its occurrences are
connected. In particular, at each source root the positions in the sampled tree, when
queried with this seed, reproduce the stored bin estimates. To see this, start at the
highest pivot of a refined group. Its allowed range is fixed and its answers are
verified. Inductively the answers of the ancestor pivots fix the allowed range of the
next search, all its probes are verified, and its reported bin follows. The route back
to the target root preserves all these bins. Additional target requests retain their
marginal identities jointly with the verification transcripts. We use unnormalized
masses until we condition on a positive-mass tuple.

\paragraph{Projection and labels.}
The LP projects the letter indicators by the split and leaf variables. Fix a score
address $a=(i,j,\lambda)$ and write $F_a=F_{ij\lambda}$. Let $\tau$ run over ordinary
terminal tuples in active patterns reached by this address. For each such tuple, the
target label $V_\tau$ is fixed. Let $m_\tau(\mathbf u)$ be its unnormalized mass with
the indicated \emph{raw} source labels. We obtain these labels by rounding the counts
at their own resolutions $q_c$ down to the common resolution $q$ as in
Section~\ref{sec:joint}. Set
\[
  \bar v_a=F_a(1,1)+\sum_{\tau}\sum_{\mathbf u}m_\tau(\mathbf u)
                     \bigl(G_a(V_\tau,\mathbf u)-F_a(1,1)\bigr).
\]
Here $G_a$ uses the pattern and scales at $\tau$. On a tree the address receives the
baseline if inactive and otherwise has precisely one correction. This operation is
linear in unnormalized entries, and uses no objective. We also use the corresponding
proxy projection, with $\widehat U$ in place of $U$, only in the proof.

\begin{lemma}\label{lem:labels}
The raw projection is well defined and linear in the records, with the baseline
multiplied by $z_0=1$. The proxy labels for the lists in~\eqref{eq:k} have the joint
laws required by Theorem~\ref{th:renew}. In a terminal tuple the raw and proxy counts
of both active sources have a joint law. For one of these sources, conditional on the
tuple, the following bound holds whenever its mass is positive.
\[
 \mathbb E |U(a)-\widehat U(a)|
 \le\sum_{\nu=1}^{q_c-1}
 \Prb\bigl(\ind_{\{y_\nu\le T_h(a-1)\}}\ne
           \ind_{\{\widehat y_\nu\le T_h(a-1)\}}\bigr).
\]
\end{lemma}
\begin{proof}
Fix one of the source counts and denote its anchor by $a$ for this calculation. A
rounded proxy label $rb$ on the grid $b$ has indicator $A_r-A_{r+1}$, where
\[
 A_j=\ind_{\{\widehat y_{jbq_c/q}\le T_h(a-1)\}}\quad (1\le j<q/b),
 \qquad A_0=1,\quad A_{q/b}=0 .
\]
This follows from order. For an unrounded count use all indices and the appropriate
positions. For prescribed labels take the expectation of the product of their indicator
differences using the union of the indicated requests. Each rounded count requires at
most two indices in its own grid. The incoming list and the two outgoing lists
therefore fit~\eqref{eq:capacity} simultaneously. The pivot paths and all their probes
are covered by~\eqref{e:budget}. Any two tested proxy positions are ordered. In one
refined group their relative order follows from their common pivot ancestor and its two
inclusive ranges, and distinct groups have ordered cells. The raw positions satisfy the
same order within their own list. Hence each factor is nonnegative, and repeated
requests with inconsistent labels have product zero.

For each prescribed combination of labels, its mass is a sum of nonnegative entries of
the one request just described. On a fixed tree the labels are deterministic. Summing
over any slots, permuting them, passing to a coarser grid or restricting to an edge
gives the corresponding indicator identity on that tree. Lemma~\ref{lem:records}
transfers all these identities to the LP. This also proves the telescoping
in~\eqref{eq:tel} without a joint probability law on all marks.

For the simultaneous terminal comparison use at most two raw indices per source and the
extra pivot paths for the proxy tests. Each count is a prefix length. The probability
that it exceeds $\nu-1$ is the expectation of the corresponding test at $\nu$, also
jointly for a raw count and a proxy count, by the same telescoping. Indeed, summing
$A_r-A_{r+1}$ from $r=\nu$ to the last label leaves $A_\nu$. For integral counts $u,v$
in $[0,q_c-1]$,
\[
   |u-v|=\sum_{\nu=1}^{q_c-1}
            \big|\ind_{\{u\ge\nu\}}-\ind_{\{v\ge\nu\}}\big|.
\]
Taking expectations proves the bound, in fact with equality. For the raw projection it
suffices to sum over at most $q_0^2$ pairs of possible labels at an address. Each mass
is a sum of record coordinates with the required raw tests, so the projection is linear
and can be written within the construction bound.
\end{proof}

\subsubsection{The cost of using the proxy}\label{sec:proxy}

There are two comparisons to make. One compares the LP projection with its proxy
projection. The other compares the proxy with the complete description in the sampled
tree. In both, one must bound the effect of using a seed even though the selected
transcripts and the sampled tree may depend on it.

\begin{lemma}\label{lem:proxy}
For each of the two comparisons the absolute difference in the expected objective is at most
\[
                 C_4\,q_0^{-1}\sum_i\alpha_i
\]
for an absolute constant $C_4$. The expectations include the choice of seed.
\end{lemma}
\begin{proof}
First work at the source. In the LP we can condition on its ordinary root tuple and a
seed. In a sampled tree we will group occurrences using only the information carried to
the verifier. We bound the sum, over certified anchors, of the weights $\alpha_i$ times
the expected number of differing tests. Only marks in a refined group containing
$T_h(a-1)$ can change the test at $a$.

Fix a group $C$ of $m$ marks. A local position is bad for this seed if a comparison
with any of the at most $m-1$ fixed bin boundaries is wrong. For each fixed position
the bad fraction is at most $mU_k^{-32}$ by Lemma~\ref{lem:walk}. The bin boundaries
depend only on the objective, header and group, all fixed at this tuple. By the common
record representation the raw marginal of each position jointly with the ordinary
source tuple is the same at every seed.

For the sampled tree group the occurrences by role, absolute header, index and
descriptor of the refined group. On each tree the count of starts with a given local
position equals the count at their original verifiers with these data. The latter is
determined by ordinary tuples. Hence the sampled tree preserves the aggregate by
Section~\ref{sec:adaptivetests}. The certified anchors and bin boundaries depend only on the
retained data. We need no independence conditional on information forgotten along the
path.

In the sampled tree, if all positions on an ancestral path in this group are good,
binary search is correct successively at all these pivots. For the local law we need a
corresponding assertion using only pair marginals. Fix a positive-mass transcript of
the searches at the source. Write $c_\nu,\widehat c_\nu$ for the true and estimated
bins. The allowed range $[l_\nu,u_\nu]$ and $\widehat c_\nu$ are now fixed. If the
position is good, binary search returns the true bin clamped to this range, since all
its comparisons use actual probe answers. Thus $c_\nu<\widehat c_\nu$ at a good
position requires $c_\nu<l_\nu$. If $l_\nu$ is the smallest bin this is impossible.
Otherwise $l_\nu=\widehat c_\rho$ for a fixed earlier pivot $\rho<\nu$ in the group. In
the joint raw law of $\rho,\nu$ conditional on the transcript, $c_\rho\le c_\nu$. Hence
\[
 \Prb(c_\nu<\widehat c_\nu)
 \le \Prb(\text{position at }\nu\text{ is bad})
       +\Prb(c_\rho<\widehat c_\rho),
\]
omitting the last term for the smallest bin. The marginal of $\rho$ is the same in all
such pairs by Lemma~\ref{lem:records}. Iterate up the pivot path and use the larger
ancestors for the event $c_\nu>\widehat c_\nu$. This bounds the error probability by
twice the sum of the bad probabilities on the pivot path in this group. No common
distribution on all the raw positions was used.

Average over the seed and the transcripts. Per unit of the common positive mass of this
group, the weight of the changed tests is at most
\[
               W_C+2m^3 U_k^{-32} W_C\le 2W_C .
\]
Indeed correct binning costs at most $W_C/m$ per mark. A wrong bin costs at most $W_C$,
and each of the at most $m$ pivots has at most $m$ ancestors including itself. The
estimate uses the common seed marginals only after removing the conditioning on
transcripts. Summing the $W_C$ charges each certified incidence at most once in this
description, including both types of incidences for a singleton.

\paragraph{Transporting one test.}
Fix an address, a source role, a distance, and a mark index. On each
tree count disagreements of the raw and proxy tests at terminals
for this address. Their sum equals the count at the target starts
using this source and containing the specified cut. Indeed the
headers fix the stopping depth, the cut chooses the child at each
split, and the mark and its pivot path are copied from the same
source. Both counts are linear in the records by the extra request
allowance. Thus they agree in the LP.

Sum over the possible choices of the other source at the target
root. These events are disjoint, since the headers determine the
active comparisons. Dropping the condition that the cut lies in
this target can only increase the disagreement mass, by
nonnegativity. Each enabled source occurrence in the fixed role has
exactly one target, either itself or the prescribed neighbor. The
resulting count equals the count at the original sources by
one-to-one routing through the meeting. This equality holds tree by
tree and involves only the retained role, header, index, descriptors,
pivot transcript and raw answer. It therefore holds also for the LP.
Summing the address weights for any one query now costs at most
$\alpha_i$. The same charge is valid directly in a sampled tree.

Changing one source count from $U$ to $\widehat U$ changes the corresponding clipped
answer after coarsening by at most
\[
                   2|U-\widehat U|/q_c+2/q .
\]
Indeed the common counts are $\lfloor Uq/q_c\rfloor$ and $\lfloor\widehat
Uq/q_c\rfloor$ and $S_h/s_i<2$. Use the Lipschitz condition and sum the two source
bounds. For a fixed query define $B_i$ to be the sum of $1/q_k$ over the retained
source incidences of its two anchors, including the singletons. Any common $1/q$ used
by the query is at most $B_i$. The shift inequalities give
\[
                \mathbb E B_i\le
                \frac8{q_0}\sum_{k\ge0}2^{-k+\lfloor k/2\rfloor}
                =24/q_0 .
\]
Each anchor contributes once for its singleton and at most once in each direction for a
pair. For either comparison, after summing the objective over cuts, the group estimate
charges at most $(4/q_c)\sum_{i\ {\rm certified}}\alpha_i$ in aggregate for a
description, counting incidences with multiplicity. The extra coarsening terms cost at
most $4\alpha_i B_i$ for query $i$. For the LP, the sum of the coarsening charges can
equivalently be bounded separately for each anchor by passing the relevant header to
the target root and then the source. Thus one comparison costs at most $8\sum_i
\alpha_i \E B_i\le (192/q_0)\sum_i\alpha_i$. We may take $C_4=384$.
\end{proof}

\subsection{Accuracy of the short descriptions}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{t:tree} for $\beta\le\sqrt Q$]
Let $(\bar e,\bar v)$ be the projection of a feasible point. Fix the score coefficients
$w$ in Section~\ref{sec:quantile}. For the proof only, weight an address $a$ by $|w_a|$
and multiply its score by $\sgn w_a$. In each active pattern apply
Theorem~\ref{th:renew} to each difference in~\eqref{eq:tel}. The enlarged starting
tuple fixes all proxy labels. We apply the sampling argument to these proxy labels,
after exposing the verification transcripts as in Section~\ref{sec:local}. The shared
headers and physical interval specify the addresses at a node. Their sets partition at
each split, since the group stays fixed and the physical cuts partition.
Lemma~\ref{lem:labels} gives the required laws simultaneously. For computations with
the same height, pattern and grid, sum the signed expectations over their disjoint
occurrences before bounding the absolute difference. In particular the incoming state
need not identify the physical interval of an earlier target root.

We choose a uniform vector of seeds and sample as above for each choice. Compare the
four evaluations
\[
  \underbrace{\text{LP, raw}}_{\text{given projection}}
  \ \longrightarrow\ \text{LP, proxy}
  \ \longrightarrow\ \text{sampled tree, proxy}
  \ \longrightarrow\ \text{sampled tree, raw}.
\]
Lemma~\ref{lem:proxy} bounds the first and last changes in expectation. We now bound
the middle one.

\paragraph{Cost in a single target.}
At depth $t$ the continuation is the nondecreasing target label on the physical cuts of
the node. Apply~\eqref{eq:monotone} to any $r$ records, even with repeated cuts and
different query functions. Take $r=K_{t,\ell}/2$ at a split, which is allowed since
$K_{t+1,\ell}\ge K_{t,\ell}/2$ before termination. Take $r=K_{0,\ell}$ at the start. In
either case, $\binom{r+M_t-1}{M_t-1}\le\binom{r+M_t}{M_t}\le(e(1+r/M_t))^{M_t}$. Hence
\[
  \ln(2N_r)\le\ln 2+M_t\bigl(1+\ln(1+r/M_t)\bigr)
                  \le16M_t(t+1)(\ell+1).
\]
For the last inequality use $r/M_t\le2\cdot 2^{2\ell}(t+1)^4(\ell+1)^4$, so
$\ln(1+r/M_t)\le\ln 3+2\ell\ln 2+4t+4\ell$. The ratio $r/M_t$ avoids a factor $\log q$.
By~\eqref{eq:rad} the corresponding term of~\eqref{eq:renew} at a node $u$ is at most
\[
       \frac{4b W_u}{q}\sqrt{\frac{2\ln(2N_r)}r}
         \le \frac{24 W_u}{q(t+1)^{3/2}(\ell+1)^{3/2}} .
\]
Here $r\ge M_t b^2(t+1)^4(\ell+1)^4$ and $4\sqrt{32}<24$. In each realized target the
weights $W_u$ sum to $W_o$ at each depth. Since $\sum_{j\ge1}
j^{-3/2}\le1+\int_1^\infty x^{-3/2}\,dx=3$, the charge per start, including the
additional initial estimate and summing over grids, is at most
\[
  \frac{24W_o}{q}
   \bigg(1+\sum_{t\ge0}(t+1)^{-3/2}\bigg)
   \sum_{\ell\ge0}(\ell+1)^{-3/2}
   \le \frac{288W_o}{q}.
\]
The term $G_a(V,\mathbf0)$ and the baseline are evaluated exactly in expectation since
their contributions at the stopping tuples depend only on the ordinary fields.

\paragraph{Summing over the targets.}
Write $B_i$ for the sum of $1/q_k$ over the two anchors of $i$ and the retained
incidences at their respective source blocks, counting the singleton for each anchor.
By the shift constraints for the individual physical cuts,
\[
                 \mathbb E B_i\le
                 8\sum_{k\ge0}2^{-k+\lfloor k/2\rfloor}/q_0
                       =24/q_0 .
\]
These constraints hold in the distribution of Theorem~\ref{th:renew} because it
preserves ordinary tuple masses. Each address is corrected in at most one group. There
$1/q\le B_i$ since the coarser of the two active resolutions was chosen. Thus $\sum
W_o/q\le\sum_i \alpha_i B_i$ over all targets and groups before counting grids, where
$\alpha_i=\sum_{j,\lambda}|w_{ij\lambda}|$.

For any query the coarsening error at every cut is at most $4B_i$. The maximum error of
the separate comparisons is at most $\sum_k e_{ik}$ before coarsening. Since every
score is $1$-Lipschitz, Lemma~\ref{lem:mean} gives
\[
 \sum_i\alpha_i\sum_k\E e_{ik}
  =\sum_i\mu_i\frac{\alpha_i}{\mu_i}\sum_k\E e_{ik}
  \le \frac{6144}{q_0}\|w\|_{*,{\rm dual}}.
\]
Recall from Section~\ref{sec:reuse} that
\[
 \|w\|_{*,{\rm dual}}=\|(\alpha_i/\mu_i)_i\|_{p',\mu},\qquad
                   1/p+1/p'=1 .
\]
In particular $\sum_i\alpha_i\le\|w\|_{*,{\rm dual}}$. Apply Lemma~\ref{lem:proxy}
twice, once on either side of the sampling argument. Including the error of
Lemma~\ref{lem:gaps}, the total discrepancy is at most
\[
 \left|w\cdot\bar v-\mathbb E[w\cdot v(x)]\right|
 \le\left(\frac{6144+(4+288)24+2C_4}{q_0}+\frac{3\eps}{8}\right)
              \|w\|_{*,{\rm dual}}
 \le\eps\|w\|_{*,{\rm dual}} .
\]
Indeed $6144+292\cdot24+2\cdot384=13920$ and $q_0\ge2^{18}Q$. The sampled word $x$ is
accepted, and $\mathbb E e(x)=\bar e$ because the split and leaf masses are preserved.
For arbitrary coefficients $c$ on letter indicators we obtain
\[
  c\cdot\bar e+w\cdot\bar v
     \le\max_x\{c\cdot e(x)+w\cdot v(x)\}+\eps\|w\|_{*,{\rm dual}} .
\]
Separation from the compact convex set $P_*+B_*$ proves $Q_*\subseteq P_*+B_*$. It
suffices to construct the distribution separately for each objective.

Conversely fix an accepted word $x$. Average the record vectors of
its exact trees over the uniform shift. This point satisfies
\eqref{eq:records} by Lemma~\ref{lem:records} and satisfies~\eqref{eq:shift}.
Its letter indicators are $e(x)$. On each such tree the prescribed LP
projection evaluates exactly the raw comparisons at the common
resolution. No proxy or sampling error occurs. The maximum over
the cuts and functions of a query of its absolute mean error is at
most the mean of the corresponding maximum. By Lemma~\ref{lem:gaps}
and the coarsening estimate, this is at most
\[
       3\eps/8+\sum_k \E e_{ik}+4\E B_i.
\]
By Lemma~\ref{lem:mean} and the bound on $\E B_i$, its weighted norm
over queries is at most $3\eps/8+(6144+96)/q_0\le\eps$.
Taking convex combinations gives $P_*\subseteq Q_*+B_*$.
Finally $P=\max(2,\lceil\beta\rceil)$ implies
$\log(2P)=O(\log(2+\beta))$. The count in
Section~\ref{sec:local} gives both desired bounds.
\end{proof}

\section{A lower bound for truncated interval counts}\label{sec:threshold-lower}

We prove Theorem~\ref{th:threshold-lower} for unrestricted binary
decisions $x\in\{0,1\}^n$. Each interval contributes just one value,
\[
              c(I,s;x)=\min\left\{1,\frac1s\sum_{j\in I}x_j\right\},
                  \qquad s\in\mathbb Z_{>0}.
\]
For a list of $D$ such queries, write $c(x)$ for the vector of their
values. Set
\[
 P=\operatorname{conv}\{(x,c(x)):x\in\{0,1\}^n\},\qquad
 B_p=\{(0,y):D^{-1/p}\|y\|_p\le\eps\},
\]
with $1/\infty=0$. We identify the two indicators $1-x_j$ and $x_j$
with the single variable $x_j$. Thus~\eqref{eq:two} for equal weights
requires that the image $K$ of a lift satisfy
\[
                   P\subseteq K+B_p,\qquad K\subseteq P+B_p .
\]

We use $m$ blocks of $2^H$ positions each. In each block we let a solution
choose a position and an inequality choose a threshold. The
comparison gives a bit. With a fixed list of interval counts we can
evaluate a sparse quadratic function of these $m$ bits for every
choice of thresholds. We construct a function for which the matrix
of evaluations has nonnegative rank $H^{\Omega(m)}$. We then show that
a formulation with $s$ inequalities gives a decomposition of this
matrix into $O(s)$ nonnegative rank-one matrices, even with the
allowed error. Taking $m$ of order $t=\min\{n,1/\eps\}$ will give
the factor $t$ in the exponent of~\eqref{eq:sharp}. The number of
thresholds we can afford determines the other factor.

\subsection{Products of two comparisons}

Let $A=2^H$ and take $m$ consecutive blocks $B_1,\ldots,B_m$ of $A$
positions each. The parameters $m,A,H$ are local to this section.
A binary vector is \emph{canonical} if it has exactly one $1$ in each
block and is zero outside the blocks. Fix a nonempty proper prefix
of every block, and let $z_i$ be the sum of the bits in the prefix
of $B_i$. On a canonical vector $z_i$ indicates whether the selected
position belongs to the prefix.

For $i<j$ take the interval $I$ starting just after the prefix in block $i$ and ending
with the prefix in block $j$. Write $d=j-i$. On a canonical vector the number of ones
in $I$ is
\[
               (1-z_i)+(d-1)+z_j=d-z_i+z_j .
\]
This number falls below $d$ precisely when $(z_i,z_j)=(1,0)$. Thus
\begin{equation}\label{eq:threshold-product}
                 d\,c(I,d;x)=d-z_i(1-z_j),
       \qquad    z_i z_j=d\,c(I,d;x)-d+z_i .
\end{equation}

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.46cm,y=.72cm,font=\normalsize]
\fill[accent!15] (4,0) rectangle (19,1);
\foreach \a in {0,8,16}{
  \foreach \b in {1,...,7}{\draw[ink!28] (\a+\b,0)--(\a+\b,1);}
  \draw[ink] (\a,0) rectangle (\a+8,1);
}
\foreach \b in {1.5,12.5,22.5} \fill[ink] (\b,.5) circle (2.6pt);
\draw[accent,very thick] (4,0)--(4,1.35)--(19,1.35)--(19,0);
\node[above,accent] at (11.5,1.35) {$I$};
\node[below] at (4,-.08) {block $i$};
\node[below] at (12,-.08) {block $i+1$};
\node[below] at (20,-.08) {block $j=i+2$};
\end{tikzpicture}\par\smallskip

\parbox{.84\linewidth}{\normalsize\refstepcounter{figure}\textbf{Figure \thefigure.} The dots mark the ones. Here
$z_i=1$ and $z_j=0$. Only the middle block contributes to $I$, so clipping at $d=2$
leaves a deficit of one.}
\end{minipage}\end{center}

For each pair occurring in the quadratic function we include all
$(A-1)^2$ possible intervals of this form. In particular, changing
the prefixes changes only the coefficients of the affine expression
in~\eqref{eq:threshold-product}. The list of queries stays fixed.

\subsection{The cost of choosing thresholds}

Index the positions in a block in lexicographic order by
$w\in\{0,1\}^H$. A threshold $r=(\ell,u)$ with $1\le\ell\le H$ and
$u\in\{0,1\}^{\ell-1}$ gives the comparison
\[
                 b(r,w)=\ind\{w\le u0\,1^{H-\ell}\}.
\]
The right-hand side compares $w$ with the last position in the
subtree of strings beginning with $u0$. If $w$ starts with $u$,
the result is $1-w_\ell$. For $m$ blocks write $b(r,w)$ for the
vector of comparisons between a row $r=(r_1,\ldots,r_m)$ of
thresholds and a column $w=(w_1,\ldots,w_m)$ of selected positions.

For a signed measure $\phi$ on $\{0,1\}^m$, write
$\phi(f)=\sum_z\phi(z)f(z)$. Suppose all its marginals on sets of
at most $k$ coordinates are nonnegative. Then $\phi(g)\ge0$ for
every nonnegative $g$ depending on at most $k$ coordinates. We will
find a function $f$ that is nonnegative on the whole cube and
satisfies $\phi(f)<0$. The following Lemma bounds the nonnegative
rank of its matrix of evaluations, that is, the minimum number of
nonnegative rank-one matrices summing to this matrix.

\begin{lemma}[Ordered comparisons]\label{lem:threshold-lift}
Let $f:\{0,1\}^m\to[0,1]$. Suppose a signed measure $\phi$ on this cube has mass one,
$\sum_z|\phi(z)|\le 2^m$, and nonnegative marginals on every set of at most $k$
coordinates. If $\phi(f)\le-\eta<0$, then for $H\ge 4$ the matrix $F_{r,w}=f(b(r,w))$
has nonnegative rank at least
\[
                     \eta\,6^{-m}(\sqrt H/2)^k .
\]
\end{lemma}

\begin{proof}
Fix $z\in\{0,1\}^m$. In block $i$ choose $\ell$ uniformly from $1,\ldots,H$, choose a
uniform prefix $u$ of length $\ell-1$ and put
\[
                r_i=(\ell,u),\qquad w_i=u(1-z_i)v
\]
with a uniform suffix $v$ of length $H-\ell$. Make the choices independently across
blocks. This shared-prefix distribution, as in the study of greater-than
discrepancy~\cite{BW}, gives $b(r,w)=z$.

Consider one nonzero summand $h(r)g(w)$ in a nonnegative rank
decomposition of $F$. It is at most one on the whole matrix. In
particular, $\max_r h(r)\max_w g(w)\le1$. Dividing $h$ by its maximum
and multiplying $g$ by the same number puts both functions in $[0,1]$.
For this summand put
\[
                         f_{h,g}(z)=\E[h(r)g(w)\mid z].
\]
The conditional expectation refers to the experiment just described.
Since $b(r,w)=z$ in every outcome, summing $f_{h,g}(z)$ over the
decomposition gives $f(z)$.

We expand the suffix averages in $f_{h,g}$ one block at a time.
After processing $i-1$ blocks, each term of the expansion for $g$
has the form
\[
    \ind\{z|_S=a\}\,G(r_1,\ldots,r_{i-1},w_i,\ldots,w_m),
       \qquad S\subseteq\{1,\ldots,i-1\},\quad G\ge0 .
\]
Initially $S=\varnothing$ and $G=g$. Fix all arguments of $G$
except $w_i$. For $a'=0,1$ put
$G_{a'}(\ell,u)=\E_v G(u(1-a')v)$. As in the expansion for monotone
matching~\cite{matching}, write
\[
 G_{z_i}=\min(G_0,G_1)+
            \sum_{a'=0}^1\ind\{z_i=a'\}(G_{a'}-G_{1-a'})_+ .
\]
This gives three nonnegative terms of the required form. The last
two specify one more bit of $z$.

Use the $L_2$ norm for the product of the row distributions in the
processed blocks and uniform positions in the remaining blocks.
Replacing $G$ by $\min(G_0,G_1)$ does not increase this norm. Indeed,
the square of the minimum is at most $(G_0^2+G_1^2)/2$. By Jensen's
inequality the expectation of the latter is at most $\E G^2$, since
choosing the bit at $\ell$ uniformly gives a uniform position.

Each term specifying the extra bit gains a factor $2/\sqrt H$.
To see this, condition again on the other arguments of $G$. For
uniform $w_i$ let $M_j$ be the mean of $G$ conditional on the first
$j$ bits of $w_i$. At a prefix of length $j-1$ the two child means
differ from $M_{j-1}$ by $\pm(G_0-G_1)/2$, with $\ell=j$.
Moreover, $M_j-M_{j-1}$ has mean zero conditional on that prefix,
so it is orthogonal to each earlier difference. Hence
\[
 \E_{\ell,u}(G_0-G_1)^2
    =\frac4H\sum_{j=1}^H\E(M_j-M_{j-1})^2
    =\frac4H \E(G-M_0)^2\le\frac4H\E G^2 .
\]
Each remainder has square at most $(G_0-G_1)^2$. Integrating over
the other arguments proves the factor.

At the end, multiply each term by $h$ and average over the rows.
The distribution of the rows is independent of $z$. A term specifying
$j$ bits is therefore the indicator of their assignment times the
constant $\E[hG]$. This constant lies in $[0,(2/\sqrt H)^j]$ by
Cauchy--Schwarz and $\|h\|_2,\|g\|_2\le1$. Terms specifying at most
$k$ bits have nonnegative $\phi$-average. Each other term contributes
at least $-2^m(2/\sqrt H)^k$ by the bound on $\sum_z|\phi(z)|$ and
$H\ge4$. There are at most $3^m$ terms. For $s_0$ summands this gives
\[
           -s_0\,6^m(2/\sqrt H)^k
           \le\sum_{h,g}\phi(f_{h,g})=\phi(f)\le-\eta .
\]
Rearranging gives the claimed lower bound.
\end{proof}

\subsection{Local distributions for parity equations}

We choose parity equations such that every assignment violates
many equations, whereas consistent distributions on small sets of
variables satisfy every equation they contain. One auxiliary bit per
equation lets us express the violation cost by a quadratic polynomial.
Subtracting a constant then gives the desired negative average.

\begin{lemma}[A quadratic with negative signed average]\label{lem:threshold-base}
For every sufficiently large integer $N$, put $M=64N$ and $m=N+M$. There are triples
$I_e$ of distinct indices in $\{1,\ldots,N\}$, with no pair of indices in two triples,
and bits $c_e$, for $1\le e\le M$, such that
\[
          L(z)=\sum_{e=1}^M\left(\sum_{i\in I_e}z_i-2z_{N+e}-c_e\right)^2-M/8
\]
lies in $[M/8,9M]$ on $\{0,1\}^m$. There is a signed measure as in
Lemma~\ref{lem:threshold-lift} with $k=\Omega(m)$ and $\phi(L)=-M/8$.
\end{lemma}
\begin{proof}
Choose the triples successively. At each step choose uniformly among
the three-element subsets of $\{1,\ldots,N\}$ containing no pair
used in an earlier triple. There are at most $3M$ forbidden pairs,
each excluding at most $N-2$ triples. Hence at every step we have
at least $\binom N3-3M(N-2)\ge\frac12\binom N3$ choices for
sufficiently large $N$. Having fixed the triples, choose independent
fair bits $c_e$. For any assignment to the
first $N$ bits, the number $X$ of violated equations
\[
                  \sum_{i\in I_e}z_i\equiv c_e\pmod 2
\]
is binomial with parameters $M$ and $1/2$. By Markov's inequality,
\[
 \Prb(X<M/4)\le 3^{M/4}\E[3^{-X}]
               =\bigl(2/3^{3/4}\bigr)^M .
\]
The probability that some assignment violates fewer than $M/4$
equations is at most $2^N(2/3^{3/4})^{64N}$, which tends to zero.
Each violation costs at least one regardless of the auxiliary bit,
and each square is at most nine since its argument lies in $[-3,3]$.
This gives the required range of $L$.

For a set $J$ of equations let $\partial J$ consist of the indices
occurring an odd number of times in their triples. Adding the
equations modulo two prescribes the parity on $\partial J$. For
an absolute $\delta>0$ we can also require
\begin{equation}\label{eq:threshold-expansion}
                 |\partial J|\ge |J|/2\qquad (|J|\le\delta N).
\end{equation}
Indeed, put $a_s=\lfloor7s/4\rfloor$ and take $\delta<1/2$.
The probability that some $s$ equations together use at most $a_s$
indices is at most
\begin{align*}
 \binom Ms\binom N{a_s}
     \left(\frac{2\binom{a_s}3}{\binom N3}\right)^s
   &\le \left(\frac{64\mathrm e N}{s}\right)^s
      \left(\frac{\mathrm e N}{s}\right)^{7s/4}
      2^s\left(\frac{7s}{4N}\right)^{3s}\\
   &=\bigl(C(s/N)^{1/4}\bigr)^s .
\end{align*}
Fix the $s$ steps and a set of $a_s$ indices. Conditional on the
entire history before any one of these steps, the probability of
choosing a triple in the set is at most $2\binom{a_s}3/\binom N3$.
Successive conditioning gives the product bound, including when
the specified steps are not consecutive. We then take the union
over the steps and index sets. The second inequality uses $\binom ab\le(\mathrm e
a/b)^b$, $s\le a_s\le7s/4$ and
$\binom{a_s}3/\binom N3\le(a_s/N)^3$. Choose $\delta$ such that
$C\delta^{1/4}<1/3$. Summing over $1\le s\le\delta N$ gives a
probability less than $1/2$. If the $3s$ occurrences use $v>7s/4$
indices, at least $2v-3s>s/2$ indices occur exactly once. This
proves~\eqref{eq:threshold-expansion}. For large $N$ the two failure
probabilities sum to less than one. Fix a system with both properties.

\paragraph{A consistent law on small sets.}
Fix $U\subseteq\{1,\ldots,N\}$ of size at most $\delta N/4$. For $S\subseteq U$ call
$J$ a certificate of $S$ if $\partial J=S$ and $|J|\le\delta N/2$. We include
certificates using variables outside $U$ since these variables cancel in the sum of the
equations.

A certificate is unique by~\eqref{eq:threshold-expansion} applied to the symmetric
difference of two certificates of $S$. Also the symmetric difference of any two
certificates has size at most $\delta N$ and boundary contained in $U$. Its size is
therefore at most $2|U|\le\delta N/2$. The certified subsets of $U$ form a vector space
under symmetric difference and their prescribed parities add modulo two.

Take the uniform law satisfying the prescribed parities of a basis of this space. For a
basis of size $d$ the corresponding linear map over $\mathbb F_2$ has rank $d$. Thus
there are $2^{|U|-d}$ solutions. Adding a parity outside this space increases the rank
by one, so exactly half the solutions give each value of that parity. Hence for
$\chi_S(z)=(-1)^{\sum_{i\in S}z_i}$ we have
\[
         \E\chi_S=
         \begin{cases}
           (-1)^{\sum_{e\in J}c_e} & \text{if $J$ certifies $S$},\\
           0 & \text{otherwise}.
         \end{cases}
\]
These moments determine the law, since the indicator of an
assignment $a$ on $U$ is
$2^{-|U|}\prod_{i\in U}(1+(-1)^{a_i}\chi_{\{i\}})$.
The displayed moments depend on $S$ alone. The law for $U$ thus
restricts to the law for any subset of $U$. Each equation supported
on $U$ holds with probability one since it certifies its own triple.

\paragraph{The auxiliary bits.}
Put $k=\lfloor\delta N/12\rfloor$. For a request of at most $k$ of
the $m$ bits use the law on the requested original indices together
with all triples defining requested auxiliary bits. There are at most
$3k\le\delta N/4$ such original indices. Set
\[
                  z_{N+e}=\ind\left\{\sum_{i\in I_e}z_i\ge2\right\}
\]
for each requested auxiliary bit. Restricting the request preserves
the law, since each auxiliary bit uses the same three original bits.
The sum in a triple is in $\{0,1,2,3\}$ and has parity $c_e$.
Thus it equals $2z_{N+e}+c_e$ under the law on these four bits.

For $|S|\le k$ let $\lambda_S$ be the mean of $\chi_S$ in this law
on $S$, and set all higher moments to zero. Put
\[
                \phi(z)=2^{-m}\sum_{S\subseteq\{1,\ldots,m\}}
                                      \lambda_S\chi_S(z).
\]
Since $\chi_S\chi_T=\chi_{S\triangle T}$ and a nonempty parity is
balanced on the cube, $\phi(\chi_T)=\lambda_T$. In particular $\phi$
has mass one, and its marginals on at most $k$ bits are precisely the
laws constructed above. Each $|\lambda_S|\le1$, whence $|\phi(z)|\le1$
and $\sum_z|\phi(z)|\le2^m$. For large $N$ we have $k\ge4$, so each
square has $\phi$-average zero. This proves $\phi(L)=-M/8$.
\end{proof}

\subsection{The error allowed on the counts}

\begin{proof}[Proof of Theorem~\ref{th:threshold-lower}]
Take $L$ from Lemma~\ref{lem:threshold-base}. Applying
Lemma~\ref{lem:threshold-lift} to $L/(9M)$ with $\eta=1/72$ bounds
the nonnegative rank of the matrix
\[
                        \mathcal M_{r,w}=L(b(r,w))
\]
from below by $6^{-m}(\sqrt H/2)^k/72$, since positive scaling
preserves the rank. Choose an absolute $\kappa>0$ with $k\ge\kappa m$
for all sufficiently large $N$. The binary logarithm of this bound is
at least
\[
                 \kappa m\bigl(\tfrac12\log H-1\bigr)
                       -m\log 6-\log 72 .
\]
Thus for some absolute integer $H_0\ge4$ and all $H\ge H_0$,
the nonnegative rank is at least $H^{\kappa m/4}$.

\paragraph{Inequalities for unrestricted binary decisions.}
Expand each square of $L$, replacing $z_i^2$ by $z_i$.
For each of its six pairs $i<j$ include the counts
in~\eqref{eq:threshold-product} for all $(A-1)^2$ nonempty proper
prefix choices. These intervals are distinct. Indeed, the two
interior endpoints identify the pair of blocks and the prefixes.
A pair of original indices occurs in at most one triple, and a pair
using an auxiliary index occurs only in the square for its equation.
Include
also one count of scale one on each block. This gives
\[
                  D=m+6M(A-1)^2
\]
queries. We choose $H$ and $N$ below so that $D\le n$ and $mA\le n$.

Let $v$ be the vector of count coordinates. In each row $r$ replace
$z_i$ in the linear terms by the sum of the $x$-coordinates in the
specified prefix. In place of each product use $d\,v_I-d+z_i$,
where $v_I$ denotes the coordinate for this occurrence of the pair
at the specified prefixes and $z_i$ again denotes the prefix sum.
Add the following penalty to the resulting affine function,
\[
                 72M\sum_{i=1}^m
                  \left(1+\sum_{a\in B_i}x_a-2v_{B_i}\right),
\]
where $v_{B_i}$ denotes the scale-one count. Call the sum $L_r(x,v)$.
At the point $(x,c(x))$ of a canonical vector with positions $w$,
the penalty vanishes and~\eqref{eq:threshold-product} gives
$L_r(x,c(x))=\mathcal M_{r,w}$.

To bound $L_r$ from below, consider an arbitrary binary vector with
its true counts. If $B_i$ contains $a$ ones, its parenthesis in the
penalty equals $1+a-2\min\{1,a\}=|a-1|$. For each block with $a\ne1$
flip bits to leave exactly one $1$. Every flip saves $72M$ in the
penalty. It changes a prefix sum by at most one. Since
$d\,c(I,d;x)=\min\{d,\sum_{a\in I}x_a\}$, it changes the expression
for a product by at most two. The sum of the absolute coefficients
of each expanded square is at most $(1+1+1+2+1)^2=36$, by expanding
the product and applying the triangle inequality. Hence each flip
increases the part before the penalty by at most $72M$. Outside the
blocks we can set every bit to zero at no cost. The resulting canonical
vector has value at least $M/8$ by Lemma~\ref{lem:threshold-base}.
Since the repairs could only decrease the value, $L_r\ge M/8$
holds on all binary points with their true counts, and by affinity
on $P$.

\paragraph{A polyhedral bound on the error.}
Each row uses at most $R=m+6M$ of the $D$ count coordinates.
The penalty has coefficients of absolute value $144M$. Each product
has coefficient of absolute value at most four before substitution,
so its count has coefficient of absolute value at most $4d\le4m\le144M$.

We need a polyhedron containing the canonical points on which all
$L_r$ are nonnegative. The set $K+B_p$ contains these points, but
$B_p$ need not be polyhedral. We can replace it by a polytope since
we only use $R$ coordinates per row. Write $\|y\|_{[R]}$ for the
sum of the $R$ largest absolute entries of $y$ and put
\[
              B'=\{(0,y):\|y\|_{[R]}\le R\eps (D/R)^{1/p}\}.
\]
Indeed, $\|y\|_{[R]}\le R^{1-1/p}\|y\|_p$ by H\"older's inequality,
including the endpoints $p=1,\infty$. Thus $B_p\subseteq B'$.
Moreover,
\[
       \|y\|_{[R]}=\min_{a\ge0}\left(Ra+\sum_{j=1}^D(|y_j|-a)_+\right).
\]
Indeed, summing $|y_j|\le a+(|y_j|-a)_+$ over the $R$ largest entries gives the upper
bound for every $a$. Taking $a$ equal to the $R$th largest
absolute entry gives equality, also in case of ties. Introduce
$u_j\ge0$ with $u_j\ge y_j-a$ and $u_j\ge-y_j-a$ for each $j$.
The inequalities $a\ge0$ and $Ra+\sum_j u_j\le R\eps(D/R)^{1/p}$
complete a lift of $B'$ with $3D+2$ inequalities.

The two inclusions for $K$ now give
\[
            P\subseteq K+B'\subseteq P+B_p+B'\subseteq P+2B'.
\]
Only the counts can change when we add $2B'$. Therefore on $K+B'$,
\[
           L_r\ge M/8-288MR\eps(D/R)^{1/p}
                    \ge M/8-288MR\eps A^{2/p},
\]
where the second inequality uses $D/R\le A^2$.

\paragraph{Choosing the block length.}
We want $A$ large to increase the rank. The query bound restricts
$A^2$ to order $n/m$, and keeping the last error factor bounded
restricts $\log A$ to order $p$ when $p$ is finite. Put
\[
 b_*=\min\{p,\log(1+n/t)\},\qquad
 H=H_0+1+\lfloor b_*/2\rfloor,\qquad
 N=\lfloor c t\rfloor ,
\]
where $c>0$ is an absolute constant. For $C_0=2^{2H_0+3}$ we have
\[
  tA^2\le2^{2H_0+2}(t+n)\le C_0 n,\qquad
  A^{2/p}\le C_0.
\]
For the latter bound use $2H/p\le(2H_0+2)/p+1$ for finite $p$
and $A^{2/p}=1$ for $p=\infty$. Since $R=449N$ and $t\eps\le1$,
\[
          \max\{D,mA\}\le R A^2\le449c C_0 n,\qquad
          R\eps A^{2/p}\le449c C_0 .
\]
Choose $c$ with $288\cdot449c C_0\le 1/8$ and then take $t$ large
enough for Lemma~\ref{lem:threshold-base} and the rank estimate to
apply. The blocks and count list fit, and $L_r\ge0$ on $K+B'$ for
every $r$.

\paragraph{From a lift to a factorization.}
Suppose $K$ has a lift with $s$ inequalities. Taking its product
with the lift of $B'$ and adding the two projections gives a lift
of $K+B'$ with $s'=s+3D+2$ inequalities. Write $\sigma_j$ for their
affine slacks, taken nonnegative on the lift, and $\pi$ for the
projection. For every column $w$ choose a preimage $q_w$ of the
canonical point in this lift, which exists since $P\subseteq K+B'$.
By the affine form of Farkas' lemma, validity of $L_r\ge0$ on
$K+B'$ gives coefficients $\lambda_{rj}\ge0$ such that
\[
            L_r(\pi(q))=\lambda_{r0}+
                  \sum_{j=1}^{s'}\lambda_{rj}\sigma_j(q)
\]
on the affine subspace defined by the lift equations. Indeed, minimize
$L_r\circ\pi$ over this nonempty lift. By LP duality there are
nonnegative multipliers of the inequalities and unrestricted
multipliers of the equations attaining the finite minimum. The
constant $\lambda_{r0}$ is that minimum and the equation terms
vanish on the affine subspace. Substituting
$q=q_w$ gives $\mathcal M_{r,w}$ on the left. On the right each term
factors into a nonnegative function of $r$ times a nonnegative
function of $w$. Thus $\mathcal M$ has nonnegative rank at most
$s'+1$.

Finally the projection of $K$ onto $x$ is exactly $[0,1]^n$, by
the two inclusions and the zero $x$-component of $B_p$. Each cube
vertex is the unique maximizer of a linear functional on the cube.
Maximizing its pullback exposes a nonempty face of the original lift
of $K$, and different vertices give different faces. A polyhedron
given by $s$ inequalities and arbitrary equations has at most $2^s$
nonempty faces. To see this, choose a point $q$ in the relative
interior of a face. Each inequality tight at $q$ is tight on the
face, since any segment in the face ending at $q$ can be extended
slightly past $q$. Conversely, if a feasible $q'$ satisfies all those
equalities, we can extend the segment from $q'$ to $q$ slightly
past $q$ while retaining feasibility, since the remaining inequalities
are strict at $q$. The face thus contains $q'$. Hence the set of
tight inequalities determines the face. Thus $s\ge n\ge D$, and
$s'+1=O(s)$. We obtain $s=\Omega(H^{\kappa m/4})$.
Since $m=65\lfloor ct\rfloor=\Theta(t)$ and
$\log H=\Theta(\log(2+b_*))$, this is~\eqref{eq:sharp}.
\end{proof}

\clearpage
\section{Consistent counters and several counts}\label{sec:counts}

A layered graph can keep several prefix counts exactly if their ranges
are polynomially bounded. The difficulty is to recall where the counts
stood at the endpoints of every interval containing the current cut.
We first construct the lists of Theorem~\ref{th:counterlists} and
prove the lower bounds for reading the counters at a cut. We then
use successive list entries as vertices of a graph. Its flows give
the formulation for several counts. The same graph can be used in
an interval recursion or as input to the scalar formulation.

\subsection{Encoding a list entry}\label{sec:countcode}

\begin{proof}[Proof of Theorem~\ref{th:counterlists}]
Let $W=\sum_i\omega_i$. If $W=0$ a single all-zero entry suffices.
Otherwise replace each price by the integer
\[
           w_i=\max\{1,\lceil m\omega_i/W\rceil\}.
\]
Thus $\omega_i\le W w_i/m$ and $\sum_i w_i\le 2m$. Write $l_i=a_i+1$
and set $k=\ceil{24K/\rho}$ and $\lambda=1/k$.
We first treat the forward counters.

Fix a cut $j$. For $1\le q\le K$ let $v_t$ be the $q$-th most recent
event of level $t$ through $j$, using $v_t=0$ for an absent event.
For $q\le K_{h_i}$ its contribution to $A_i(j)$ is the test
$l_i\le v_{h_i}$. Summing these tests gives the exact capped count.
Writing all the positions down costs $O(K(h+1)\log(2n))$ bits. To
shorten this description we use the known starts of the queries.

At level $t$ use the cumulative mass
\[
 T_t(x)=\sum_{i:l_i\le x} w_i\,2^{-|t-h_i|}.
\]
In particular a start at its own level has its full weight. For the
fixed $q,j$ put
\[
 M_t=T_t(j)-T_t(v_t),\quad
 d_t=\floor{\log\max\{1,M_t\}},\quad
 a_t'=\lambda 2^{d_t}.
\]
For a present event round $T_t(v_t)$ up to a multiple $R_t$ of $a_t'$.
Test $T_t(l_i)\le R_t$ for an active query of level $t$ that has
already started, i.e., $l_i\le j$. Always return false for an absent
event and set $A_i(a_i)=0$. This test never misses a true incidence.
It may also include starts strictly after the event.

\paragraph{How many entries are needed?}
For fixed $q$ the positions $v_t$ are nonincreasing by nesting. The
mass of any start decreases by at most a factor two from $t$ to $t+1$.
Consequently $M_{t+1}\ge M_t/2$, so $d_t+t$ is nondecreasing. Its
range is contained in $[0,\floor{\log(2m)}+h]$. Encode the initial
value and successive differences in unary, with separators. This uses
$O(\log(2m)+h)$ bits. At each level store absence or the integer
\[
             \floor{T_t(j)/a_t'}-R_t/a_t'.
\]
It lies between $-1$ and $\lceil 2/\lambda\rceil$, since
$M_t<2^{d_t+1}$. These data recover each rounded threshold. Enumerate
the codes independently for all $q$ and sum the first $K_t$ tests
at level $t$. Every proposed count is between zero and its cap. We do
not have to decide whether all the codes arose from the same event
sets.

More precisely, per rank $q$ we write at most $\floor{\log(2m)}+h$
ones and $h+1$ separators. The offset has at most $2k+2$ possible
values. Including absence, it fits in $\floor{\log(2k+2)}+1$ bits.
Thus $K$ ranks in each of two directions need at most
\[
  2K\bigl(\floor{\log(2m)}+h+
         (h+1)(\floor{\log(2k+2)}+2)\bigr)
\]
bits. Pad shorter descriptions with zeros. We can assign the all-zero
vector to malformed strings and retain duplicate entries.

\paragraph{How often can a single event affect an update?}
Fix a level $t$ and one event $v$ at that level. Its lifetime starts at
$v$ and ends just before the $K_t$-th following event, or at $n$ if
that event does not exist. Write $u_v$ for its last cut. The event
moves through the different values of $q$ as later events occur.
Throughout its lifetime the same $T_t(v)$ is rounded up. As $j$
increases, the grid size stays fixed or increases by a power of two.
The rounded threshold therefore never decreases.

Temporarily consider all starts seen through $u_v$, even for intervals
that have already ended. Among starts of level $t$ after $v$, those
ever included incorrectly by this event have total weight at most
\begin{equation}\label{eq:extrainc}
                  \lambda\bigl(T_t(u_v)-T_t(v)\bigr).
\end{equation}
Indeed, if the mass difference is below one, there is no such start
of level $t$. Otherwise the last grid size is at most the right hand
side. Each incorrectly included start contributes its full weight
to the mass between $T_t(v)$ and the final rounded threshold. Using
the mass through a start includes all starts at a tie.

For a fixed query and cut, call a live event extra if the rounded test
includes it although it precedes the start. The proposed count is the
true capped count plus the number of extra events. If the set of extra
events at consecutive cuts is unchanged and empty, the update passes.
If it is unchanged and nonempty, the new true count is strictly below
the cap. Hence the true count increases by the event indicator without
clipping, and so does the proposed count. A failed forward test must
therefore change the set of extra events. For each query an event can
enter that set once and leave it once, by monotonicity of its threshold
during its lifetime. Restricting to the cuts of the query does not
increase this bound.

\paragraph{The total charge.}
At most $K_t$ lifetimes cover a given start at level $t$. Summing the
mass differences in~\eqref{eq:extrainc} over all levels gives
\[
 \sum_{t=0}^h\sum_{v\in\mathcal H_t}
          \bigl(T_t(u_v)-T_t(v)\bigr)
 \le K\sum_i w_i\sum_{t=0}^h 2^{-|t-h_i|}
 \le 3K\sum_i w_i .
\]
Thus forward failures cost at most $6\lambda K\sum_iw_i$ in integer
prices. Reflect the \emph{same} events by $v\mapsto n+1-v$ and give
query $i$ the reflected interval $(n-b_i,n-a_i]$. Its forward count at
cut $n-j$ is the backward count at cut $j$ in the original sequence.
Nesting persists, and the same proof bounds the backward failures.
Taking both codes at each cut gives
\[
            \sum_i\omega_i E_i\le (W/m)12\lambda K\sum_i w_i
                                 \le24\lambda K W\le\rho W .
\]
In units of $1/(k2^h)$ all masses and grid steps are integers with
$O(h+\log(2m)+\log(2K/\rho))$ bits after the initial price rounding.
The codes can be decoded and the vectors computed by scanning the
queries. This proves the claimed enumeration bound.
\end{proof}

\paragraph{Several events in one step.}
The same theorem applies when a position carries a nonnegative integer
multiplicity at each level, nonincreasing with the level. In
\eqref{eq:countertests} add the multiplicity instead of an indicator.
For the proof expand a position into as many unit slots as its maximum
possible multiplicity, at least one, and take the first slots at each
level. Assign the whole group to each query containing the position.
Keep only the lists at cuts between groups. If the tests in a group
pass, the corresponding capped update passes on the original step
because $\min(K,\min(K,x)+y)=\min(K,x+y)$ for $x,y\ge0$. Every failed
test on an original step thus accounts for at least one failed test in
its own group and direction. In particular we need no intermediate
layers in the resulting graph.

\subsection{A lower bound at a single cut}\label{sec:widthproof}

\begin{proof}[Proof of Theorem~\ref{th:counterwidth}]
Take $k$ levels and put $s=\min\{k,\floor{p}\}$ for finite $p$, with
$s=k$ for the maximum norm. In decreasing order $t=k-1,\ldots,0$,
place one block of $2^s$ slots of length $2^t$. Choose a slot
$x_t\in\{0,\ldots,2^s-1\}$ in each block. Make all its positions
events of level zero and leave all other slots empty. Events of level
$t$ are every $2^t$-th event in this sequence. Include a query of
level $t$ beginning at the first position of each slot of block $t$
and ending at a common cut after the blocks. Append one unused position
if an interior cut of the word is desired. There are $m=k2^s$ queries,
and $\log N=\Theta(k)$ in this explicit representation.

All earlier blocks contribute a multiple of $2^t$ events of level
zero. Later blocks together contribute $2^t-1$. There is just one
level-$t$ event in block $t$, at the end of the chosen slot, and none
later. Thus the capped forward count for the query beginning at slot
$a$ is $\ind_{\{x_t\ge a\}}$. Knowing the first few bits of $x_t$
in most significant bit order, we can read the next bit by testing
the midpoint of the remaining range.

Fix the slot choices. At any one bit depth the $k$ tests determined
by the true prefixes have average error probability at most
\[
             \left(\frac1k\sum_{i=1}^m u_i^p\right)^{1/p}
                    \le 2^{s/p}/8\le1/4
\]
for finite $p$, by the power mean inequality on the $k$ tests.
For the maximum norm their average is at most $1/8$. By linearity
of expectation, some state therefore makes at most $ks/4$ mistakes
on the $ks$ tests along the true prefixes. From the state and the set
of mistakes we recover all bits in order. At each step we correct the
answer if necessary before using it to select the next test.

Writing $a=ks$, the number of possible mistake sets is at most
\[
              \sum_{j\le a/4}\binom aj\le 3^{a/4}(1+1/3)^a .
\]
Indeed, multiply the $j$-th summand by $3^{a/4-j}\ge1$ and complete
the binomial sum. Since $3^{1/4}(4/3)<2$ and there are $2^a$ possible
slot choices, at least $2^{\Omega(a)}$ states are required.
\end{proof}

For a constant cap and $O(\log N)$ levels, the dependence on $p$
in this width bound has the right order. In Theorem~\ref{th:counterlists}
use equal prices and $\rho=8^{-\lceil p\rceil}$ for finite $p$.
For the witnessing entries the fraction of queries with an incorrect
count is at most $\rho$. The deterministic error indicators therefore
have $L_p$ mean at most $1/8$. Alternatively, listing the exact event
positions as above costs $O(\log^2 N)$ bits. These two choices give
$O(\log N\min\{p,\log N\})$ bits, including the maximum norm.

\begin{proof}[Proof of Corollary~\ref{cor:relative}]
Choose an integer $B>c^2$. In the preceding construction change the
length of each slot of block $t$ to $B^t$. Again fill one slot of
each block. Use just the original stream of events and ask for the
ordinary, uncapped count from the beginning of each slot to the common
cut. The later blocks contribute
\[
           b_t=\sum_{u=0}^{t-1}B^u=\frac{B^t-1}{B-1}.
\]
Thus the count for slot $a$ of block $t$ is $b_t$ if $x_t<a$ and
$b_t+B^t=Bb_t+1$ otherwise. Since
\[
                    c b_t < \frac{B b_t+1}{c},
\]
an estimate within a factor $c$ tells us whether $x_t\ge a$.
This includes $t=0$, when the two counts are zero and one.

For a simultaneous guarantee take $s=k$. A single state then
determines all $k$ slots, one in each block. Hence at least $2^{k^2}$
states are necessary. For the distributional statement answer the
comparison by testing whether the estimate exceeds $c b_t$. Its
error probability is at most the probability of failing the relative
guarantee. Taking $s$ as in Theorem~\ref{th:counterwidth}, the same
recovery and counting argument gives $2^{\Omega(ks)}$ states.
The number of positions is $2^s(B^k-1)/(B-1)$ and the number of
queries is $k2^s$. For fixed $c$ we can fix $B$, so $\log N=\Theta(k)$
in both cases.
\end{proof}

\subsection{The graph for several counts}\label{sec:countsgraph}

\begin{proof}[Proof of Theorem~\ref{th:counts}]
Let $L$ be the smallest power of two at least $8Q$. Treat each
coordinate separately for the moment, omitting its subscript.
Clamp the scale $s_i$ to $[1,N_+]$ to get $s_i'$. Since the counts
are integers, replacing $s_i<1$ by one does not change a truncated
count. For $s_i>N_+$ multiply the answer at $N_+$ by $N_+/s_i$.
No count exceeds $N_+$, so this gives the desired value and cannot
increase errors.

For $t=0,\ldots,\lceil\log N_+\rceil$ put
\[
             H_t=2^t,\qquad
             \Delta_t=\max\{1,H_t/L\},\qquad
             K_t=H_t/\Delta_t\le L.
\]
Use level $h_i=\lceil\log s_i'\rceil$ for this coordinate of query $i$.
The events of level $t$ are every $\Delta_t$-th unit of contribution,
counting from the beginning of the path. On the arc entering layer
$j$ their number is
\[
           \floor{R(j)/\Delta_t}-\floor{R(j-1)/\Delta_t}.
\]
These multiplicities are nested, since each stride divides the next.
Only the prefix sum and the current arc are needed to determine them.

Multiply the counters in~\eqref{eq:countertests} by $\Delta_{h_i}$,
divide by $s_i'$ and truncate at one, with the rescaling above if needed.
With no failures the uncapped count on each side is a difference of two
floors. After multiplication by $\Delta_{h_i}$ its error is strictly less
than $\Delta_{h_i}$ and is zero for unit stride. Capping has no further
effect after truncation since $K_{h_i}\Delta_{h_i}\ge s_i'$. Thus the
normalized error is at most $2/L$ on both sides at \emph{all} cuts.

\paragraph{Finite exponents.}
Write $P=\lceil p\rceil$ and $\rho=(\eps/4)^P/d$. Use
Corollary~\ref{cor:stable} with prices $\mu_i$ and all $d$ streams
for each query. A state at cut $j$ stores the original vertex,
the $d$ exact prefix sums and one list entry per coordinate. Start
the prefix sums at zero and require their exact updates. Transitions
choose an original arc between the specified vertices. They evaluate
the score at their right cut using that arc and the proposed counters.
The first transition also evaluates the scores at cut zero with the
fixed symbol. Test each link and endpoint once, assigning any test
at zero to the first transition. Keep all transitions regardless of
the test outcomes. Hence every path of this graph identifies a feasible
original path, and the graph can emit both the original arc indicators
and all the estimated scores as sums of local outputs.

Let $E_i$ now sum the failures for query $i$ over the $d$ coordinates.
For each fixed original path there is a path above it satisfying
\begin{equation}\label{eq:counterbudget}
                     \sum_i\mu_i E_i\le(\eps/4)^P .
\end{equation}
For an arbitrary path above it let $D_i$ be the maximum absolute
score error within query $i$. If $E_i=0$, Lipschitz continuity gives
$D_i\le 2/L$. In all cases $D_i\le1$ because both evaluations use
the same arc and the arguments lie in the unit cube. In particular
\begin{equation}\label{eq:counterpower}
                       D_i^P\le (2/L)^P+E_i .
\end{equation}

Take a unit flow on this graph from the allowed initial states to
the allowed final states, with the single additional inequality that
the mean left side of~\eqref{eq:counterbudget} is at most $(\eps/4)^P$.
It is linear since the failures are local. Given any distribution on
original paths, choose the witnessing path above each of them and
take the mean flow. Conversely decompose any such flow into paths by
following positive flow from an initial state to a final state and
subtracting the smallest flow encountered, repeating until the flow
is exhausted. Project each path to its original arcs. In both cases
the arc marginals agree. For the difference $z$ of the two expected
score vectors, $\delta_i(z)\le\E D_i$. By convexity and~\eqref{eq:counterpower},
\[
          \sum_i\mu_i\delta_i(z)^P
              \le \sum_i\mu_i\E D_i^P
              \le (2/L)^P+(\eps/4)^P\le\eps^P .
\]
The weighted $L_p$ norm is at most the $L_P$ norm because the weights
sum to one. This proves both inclusions. In particular the distribution
just constructed works simultaneously for every choice of cuts.

\paragraph{Uniform error and size.}
Alternatively store the actual positions of the last $K_t$ events
through the cut and of the first $K_t$ events after the cut at each
level, with repetitions for multiplicities and a symbol for absence.
Enumerate all such lists, compute the counters by testing the endpoints
and discard transitions failing any test. Every original path has
a witness, and all surviving counter values are exact by induction
from the two ends of each interval. The error on every score is then
at most $2/L$. This construction also works for $p=\infty$.

The two choices require respectively
\[
 O\bigl(dQ\log N_+\,(P\log(2Q)+\log(2d))\bigr)
 \quad\text{and}\quad O\bigl(dQ\log^2 N_+\bigr)
\]
bits per state, including the prefix sums. Use the second whenever
its bound is smaller, and always for $p=\infty$. This comparison can
be made with ceilings of binary logarithms before computing $\rho$,
so there is no need to form a very high power for large $p$.
Enumeration of state pairs, original arcs and all local tests gives
\eqref{eq:countsize}. The multiplicity expansion used to prove the
list bound has at most $N_+$ slots. The updates, evaluation of the
scores and flow coefficients use polynomial time per entry under the
stated arithmetic assumptions, allowing polynomial factors in the
description length of a state.

\paragraph{One objective.}
Put $W=\sum_a|w_a|$. If $W=0$ optimize the exact arc costs.
Otherwise omit zero-weight queries, take $P=1$ and
$\mu_i=\sum_{a\text{ in }i}|w_a|/W$. On the graph allowing failures
maximize the locally evaluated objective less $W\sum_i\mu_i E_i$,
without the constraint on the mean. Every path has penalized value
at most its true value plus $2W/L$ by~\eqref{eq:counterpower}.
For any original path, its witness has penalized value at least its
true value minus $(2W/L+2W\eps/4)$ by~\eqref{eq:counterbudget}.
The losses sum to at most $\eps W$. A longest path in the layered
graph and its projection therefore give the required guarantee.
\end{proof}

\clearpage
\section{Two-sided counts at adaptive cuts}\label{sec:adaptive}

Cut first at $x$ and then at $y>x$ in its right child
(Figure~\ref{fig:adaptive}). The interval between them receives right
endpoints from the step at $x$ and left endpoints from the step at $y$.
A token spanning both pivots belongs to the first group only. If we store
the two kinds of endpoints in the same tree, they can share the error
allowance at each position. We use this observation also when the next
pivot is chosen in either child.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.56cm,font=\small]
\fill[ink!6] (3.5,-.35) rectangle (10.5,4.7);
\foreach \x/\lab in {3/x,11/y}{
  \draw[muted,dashed] (\x,0)--(\x,4.7);
  \node[below] at (\x,-.06) {$\lab$};}
\draw[ink,thick] (0,0)--(14,0);
\foreach \x in {0,...,14} \fill[ink] (\x,0) circle (1.45pt);
\node[below] at (7,-.06) {$J=[x+1,y-1]$};
\foreach \l/\r/\t in {1/6/4,2/13/3} {
  \draw[accent,very thick] (\l,\t)--(\r,\t);
  \fill[accent] (\r,\t) circle (2.5pt);}
\foreach \l/\r/\t in {5/13/2,8/12/1} {
  \draw[gold,very thick] (\l,\t)--(\r,\t);
  \fill[gold] (\l,\t) circle (2.5pt);}
\node[accent,anchor=west] at (6.6,4) {right endpoints};
\node[gold,anchor=east] at (7.5,1) {left endpoints};
\end{tikzpicture}
\caption{Cut first at $x$ and then at $y$ in the right child. In the gap $J$
the upper two intervals contribute to $P_J$ and the lower two to $S_J$.
The dots mark the endpoints needed for these counts.}
\label{fig:adaptive}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:adaptive}]
Use a complete binary tree of height $h$ on the positions, padded on the
right. Its cells are fixed throughout the recursion. Each occupied node
stores two counts, one for right endpoints of prefixes and one for left
endpoints of suffixes. At an internal node the two counts \emph{together}
have capacity $C$. A leaf has unlimited capacity. The state also holds
two constants for prefixes and suffixes known to cover the entire current
interval. Initially the tree is empty and the constants vanish.

\paragraph{The four reports.}
An endpoint stored at a node with cell $[u,v]$ lies somewhere in this
cell. Its contribution to each bound at $z$ is given by the following
table.
\[
\begin{array}{lcccc}
 \toprule
 & \underline P_J(z) & \overline P_J(z) & \underline S_J(z) &
    \overline S_J(z)\\
 \midrule
 \text{Right endpoint} & \ind_{\{u\ge z\}} & \ind_{\{v\ge z\}} & 0 & 0\\
 \text{Left endpoint} & 0 & 0 & \ind_{\{v\le z\}} & \ind_{\{u\le z\}}\\
 \bottomrule
\end{array}
\]
Add each constant to both bounds of its kind. These tests give the
claimed monotonicities. A cell can contribute to the difference between
the two bounds of either kind only if it is internal and contains $z$.
There are at most $h$ such cells, each with at most $C$ endpoints.
This proves~\eqref{eq:adaptivewidth} for any state respecting the capacities.

\paragraph{Restricting a state.}
At a cut we initialize each child with a copy of the old constants and
all occupied cells meeting the child, with their counts unchanged.
In a cell strictly to the left of the child, left endpoints contribute
everywhere in it and right endpoints nowhere. Add the left endpoint
count to the suffix constant. In a cell strictly to the right add the
right endpoint count to the prefix constant. Discard these disjoint cells.
This preserves all four reported functions on the child exactly.

\paragraph{Introducing an interval.}
For a token $I=[\ell,r]$ introduced at $j$ in $J=[a,b]$, insert $\ell$
as a suffix endpoint in the left child if $\ell<j$, and $r$ as a prefix
endpoint in the right child if $r>j$. At $j$ itself count the token exactly,
even if $\ell=j=r$. Following the eager $q$-digest rule of Gupta, Singhal
and Wu~\cite[Section~4]{GSW}, insert an endpoint at the first node with
space on the path from the root to its position. Previously stored
endpoints stay in place.

\paragraph{Consistency.}
If the left endpoint was stored in cell $[u,v]$, use $\max\{a,u\}$ as
the outer left endpoint and $\min\{j,v\}$ as the inner one. For a right
endpoint stored in $[u',v']$ use $\min\{b,v'\}$ as the outer right
endpoint and $\max\{j,u'\}$ as the inner one. An endpoint equal to $j$
stays at $j$ in both intervals. Thus
\[
           j\in I^{\rm in}\subseteq I\subseteq I^{\rm out}\subseteq J .
\]
On the left child, $a\le z<j$ implies that the outer interval covers $z$
exactly when $u\le z$, and the inner interval exactly when $v\le z$,
provided $\ell<j$. If $\ell=j$ neither covers the child. On the right
child the corresponding tests for $r>j$ are $v'\ge z$ and $u'\ge z$.
These are precisely the tests in the table. They remain valid under
every subsequent restriction. This proves the claimed realization by
induction, with no need to retain the pairing of the endpoints in the state.

\paragraph{Space and updates.}
Suppose all upper pivot loads are at most $T$. In the state for $[a,b]$
the number of stored endpoints including the constants is exactly
$\overline P_J(a)+\overline S_J(b)$, since each retained cell meets $J$.
Both summands are at most $T$ by induction. In the right child the first
is at most $\overline P_J(j)+q$ and the second is unchanged. In the left
child the first is unchanged and the second is at most $\overline S_J(j)+q$.
This also holds partway through the batch. If only the true loads are
bounded, the upper load at each pivot is at most $T+Ch$
by~\eqref{eq:adaptivewidth}.

Every proper ancestor of an occupied node is full. This follows from
the insertion rule and the fact that restricting to a child removes
whole subtrees. Thus there are at most $2T/C$ full internal nodes and
at most $1+4T/C$ occupied nodes. Give one bit for emptiness and two
child bits per occupied node in preorder. This determines all occupied
cells. Write both counts at each node and the two constants by their
remainders modulo $C$ in $\ceil{\log C}$ bits each and their quotients
in a self-delimiting binary code. For a quotient $d$, write the length
of the binary expansion of $d+1$ in unary with a terminator, followed by
that expansion. This takes $O(1+\log(1+d))$ bits. The quotients sum
to at most $2T/C$, so their codes use $O(1+T/C)$ bits altogether.
The two boundaries and the running batch total fit
within~\eqref{eq:adaptivebits} as well, since
$\log(2+T)=O(\log(2C)+T/C)$.

We can read the reports and restrict a state by scanning this description.
For a multiplicity given in binary we fill the available space at each node
on the search path before proceeding to the next node. At the leaf we add
the entire remainder. This takes at most $h+1$ visits in each child,
independently of the multiplicity. If a cap is imposed, check the updated
upper pivot load before writing the new states. Thus a rejected insertion
also takes time polynomial in the stated lengths.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:adaptscales}]
Follow the branch containing the position to be tested. At any one scale
$s$ the two upper reports together add at most $Ch$ extra tokens there,
regardless of the number of cuts at that scale. The transition
in~\eqref{eq:adaptivescale} includes this error once. It carries each
earlier profile error forward once as well, and each ceiling at the new
scale adds less than $\delta$ times that scale. The final batch at the
position itself is counted exactly. All errors are nonnegative. Writing
$\mathcal S$ for the distinct scales on the branch through the final
scale $t$, the total error is at most
\[
        \sum_{s\in\mathcal S}\left(\frac{Ch}{L}+2\delta\right)s
             \le 2t\left(\frac{Ch}{L}+2\delta\right).
\]
The inequality follows because the successive scales at least double.

A nondecreasing function on the grid of step $\delta t$ with values in
$[0,Bt]$ is determined by the first position where each positive grid
level is reached or exceeded, with a special symbol for absence. Read
the nonincreasing function in reverse. The two lists have at most
$2\floor{B/\delta}$ entries in total, each taking $O(\log(2n))$ bits.
\end{proof}

\subsection{Testing capacities in the recursion}\label{sec:capacityproof}

\begin{proof}[Proof of Corollary~\ref{cor:capacity}]
At a state for $J$ keep the record of Theorem~\ref{th:adaptive}.
Start with the empty record. For a rule with pivot $j$, initialize the
two child records by restriction. Keep the integer
\[
                    b=\overline P_J(j)+\overline S_J(j).
\]
Reject the rule if $b>u_j$. For an insertion of multiplicity $k$ first
test $b+k\le u_j$. If the test passes, add $k$ to $b$ and perform the
two updates of Theorem~\ref{th:adaptive}. At the end call the children
with the records just computed. Even a token supported on $\{j\}$ enters
the test, although it has no effect on either child.

No descendant can change the load at $j$. Every completed derivation of
the expanded recursion therefore respects the capacities. Conversely,
consider a derivation with all loads at most $u-Ch\ind$. Follow its rules
and insertions in the indicated order. Immediately after any prefix of
a batch, $b$ is at most the true final load at the pivot plus $Ch$,
by~\eqref{eq:adaptivewidth} and nonnegativity. All tests pass.

To count the rules, expand a listed batch into a path. Make a separate
state for each vertex of each batch graph together with its current
records and count $b$. An internal arc gives one transition to the next
such state, and a terminal gives a transition to the two children,
omitting empty intervals. Emit the original outputs once at their
respective choices. The number of records present at one time is
constant. The upper tests ensure the bound~\eqref{eq:adaptivebits},
including during the batch, and $b$ takes $O(\log(2+T))$ bits, within
that bound. Generate reachable copies, starting at the allowed roots.
At a failed update the cap test is performed before allocating storage
for the new counts. This gives the stated bound on the number of
states and transitions, also for binary multiplicities.

The expanded recursion is acyclic. Within a batch we follow an acyclic
graph and at its end every child interval is strictly shorter. The flow
equations for an acyclic recursion, proved in Section~\ref{sec:wordproof},
give exactly the convex hull of its additive outputs. Equivalently, apply
Theorem~\ref{lem:commonword} with no letters and a graph accepting the
empty word. This proves~\eqref{eq:rec-capacity}. The update bound of
Theorem~\ref{th:adaptive} and the explicit flow equations give the
construction time.
\end{proof}

\subsection{A sweep with recursive calls in the gaps}\label{sec:sweepexample}

Here is a direct use of Theorem~\ref{th:adaptive} and
Corollary~\ref{cor:adaptscales}. A sweep proceeds from left to right
up to a position $c$. After a pivot $x$ it chooses the next pivot
$y\in[x+1,c]$. At $y$ it learns the multiplicities of intervals with
\[
                        x<\ell\le y\le r\le c .
\]
It must solve the gap $[x+1,y-1]$ recursively and continue the sweep
on $[y+1,c]$. The choice of $y$ may use the state left by $x$.

Split the current state at $y$. For each new interval feed its
multiplicity to the update rule once. The gap receives the old prefix
contributions and the new suffix contributions, as in
Figure~\ref{fig:adaptive}. An interval introduced at $x$ that reaches
$y$ already contributes throughout the gap. It is absent from the batch
at $y$. The continuation receives the new prefix contributions. Any
inherited contributions from the right are restricted in both children.
Processing the gap leaves the continuation state unchanged.

For example, let the unit of a token be $s/L$ and test the upper count
of this scale at every pivot against $T=2CL$, including the current
batch. Each of the two inherited profiles is then at most $T$ everywhere.
Before choosing the next batch the inherited load at this scale is at
most $2Ts/L=4Cs$, using
$O(\log(2n)+L\log(2C))$ bits per state for $L\ge1$.
If $Ch/L\le1/128$ and $\delta=1/64$, the error through scale $t$ is
at most $2t(1/128+2/64)=5t/64$. These bounds apply to the supplied
multiplicities. An application that obtains them by rounding other
quantities must account separately for that rounding.

\clearpage
\section{Combining the constructions}\label{sec:composition}

The constructions in this section use the graph itself to keep the two
choices consistent. We first give the product with an acyclic recursion.
We then use expanded arcs as letters in the scalar formulation. Finally
we return to the facilities and requests of~\eqref{eq:opening}.

\subsection{A common word}\label{sec:wordproof}

\begin{proof}[Proof of Theorem~\ref{lem:commonword}]
Give each state an entry vertex and an exit vertex. For a rule with
$q$ parts choose vertices $v_0,\ldots,v_q$ in order. Part $i$ goes
from $v_{i-1}$ to $v_i$. For a letter choose a matching arc. For a
child use the copy of its state with these two vertices. The parent
has endpoints $v_0,v_q$, so an empty rule requires equal endpoints.
Allow at the root only initial and final vertices of the graph.

For each rule we have at most $V$ choices for $v_0$. Given $v_{i-1}$
we have at most $\Delta$ choices for an arc and at most $V$ for a
child's exit. Discard choices violating a prescribed layer. This
proves both bounds, with the layer width in place of $V$ when all
layers are prescribed. The original state order still proves acyclicity.

By induction the children give paths on their words. Concatenating
these paths and the arcs of the letters gives a path for the parent.
Conversely a derivation partitions its word at each rule. Cutting a
given path at these boundaries determines all vertex pairs and all
chosen arcs, even when a part is empty. This gives a bijection. Assign
to a new rule its original output and the outputs of the arcs chosen
for its letters. Each arc of the path is counted once.

For completeness, a state may occur several times in one derivation.
Let $\alpha_s$ be the mass starting at state $s$, zero outside the
allowed roots, and let $x_\tau$ be the expected number of uses of
rule $\tau$. Write $m_s(\tau)$ for the number of occurrences of $s$
among its parts. Require $\alpha,x\ge0$, $\sum_s\alpha_s=1$ and
\[
       \sum_{\tau\text{ at }s}x_\tau
          =\alpha_s+\sum_\tau m_s(\tau)x_\tau
          \qquad\text{for each state }s.
\]
Every derivation satisfies these equations with its root indicator
and rule counts. Conversely choose a root according to $\alpha$.
At each occurrence of $s$ choose a rule in proportion to its $x_\tau$.
In reverse state order, the expected number of visits to $s$ is the
right hand side by induction on the parents. A state whose left hand
side is zero is therefore never visited. Otherwise the expected number
of uses of each rule at $s$ is exactly $x_\tau$. The recursion is
finite, so the resulting distribution realizes all prescribed counts.
Taking the sum of the local outputs against $x$ proves the claim.
\end{proof}

\subsection{Scalar and vector scores under one distribution}\label{sec:countscompose}

\begin{proof}[Proof of Corollary~\ref{cor:compose}]
Use the graph of Section~\ref{sec:countsgraph} for the vector scores.
On that graph apply Theorem~\ref{t:tree} to the scalar scores, taking
the \emph{expanded arcs} as letters. Give each such arc the scalar
contribution of its original arc. The number of layers remains $n+1$.
From the exact expanded arc marginals we can read the original
marginals, the estimated vector scores and the mean failure charge.
Impose the mean bound of Section~\ref{sec:countsgraph} in the finite
exponent construction. This is a linear constraint on preserved
marginals. For the construction that forbids failures no additional
constraint is needed.

To see the first inclusion, lift any original path distribution by
choosing its vector witnesses. Its scalar scores are unchanged.
Take a counterpart in the scalar formulation. This preserves the
expanded arc marginals, in particular the vector estimates and
the charge. For the other inclusion, choose the distribution on
expanded paths supplied by the scalar theorem for the given LP point.
It has exactly those expanded arc marginals. Thus its vector estimates
satisfy the same mean bound and the proof of Theorem~\ref{th:counts}
applies to that very distribution. Projecting it to the original graph
proves the second inclusion with both errors. The size follows by
substitution in Theorem~\ref{t:tree}.

For a prescribed objective use the vector graph with the local penalty
from Section~\ref{sec:countsgraph}. Include its estimated vector objective and
penalty in the signed arc costs of Theorem~\ref{th:dp}. That solver
loses at most $\eps_s\sum_a|w^s_a|$ on the expanded graph. The two
comparisons with original paths lose at most $\eps_v\sum_a|w^v_a|$
together, since the scalar scores have the same true values on all
paths above a fixed original path. This proves the objective and time
bounds.
\end{proof}

\subsection{Selecting positions and serving intervals}\label{sec:mixedproof}

\begin{proof}[Proof of Theorem~\ref{th:mixed}]
We decide whether to serve a request at the first open position of
its interval encountered by the recursion. This position can be far from
either end. We need an estimate of the reward there, before the two
children have chosen the rest of the open positions.

\paragraph{Reports on a path.}
Use the graph of Section~\ref{sec:countsgraph} with one contribution,
the bit on the original arc. Use the smallest power of two $L\ge16Q$.
At an arc entering position $j\in I_i$, let $\hat u^L_{ij},\hat u^R_{ij}$
be its two estimates of the normalized, truncated counts. The arc reports
\[
              r_i(j)=f_i\bigl(\pi(\hat u^L_{ij}+\hat u^R_{ij})\bigr).
\]
For the exact counts the same expression equals
$g_i(x)=f_i(\pi((Ax)_i/s_i))$, since the two contributions are nonnegative.
Write $D_i=\max_{j\in I_i}|r_i(j)-g_i(x)|$ on this path. If all tests
of $i$ pass, both arguments are accurate to $2/L$ at every cut, so
$D_i\le4/L\le\eps/4$. Always $D_i\le1$.

For finite $p$, put $q=\lceil p\rceil$. In the graph allowing failed
updates, each original path has a lift satisfying
$\sum_i\mu_i E_i\le(\eps/4)^q$ by~\eqref{eq:counterbudget}. On
\emph{every} lifted path,
\begin{equation}\label{eq:mixedreports}
                   D_i^q\le(\eps/4)^q+E_i .
\end{equation}
Alternatively, in the graph forbidding failures, each path has a lift
and $D_i\le\eps/4$ on all lifts. Use this latter graph for $p=\infty$,
and the smaller size bound of Section~\ref{sec:countsgraph} otherwise.

\paragraph{The interval recursion.}
Start with $J=[n]$. In a nonempty interval $J$, either declare it entirely
closed or choose a pivot $j\in J$ to open. In the latter case consider
the requests
\[
                   I_i\subseteq J,\qquad j\in I_i .
\]
For each such request decide whether to serve it, introducing
one copy of $I_i$ exactly when accepted. Continue on the strict left and
right subintervals. A declaration that $J$ is closed is implemented by
successively cutting at its first remaining position with bit zero and
no new intervals. This ensures a capacity test even at a closed position.

A request contained in $J$ either contains its open pivot or lies in one
child. In the first case it cannot recur, and in the second it is passed
intact. Thus exactly the requests hit by $x$ are offered and each is offered
once. Conversely, for any word $x$ choose an open position of each current
interval whenever one exists and declare it closed otherwise. This realizes
every $y\le Ax$ by accepting according to $y$ at the unique offer.

Apply the upper tests of Corollary~\ref{cor:capacity} to the introduced
copies, including the current batch in the pivot test. The derivations left
by the tests obey $A^\top y\le u$, and all the above choices with
$A^\top y\le u-Ch\ind$ pass. The tests depend only on the recursion and
its choices of requests, so they leave the choice of a lift of $x$ free.

\paragraph{One common derivation.}
Use the arcs of the graph of reports as distinct letters. At the pivot
choose a letter with the prescribed bit. For each acceptance at $j$, emit
$y_i=1$ and $\hat v_i=r_i(j)$, using that letter. All unmentioned
coordinates contribute zero. Emit the pivot letter between the words
of the left and right children. Theorem~\ref{lem:commonword} requires
that the letters form a path in the graph of reports. Its arc outputs
give $e,x$ and, when needed, the charge $\sum_i\mu_i E_i$.

A sequence of binary choices suffices to process all the requests at a
pivot. After choosing its letter, initialize the two child records.
For each $(J,j)$ precompute the list of requests with $j\in I_i\subseteq J$
in index order. Scan only this list at the open pivot $j$. Retain the letter,
the scan index, the two current records and the pivot count. A rejection
advances the index. An acceptance also updates both records and the
count, and emits the two indicated coordinates. Each such rule has
only one child, the next state of the scan, and emits no letter. At its
end the rule has at most three parts, the two children and the reserved
letter in their prescribed order. In particular the report used to
score every acceptance comes from the arc actually used at the pivot.

\paragraph{Passing to the formulation.}
Take the formulation for this joint recursion from
Theorem~\ref{lem:commonword}. In the version allowing failures impose
the one additional inequality
$\sum_i\mu_i\E E_i\le(\eps/4)^q$ on the additive outputs.
Project to the means of $(e,x,y,\hat v)$.

Given a distribution at capacities $u-Ch\ind$, take for every realization
the recursion described above and a lift witnessing the charge bound.
This gives a point of the formulation. Conversely, every point of the
formulation comes from a distribution on joint derivations. Forgetting the
counter entries gives a distribution at capacities $u$. In both directions
the same realization supplies the path and the acceptance decisions.
Thus $|\hat v_i-v_i|\le D_i$ even when the offer position varies. For
the graph allowing failures, Jensen's inequality and~\eqref{eq:mixedreports}
give
\[
  \sum_i\mu_i\bigl|\E\hat v_i-\E v_i\bigr|^q
   \le \sum_i\mu_i\E D_i^q
   \le 2(\eps/4)^q\le\eps^q .
\]
The weighted $L_p$ norm is at most the weighted $L_q$ norm. For the other
graph the error is at most $\eps/4$ in every coordinate. This proves
both inclusions.

\paragraph{Size.}
There are polynomially many intervals, pivots, scan indices and possible
counts, since at most $m$ requests can be accepted. A constant number
of records from Corollary~\ref{cor:capacity} costs a factor
$2^{O((1+T/C)\log(2C))}$ times a polynomial in $n$. The reserved letter
and Theorem~\ref{lem:commonword} contribute only a polynomial in the
size of the graph of reports. In Section~\ref{sec:countsgraph} we have
$d=1$ and $N_+=O(N+nm)$, allowing all cuts of every request, since
each bit contributes at most one. Replacing $N$ by this polynomial in
$N$ changes only the absolute constant in the stated exponent. The same enumeration
and the rational evaluations of the reports give the construction bound.

\paragraph{One objective.}
Use the graph allowing failures with $q=1$. On a joint derivation
replace the inequality on the mean charge by the additive output
$H=\sum_i\mu_i(\hat v_i-E_i)$. By~\eqref{eq:mixedreports},
\[
      F-\eps/4-2\sum_i\mu_i E_i\ \le\ H\ \le\ F+\eps/4 .
\]
Each solution at the smaller capacities has a derivation with
$\sum_i\mu_iE_i\le\eps/4$, giving $H\ge F-3\eps/4$.
Every derivation uses $n$ pivots and scans at most $m$ requests in
total. We use constantly many rules per pivot and per request scanned.
The first graph with $q=1$ gives the claimed time.
\end{proof}

\clearpage
\appendix

\section{Checking contributions with arbitrary numerical range}\label{sec:numbers}

\begin{proof}[Proof of Lemma~\ref{lem:gaps}]
The height of the rank tree depends on the ratio between the largest and smallest
scales. We first shorten the gaps between consecutive scales. Once we have bounded the
height, we still have to avoid storing absolute ranks. For this we use two truncated
distances at each node.

\paragraph{Shortening gaps between scales.}
Divide all contributions and scales by the smallest scale. Write $1=d_1<\cdots<d_\ell$
for the distinct resulting scales and truncate every contribution at $d_\ell$. This
preserves every clipped answer since a truncated contribution already suffices to
saturate it. Put $R=8n/\eps$. Define $d'_1=1$ and
\[
 d'_i=d'_{i-1}\min\{R,d_i/d_{i-1}\}\qquad (2\le i\le\ell).
\]
Keep a contribution $x\le1$ unchanged. For $d_{i-1}<x\le d_i$ put
\[
                     x'=\max\{d'_{i-1},x d'_i/d_i\}.
\]
Fix a scale index $j$. For $j<i$, both the old and new clipped ratios equal one. For
$j\ge i$ we have $x'\le d'_i$. If we shortened a gap between $i$ and $j$, the ratios
$d_i/d_j$ and $d'_i/d'_j$ are both at most $1/R$, hence so are $x/d_j$ and $x'/d'_j$.
Otherwise $d'_j/d'_i=d_j/d_i$. The two contribution ratios then agree unless the
maximum in the definition of $x'$ strictly raises its second argument. In that case
$d'_i/d'_{i-1}=R$, since any smaller ratio would imply $x d'_i/d_i>d'_{i-1}$. Thus
$x/d_j\le x'/d'_j\le 1/R$ also in this case. For $x\le1$ apply the same comparison with
$i=1$ and $x'=x$.

For nonnegative $u_a$ we have $\min(1,\sum_a u_a)=\min(1,\sum_a\min(1,u_a))$. Since
clipping is $1$-Lipschitz, the change in any clipped normalized interval sum is at most
$n/R=\eps/8$.

\paragraph{Rounding to integers.}
Write $x_j$ for the resulting contribution at position $j$, $s_i$ for the current query
scale and $S=d'_\ell\le R^{m-1}$. Put
\[
  \eta=\frac{\eps}{8n},\qquad
  X_j=\left\lfloor\frac{x_j}{\eta}\right\rfloor,\qquad
  H=\left\lceil\log\left(n\left\lceil S/\eta\right\rceil\right)\right\rceil .
\]
Use the integer contributions $X_j$ and scales $s_i/\eta$. Rounding changes each
normalized sum by at most $n\eta/s_i\le\eps/8$ before clipping. All new scales are
between $1$ and $2^H$, and $\sum_j X_j\le n\lceil S/\eta\rceil\le 2^H$. Consequently
the exact ranks for every integer shift $0\le C<2^H$ fit in $[0,2^{H+1})$. The bound on
$S$ gives $H=O(m\log(nQ))$.

\paragraph{Truncated distances.}
For a node with physical cuts $[L,U]$ and rank interval $[A,A+2^t)$ define
\[
             a=r(L)-A,\qquad b=A+2^t-1-r(U).
\]
These are nonnegative integers for any tree since its turns determine the ranks. Set
$D=\lceil\log(16/\eps)\rceil$. For a positive integer $v$ let $\tau(v)$ keep its first
$D$ significant binary digits and set the remaining digits to zero. Set $\tau(0)=0$. Then
\[
 \tau(v)\le v\le(1+\eps/8)\tau(v),\qquad
 \tau(2^t+\tau(v))=\tau(2^t+v)\quad(0\le v<2^t).
\]
Indeed, if truncation discards any digits, the loss is less than the unit of the last
retained digit, and the retained value is at least $2^{D-1}$ times that unit. The
relative loss compared to the retained value is at most $2^{1-D}\le\eps/8$. Adding a
new leading bit causes no carry, and no discarded bit can be among the first $D$ digits
of the new number.

Store $\tau(a),\tau(b)$. At a leaf both are zero. At an internal node the first
distance is inherited from the left child when it is present. If only the right child
is present, add $2^{t-1}$ to its first distance. The second distance obeys the
reflected rule. Apply $\tau$ after each addition. The identity above proves by
induction that the computed values are precisely the truncations of the true distances.
No error accumulates up the tree. Each stored number has $O((H+2)2^D)$ possibilities
since it is specified by its leading digits and their exponent, with a separate value
for zero. Thus both numbers together and the height require $O(\log(H+2)+\log Q)$ bits.

\paragraph{Checking a split.}
At a binary split separating cuts $j-1$ and $j$, let $b_l$ and $a_r$ be the inner
distances of its two children. Form
\[
       d=1+\tau(b_l)+\tau(a_r)
       \quad\text{and require}\quad
       d\le X_j\le (1+\eps/8)d .
\]
The two inner endpoints of the children's rank intervals differ by one. Thus
$r(j)-r(j-1)=1+b_l+a_r$ belongs to the same interval. For successive cuts in a common
leaf require $X_j=0$. Every position is checked exactly once. Every exact shifted tree
passes since its gap at position $j$ equals $X_j$.

Conversely, in any tree passing the checks each gap and the corresponding contribution
are at most $1+\eps/8$ times each other. Summing preserves these two inequalities for
the difference of ranks and the integer sum on any interval. Division by a common scale
and clipping preserve them as well, since $\min(1,cu)\le c\min(1,u)$ for $c\ge1$ and
$u\ge0$. Both clipped values are at most one, so their absolute difference is at most
$\eps/8$. The three steps cost at most $3\eps/8$ in each argument of the score. Its
Lipschitz bound in the maximum norm gives the same error for the score itself.
\end{proof}

\section{Testing the records of interval sums}\label{sec:readers}

We verify the assumptions of Lemma~\ref{lem:compute} for both constructions. Expand the
path choices inside leaves into unary transitions that choose a permitted arc and
advance one layer, retaining the terminal state and the endpoints of the leaf. This
uses polynomially many additional choices per leaf type. Transitions of arity zero end
the paths. Each expanded tree represents one unexpanded tree with its specified leaf
paths, and conversely.
\paragraph{Testing one answer.}
Here is a useful implementation for the two families of requests.
Fix the requested state or tuple. In the case of a state, every
tuple at that state matches the request. Count the matches in each
subtree, adding the indicator at its root to the counts of its
children and truncating at two. Require a count of one at the root
of the whole tree. A test of an ordinary
field, a letter or a turn is local. For a mark, fix its role, height,
index and the required predicate of its position. These are parameters
of the test. We do not store the position of a mark in the auxiliary state.

In detail, flag the path from the requesting occurrence back to the
origin of the list and the original path from there to the verifier.
Use separate flags for the two paths even when they overlap.
For the first path follow the unique parent links back through the
copies of the list. For the second follow the threshold rule of
Section~\ref{sec:verify}. Check the start, continuation and end of
each path locally, forbidding every other flag. A path going up
ends at the prescribed height, and a path going down either ends
at a verifier or continues in exactly one prescribed child.
Thus no additional component is possible. The flags are unique. More explicitly, on the
upward path
the requesting tuple supplies one unit, the origin absorbs it and
each intermediate tuple passes it from one child to its parent.
The downward path uses the reverse balance with a prescribed child.
A path of length zero is checked at its sole tuple.
At the verifier evaluate all requested bits of this mark directly
on its position. For a request below a target block in
Section~\ref{sec:local}, go first to the target root, check the
descriptor there against the full source list, then follow the
copy back through the meeting to the source. At a singleton the
two roots coincide. The header fixes the coordinates of the cell,
so a specified refinement or probe is again a predicate of the
position at the verifier. On a verification branch an extra pivot
returns to the common list before following its own original path.
Meeting endpoints are checked at the meeting itself.

This uses a constant number of flags per distinct requested mark.
The list name and the predicate are fixed by the row, and the
ordinary transitions check the routing and the headers. If a
header is encoded relative to a local cut, recover its absolute
origin at the request before specifying the predicate. Thus $r$
marks cost $2^{O(r)}$ states even for tests of many bits per mark.
The encodings of Sections~\ref{sec:uniform} and~\ref{sec:local} include at least a
constant allowance per
requested mark. Both $A$ and $B$ therefore fit the same exponential
bound as the number of records, up to a change in the constant.

\paragraph{Why no position has to travel on the path.}
For Section~\ref{sec:uniform}, a request fixes the seed and, for each probe, its step,
test number and prefix length, or a bit index. Once the verifier has computed $y$, it
can compare $y$ with a specified exact position or apply the indicated tests to the
bits of $y+1$. The search threshold is absent from the record. The cover and the
earlier pivots are used only to select probes in the proof of accuracy.

For Section~\ref{sec:weighted}, a request for a probe or a final cell includes the
descriptor. The requesting tuple and the record fix the height, the source role and the
absolute header, including the coarse cell or the information to recover it. The root
with the full description checks the descriptor, including the original offsets. Given
the position returned at the verifier, apply $T_h$ and compute the final subcell within
this fixed cell. Its padded index supplies the bits for the tests. In a leaf without
refinement the cell alone determines the answer. For multiple requests on one mark,
check the conjunction at the same verifier. No probe answer or cell index is guessed on
an intermediate edge.

\paragraph{Counting and writing the LP.}
A tree has at most $(n+1)(H+2)$ occupied nodes before expanding
leaf paths, since the intervals at one height are disjoint.
The paths add only polynomially many nodes. For a subtree of
at most $b$ nodes the counts have $O(b\log(2AB))$ bits, by encoding
the tree and its states in traversal order. The same bound up to
a constant covers intermediate products and sums. With rational
data we can leave the projection as separate linear equations,
using the rational scores on the grids. All local tests use the
numerical bounds of Appendix~\ref{sec:numbers} and the encodings
of Sections~\ref{sec:uniform} and~\ref{sec:local}. This gives the claimed construction
time under the evaluation
assumption of Section~\ref{sec:problem}.

More explicitly, individual subtrees use disjoint cut intervals at each height even if
they are unreachable from the root, since the local rules partition their root
interval. The leaf paths use at most $n$ arcs and at most $n+1$ terminal transitions in
total. Thus $b$ in Lemma~\ref{lem:compute} can be taken polynomial in $N$ and $\log Q$.
Each entry of the projection is obtained by summing the contributions of the indicated
tuples and label events. One can give separate variables and equations to the
intermediate sums, so that no common denominator over the entire record table is
needed. The shift inequalities use only sums of ordinary masses. The number of rows,
columns and arithmetic operations, including dense output, is polynomial in the table
sizes and the numbers of test states. Such a polynomial changes only absolute constants
in the exponents of our bounds.

\clearpage
\section{The number of distinct endpoints}\label{sec:endpoints}

The dependence on length in Theorem~\ref{t:tree} comes from the possible positions of
the anchors. In the selection example it suffices to count the distinct endpoints of
the intervals, even when every $J_i$ contains all interior cuts. One can charge for
distinct anchors separately at each height. All cuts of the intervals remain available.

\begin{proof}[Proof of Corollary~\ref{cor:endpoints}]
We prove the stronger upper bound assuming only that, at each query height in the
construction of Section~\ref{sec:weighted}, at most $A$ distinct positions occur among
the left and right anchors. In particular the hypothesis of
Corollary~\ref{cor:endpoints} suffices.
Use the same parameter split with $\beta_A$. The uniform construction for
$\lceil\beta_A\rceil>\lceil\sqrt Q\rceil$ needs no change. Neither does the weighted
case when $p\le\lceil\log(1+A/Q)\rceil$.

In the remaining case let $\mathcal A(h)$ be the set of distinct anchors at height $h$.
In place of the physical coordinate in Section~\ref{sec:medium} use
\[
            T_h(j)=|\mathcal A(h)\cap[0,j]|,\qquad
            M_B=\max\{1,T_h(U_B)-T_h(L_B-1)\}.
\]
Thus $1\le g\le 2A$. The bound on $g/q$ in Section~\ref{sec:desc} holds with $A$ in
place of $n$, so the boundary mesh and the final cells still have length one. Although
$T_h$ can be constant on long stretches, at every tested anchor $a$ its increment is
exactly one. For every physical position $z$ including $-1$,
\[
                z<a \quad\Longleftrightarrow\quad T_h(z)\le T_h(a-1).
\]
Consequently the unit cells give exact membership and mark tests, including ties. The
entire coordinate span of a block is at most $g$, even when the block has no anchors.
Hence the same two root cells and the same relative references work on all paths. The
actual verifier still locates the last cut below the threshold in physical order and
then computes its coordinate. Only anchor tests use this coordinate. The target ranks,
address lists and partitions are unchanged. No estimate that sums the modified $M_B$
over blocks is needed in the physical case. This proves the upper bound.

For the lower bound fix any $A$ cuts $c_0<\cdots<c_{A-1}$ and apply
Theorem~\ref{th:threshold-lower} on $A-1$ positions. Put bit $j$ at physical position
$c_j$ for $1\le j<A$, and set all other bits to zero. Replace every interval $(a,b]$ by
$(c_a,c_b]$ with the same scale. The counts agree.

Intersect an approximating image with the equations fixing the unused bits to zero and
project to the retained bits and counts. Both inclusions survive. In one direction, the
approximant of an embedded point has the same bits. In the other, any point of the true
hull with these zeros is a convex combination of words having all those zeros, by
nonnegativity. Hence the projection approximates the shorter instance at the same
accuracy. Write $t'=\min\{A-1,Q\}$. Then $t'\ge Q/2$ and $(A-1)/t'\ge A/(2Q)$. Since
$(1+x/2)^2\ge1+x$ for $x\ge0$, the inner logarithm is at least half the required
logarithm. Taking the minimum with $p$ and then $\log(2+\cdot)$ loses at most another
constant factor. The face was obtained using only equations, so the inequality lower
bound transfers.
\end{proof}

For example, fix $\lceil Q\rceil+1$ cuts anywhere in a long word and allow intervals
joining any two of them. Even if every intermediate cut has its own joint score, the
worst uniform exponent is $\Theta(Q)$ up to polynomial factors. Allowing thresholds at
more positions is what makes the larger lower bound possible.

\bigskip
\noindent{\color{ink}\rule{\linewidth}{.4pt}}\par
\smallskip

\noindent\textbf{Formalization.}
The main results of Section~\ref{sec:problem} are formalized in Lean~4,
including the formulation bounds, counter lists, adaptive cuts, capacity
constraints and joint constructions. For rational inputs, four-tape
running-time bounds cover construction and optimization from the encoded
input to the printed LP or returned solution, including the supplied
polynomial-time score evaluator. Version~v1.0.0 is archived at
Zenodo~\cite{lean}. The complete source, proof guides and reconstruction
instructions are included as ancillary files. The project uses Lean~4.37.0
and Mathlib~4.37.0 and is released under the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License, Version~2.0}.

\medskip
\noindent\textbf{Use of AI.}
I used OpenAI ChatGPT and Codex extensively to develop and check the
mathematical arguments, to draft and revise the manuscript and to construct
and test the Lean formalization.

\end{document}